\documentclass[11pt,a4paper]{article}
\usepackage[margin=1.15in]{geometry}
\usepackage{amsmath,amssymb,amsthm,mathtools}
\usepackage{enumitem}
\usepackage[hidelinks,pdfauthor={Sai Vemprala},pdftitle={Spacetime cannot be continued back through a focusing Kasner-like Big Bang}]{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{remark}[theorem]{Remark}
\newtheorem{example}[theorem]{Example}

\newcommand{\R}{\mathbb{R}}
\newcommand{\T}{\mathbb{T}}
\newcommand{\dd}{\mathrm{d}}
\newcommand{\Mt}{\widetilde{M}}
\newcommand{\gt}{\tilde{g}}
\newcommand{\kt}{\tilde{k}}
\newcommand{\cP}{\mathcal{P}}
\newcommand{\cD}{\mathcal{D}}
\newcommand{\cS}{\mathcal{S}}
\newcommand{\cR}{\mathcal{R}}
\newcommand{\cN}{\mathcal{N}}
\newcommand{\BB}{\mathbb{B}}
\newcommand{\Riem}{\mathbf{R}}
\newcommand{\vp}{\varpi}
\newcommand{\obs}{\mathrm{obs}}
\newcommand{\nf}{\mathsf{n}}
\DeclareMathOperator{\tr}{tr}
\DeclareMathOperator{\Ric}{Ric}
\DeclareMathOperator{\Scal}{Scal}
\DeclareMathOperator{\diag}{diag}
\title{Spacetime cannot be continued back through\\ a focusing Kasner-like Big Bang}
\author{Sai Vemprala}
\date{31 December 2026 (version 2)}

\begin{document}
\maketitle

\begin{abstract}
We prove that a class of anisotropic and inhomogeneous big-bang spacetimes is past $C^0$-inextendible: no extension with a continuous Lorentzian metric has a boundary point that is the past end point of a timelike curve coming out of the spacetime. The class is defined by a foliation near the singularity with compact slices (or slices covering a compact manifold): $t$ times the second fundamental form converges to a continuous limit, whose eigenvalues (the Kasner exponents) are less than $1$ and may vary from point to point and cross, and the lapse and the spatial connection coefficients are negligible at the scale $t$. No symmetry, field equation or rate of convergence is assumed, and nothing about the extension. The condition is that the limiting Kasner model has positive Ricci curvature in every null direction. This holds when every direction collapses (all exponents positive, at least two space dimensions), and for exponents of any signs with $\sum p_i=1$, $\sum p_i^2<1$, the relations of the Einstein--scalar field system. Examples with a single collapsing direction are extendible, so the condition cannot be dropped. We verify the hypotheses for solutions of the Einstein--scalar field and Einstein--stiff fluid equations from the works on stable Big Bang formation of Rodnianski--Speck, Fournodavlos--Rodnianski--Speck, Oude Groeniger--Petersen--Ringstr\"om, Franco-Grisales--Ringstr\"om and Franco-Grisales, for which $C^2$-inextendibility was known. The proof compares the volume of small, nearly null causal diamonds with its flat value. In plain terms: in these model universes the Big Bang is a genuine edge of spacetime, even when space is lumpy and collapses at different rates in different directions. The proofs were produced and checked by AI systems; no human expert has read them. The main theorem is now machine-checked in Lean~4, by a different proof; its application to the Einstein equations is not.
\end{abstract}

\section{Introduction}

\subsection{The question and the result}

A big-bang singularity is \emph{anisotropic} when proper lengths in different spatial directions shrink at different rates as the singularity is approached. The model is the Kasner-type metric $-\dd t^2+\sum_it^{2p_i}(\dd x^i)^2$ with exponents $p_1,\dots,p_n$. The singularities constructed in the theory of stable Big Bang formation \cite{RSa,RSb,FRS,OPR,FR} are of this kind, with exponents that vary from point to point. The curvature blows up at such a singularity, so the metric has no $C^2$ extension to the past. Here we ask whether it can be continued with a metric that is only continuous. We prove that, in at least two space dimensions, it cannot when all exponents are positive and less than $1$, that is, when every direction collapses towards the singularity; and more generally when the exponents are less than $1$ and the limiting Kasner model has positive Ricci curvature in every null direction.

Two earlier papers treated the case in which all directions collapse at the same rate: \cite{P1} the FLRW models with $a(t)\sim t^p$, $0<p<1$, which are homogeneous and isotropic, and \cite{P2} a class without symmetry in which the metric becomes regular after division by a power of a time function. The proofs there rest on that conformal regularity and do not apply when the rates differ. The class considered here is defined by the behaviour of the second fundamental form of a foliation, in the form in which that behaviour is established for solutions of the Einstein equations.

\begin{definition}\label{def:class}
Let $n\ge1$ be an integer. A \emph{Kasner-like big bang} consists of the following data.
\begin{enumerate}[label=\textup{(\roman*)},leftmargin=2.6em]
\item A compact connected smooth $n$-manifold $N$ without boundary and a number $t_1\in(0,\infty]$.
\item On $M=(0,t_1)\times N$ a Lorentzian metric
\[
g=-\alpha^2\,\dd t^2+h_t ,
\]
where $\alpha:M\to(0,\infty)$, each $h_t$ is a Riemannian metric on $N$, and $\alpha$ and the components of $h_t$ in local coordinates of $N$ are functions of class $C^3$ of $(t,x)$. We write $e_0=\alpha^{-1}\partial_t$ and $\nabla$ for the Levi-Civita connection of $g$.
\item A finite open cover $U_1,\dots,U_r$ of $N$ and, for each $a$, vector fields $e_1,\dots,e_n$ of class $C^2$ on $(0,t_1)\times U_a$ that are tangent to the slices $\{t\}\times N$, orthonormal for $g$, and Fermi--Walker transported along $e_0$:
\[
g(\nabla_{e_0}e_I,e_J)=0\qquad(1\le I,J\le n).
\]
We write
\[
k_{IJ}=g(\nabla_{e_I}e_0,e_J),\qquad\gamma_{IJK}=g(\nabla_{e_I}e_J,e_K)
\]
for the components of the second fundamental form of the slices and for the spatial connection coefficients in this frame.
\item A number $t_0\in(0,t_1)$, a function $\vp:(0,t_0]\to[0,\infty)$ with $\vp(t)\to0$ as $t\to0$, and for each $a$ a continuous map $\kappa=(\kappa_{IJ})$ from $U_a$ to the symmetric $n\times n$ matrices, such that on $(0,t_0]\times U_a$, for all indices $I,J,K,L\in\{1,\dots,n\}$,
\begin{align}
|\alpha-1|+t\,|e_I\alpha|+t^2\,|e_Ie_J\alpha|&\le\vp(t),\label{eq:lapse}\\
|t\,k_{IJ}-\kappa_{IJ}|+t\,|e_L(t\,k_{IJ})|+|t\,\partial_t(t\,k_{IJ})|&\le\vp(t),\label{eq:k}\\
t\,|\gamma_{IJK}|+t^2\,|e_L\gamma_{IJK}|&\le\vp(t).\label{eq:gamma}
\end{align}
Here $\kappa_{IJ}$ is evaluated at $x$ and everything else at $(t,x)$.
\item For every $a$ and every $x\in U_a$, every eigenvalue of the matrix $\kappa(x)$ is less than $1$.
\end{enumerate}
Its \emph{spacetime} is $(M,g)$, time-oriented by $\partial_t$.
\end{definition}

The frames and the maps $\kappa$ depend on $a$; we do not write this index. The matrix $(k_{IJ})$ is symmetric (Section~\ref{sec:basic}). With the sign used here, $\partial_th_t=2\alpha k$, so a positive eigenvalue of $k$ means that the slices expand towards the future, and collapse towards $t=0$, in the corresponding direction. On the overlap of two patches the two frames differ by an orthogonal transformation that does not depend on $t$, and the two matrices $\kappa(x)$ are conjugate (Lemma~\ref{lem:glue}). Their common eigenvalues
\[
p_1(x)\le\dots\le p_n(x)<1
\]
are the \emph{Kasner exponents} at $x$. For the metric $-\dd t^2+\sum_it^{2p_i}(\dd x^i)^2$ on $(0,\infty)\times\T^n$, with the frame $e_i=t^{-p_i}\partial_i$, one has $\alpha=1$, $t\,k=\diag(p_1,\dots,p_n)$ and $\gamma=0$, so that \eqref{eq:lapse} to \eqref{eq:gamma} hold with $\vp=0$.

Condition~(iii) is a normalisation, not a restriction: a frame that is orthonormal and tangent to one slice can always be transported to the other slices so that it is Fermi--Walker transported. The content of the definition is in (iv) and (v). Condition~(iv) says that $t\,k$ has a limit, that its derivatives along the frame and along $t\,\partial_t$ are negligible at the scale $t$, and that so are the deviation of the lapse from $1$, the spatial connection coefficients and one further derivative of each; no rate is required. It is modelled on the estimates of \cite{FRS}, where the bounds hold with $\vp(t)=Ct^{\sigma}$ for some $\sigma>0$. Nothing is assumed about symmetries, about the sum of the exponents, or about field equations. The eigenvalues of $\kappa(x)$ may cross, and no continuous choice of eigenvectors is needed (Example~\ref{ex:cross}).

\begin{definition}\label{def:focus}
For a symmetric $n\times n$ matrix $J$ with eigenvalues $p_1,\dots,p_n$ let
\[
\nf(J)=\min_{1\le i\le n}\ \sum_{j\neq i}p_j\,\bigl(1+p_i-p_j\bigr)
\]
(for $n=1$ the sum is empty and $\nf(J)=0$). A Kasner-like big bang is \emph{focusing} if $\nf(\kappa(x))>0$ for every $x\in N$. We say that \emph{every direction collapses} if all Kasner exponents are positive at every $x\in N$.
\end{definition}

The meaning of $\nf$ is this. For the exact metric $-\dd t^2+\sum_it^{2p_i}(\dd x^i)^2$ the Ricci curvature in the null direction $\partial_t\pm t^{-p_i}\partial_i$ equals $t^{-2}\sum_{j\neq i}p_j(1+p_i-p_j)$, and $t^{-2}\,\nf$ is the smallest value of $\Ric(\ell,\ell)$ over all null vectors $\ell$ with $\dd t(\ell)=1$ (Lemma~\ref{lem:sign}). So a Kasner-like big bang is focusing when its limiting model has positive Ricci curvature in every null direction, which by the Raychaudhuri equation means that light rays are focused in every direction; for a solution of the Einstein equations this is a strict null energy condition on the matter at leading order. The two main cases are the following (Lemma~\ref{lem:sign}).
\begin{itemize}[leftmargin=2em,label=$\bullet$]
\item \emph{Every direction collapses and $n\ge2$.} More generally, if all Kasner exponents are non-negative, then $\nf(\kappa(x))>0$ exactly when at least two of them are positive at $x$.
\item \emph{The relations of the Einstein--scalar field system.} If $\sum_ip_i(x)=1$ and $\sum_ip_i(x)^2<1$, then $\nf(\kappa(x))=1-\sum_ip_i(x)^2>0$, whatever the signs of the exponents; and all of them are less than $1$. For the solutions of the Einstein--scalar field equations considered in Section~\ref{sec:einstein}, in their constant mean curvature foliation, the limiting exponents satisfy $\sum_ip_i=1$ and $\sum_ip_i^2=1-\Psi^2$, where $\Psi$ is the limit of $t\,e_0\phi$ for the scalar field $\phi$ (Proposition~\ref{prop:member}). So such a big bang is focusing exactly when $\Psi$ vanishes nowhere, that is, when the scalar field does not become negligible at any point of the singularity.
\end{itemize}
On the other hand $\nf=0$ for $n=1$; when $\sum_ip_i=\sum_ip_i^2=1$, the relations of the vacuum Kasner solutions; and when one exponent is positive and all others vanish.

\begin{definition}\label{def:ext}
A \emph{$C^0$-extension} of a spacetime $(M,g)$ is a smooth isometric embedding $\iota:M\to\Mt$ into a Lorentzian manifold $(\Mt,\gt)$ of the same dimension, where $\Mt$ is a smooth manifold, $\gt$ is a continuous Lorentzian metric on $\Mt$, and the topological boundary $\partial\iota(M)$ of $\iota(M)$ in $\Mt$ is not empty.
\end{definition}

Manifolds are Hausdorff. Nothing else is assumed about $(\Mt,\gt)$: no connectedness, no second countability, no time orientation, no causality condition.

\begin{definition}\label{def:past}
Let $\iota:M\to\Mt$ be a $C^0$-extension of a time-oriented spacetime. The \emph{past boundary} $\partial^-\iota(M)$ is the set of points $\tilde p\in\partial\iota(M)$ for which there is a smooth curve $\tilde\gamma:[0,1]\to\Mt$, timelike at every parameter value including $0$, with $\tilde\gamma(0)=\tilde p$, $\tilde\gamma((0,1])\subset\iota(M)$ and $\iota^{-1}\circ\tilde\gamma|_{(0,1]}$ future directed. The spacetime $(M,g)$ is \emph{past $C^0$-inextendible} if no $C^0$-extension has $\partial^-\iota(M)\neq\emptyset$.
\end{definition}

These are Definitions~1.1 and~1.2 of \cite{P1}, which follow Sbierski \cite[Definitions~1.2--1.4]{S23}.

\begin{theorem}\label{thm:main}
The spacetime of every focusing Kasner-like big bang is past $C^0$-inextendible. In particular, for $n\ge2$, the spacetime of every Kasner-like big bang in which every direction collapses is past $C^0$-inextendible.
\end{theorem}

\begin{remark}\label{rem:c1}
As in \cite{P2}, the proof uses the embedding $\iota$ only as a $C^1$ map with $\iota^*\gt=g$, and the curve $\tilde\gamma$ only as a $C^1$ curve. So Theorem~\ref{thm:main} holds, with the same proof, when $\iota$ and $\tilde\gamma$ are only required to be of class $C^1$. The formal verification of Section~\ref{sec:lean} concerns smooth $\iota$ and $\tilde\gamma$ only.
\end{remark}

The slices need not be compact; what the proof needs is uniformity of the estimates, and this is inherited by covering spaces.

\begin{corollary}\label{cor:cover}
Let $(M,g)$ be the spacetime of a focusing Kasner-like big bang, $M=(0,t_1)\times N$, and let $\pi:N'\to N$ be a smooth covering map with $N'$ connected. Then $\bigl((0,t_1)\times N',(\mathrm{id}\times\pi)^*g\bigr)$, time-oriented by $\partial_t$, is past $C^0$-inextendible.
\end{corollary}

The conclusion is about the past boundary only, and only about the boundary points that are reached by a timelike curve. It says nothing about the future of these spacetimes.

The focusing condition cannot be weakened to $\nf\ge0$, and compactness cannot be dropped without a replacement (Section~\ref{sec:limits}). For $n=1$ the spacetime $-\dd t^2+t^{2p}\dd x^2$ on $(0,\infty)\times S^1$, $0<p<1$, is a Kasner-like big bang with $\nf=0$, and it has a $C^0$-extension with a non-empty past boundary; for the line this was shown by Galloway and Ling \cite[Section~3.2]{GL}. The same holds for $-\dd t^2+t^{2p}\dd x^2+\dd y^2$ on $(0,\infty)\times\T^2$, where one direction collapses and the other does not. And if a point is removed from $N$, there is an extension through the missing line. On the other hand the vacuum Kasner spacetimes with a negative exponent have $\nf=0$ and were shown to be $C^0$-inextendible by Miethke \cite{Mi}; the present method detects Ricci curvature only and gives nothing for them. We make no statement about exponents equal to or greater than $1$; the bound in (v) enters through Lemma~\ref{lem:expand}, in the fact that the regions used at the scale $s$ shrink to a point of $N$ as $s\to0$ (Lemma~\ref{lem:slab}) and in Proposition~\ref{prop:inj}.

\subsection{Examples, and solutions of the Einstein equations}

\begin{corollary}\label{cor:kasner}
Let $n\ge2$, $t_1\in(0,\infty]$, and let $p_1,\dots,p_n:\T^n\to(-\infty,1)$ be smooth functions on the torus $\T^n=\R^n/(2\pi\mathbb Z)^n$ such that $\nf\bigl(\diag(p_1(x),\dots,p_n(x))\bigr)>0$ for every $x$. The spacetime
\[
(0,t_1)\times\T^n,\qquad g=-\dd t^2+\sum_{i=1}^nt^{2p_i(x)}\,(\dd x^i)^2 ,
\]
is past $C^0$-inextendible. So is the spacetime $(0,t_1)\times\R^n$ with the metric given by the same formula, where the $p_i$ are now functions on $\R^n$ that are $2\pi$-periodic in each variable. In particular this holds
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item when $0<p_i(x)<1$ for all $i$ and $x$, for instance for constant exponents in $(0,1)$;
\item for constant exponents with $\sum_ip_i=1$ and $\sum_ip_i^2<1$, of any signs. With the function $\phi=\bigl(1-\sum_ip_i^2\bigr)^{1/2}\log t$ these are the generalised Kasner solutions of the Einstein--scalar field equations $\Ric=\dd\phi\otimes\dd\phi$, $\Box\phi=0$ with a non-constant scalar field.
\end{enumerate}
\end{corollary}

Further examples are in Section~\ref{sec:limits}: the FLRW-type metrics $-\dd t^2+t^{2p}h_*$ over an arbitrary compact connected Riemannian manifold $(N,h_*)$ of dimension $n\ge2$, $0<p<1$, which are also covered by \cite{P2}; a metric on $(0,\infty)\times\T^2$ whose exponents cross, with eigendirections that do not extend continuously to the crossing point; and a metric whose lapse oscillates like $\sin(1/t)$.

The main application is to solutions of the Einstein equations. For the Einstein--scalar field and Einstein--stiff fluid systems, and for the vacuum equations in high dimension, the past stability of Kasner-type singularities has been established in a series of works, starting with Rodnianski and Speck \cite{RSa,RSb} near the FLRW solution and reaching the full sub-critical range of exponents in the work of Fournodavlos, Rodnianski and Speck \cite{FRS}; a general framework without smallness of the deviation from a background was given by Oude Groeniger, Petersen and Ringstr\"om \cite{OPR} and completed by Franco-Grisales and Ringstr\"om \cite{FR}; and Franco-Grisales \cite{F} constructed developments from data on the singularity in the sense of \cite{R22}. All of these work in a constant mean curvature or Gaussian foliation and control $t\,k$ and the frame in the form of Definition~\ref{def:class}. They show that curvature invariants blow up, which excludes $C^2$ extensions. The following theorem turns this into a statement about continuous extensions whenever the limiting model is focusing.

\begin{theorem}\label{thm:einstein}
Let $(M,g)$ be one of the following spacetimes, restricted to an open time interval $(0,t_1)$ and to a connected component of the spatial manifold.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item A solution of the Einstein--scalar field equations on $(0,1]\times\T^n$, $n\ge3$, given by \cite[Theorem~6.1]{FRS} with regularity index $N\ge\lfloor n/2\rfloor+7$, for which the limit $\Psi$ of $t\,\partial_t\psi$ vanishes nowhere on $\T^n$, where $\psi$ is the scalar field. This is the case for all initial data that are sufficiently close, in the norm of that theorem, to the data of a generalised Kasner solution with a non-constant scalar field.
\item A solution of the Einstein--stiff fluid equations on $(0,1]\times\T^3$ given by \cite[Theorem~15.1]{RSb}, for sufficiently small values of the smallness parameter of that theorem.
\item The past of the initial hypersurface in a solution of the Einstein--nonlinear scalar field equations given by \cite[Theorem~12]{OPR} or \cite[Theorem~11]{FR} from smooth initial data, when $n=3$; or when $n\ge4$ and the limit $\Psi$ of $t\,e_0\varphi$ vanishes nowhere, where $\varphi$ is the scalar field.
\item A development of initial data on the singularity for the Einstein--nonlinear scalar field equations given by \cite[Theorem~1.10]{F} $(n=3)$, when the smallest eigenvalue of the data is positive everywhere.
\end{enumerate}
Then $(M,g)$ is the spacetime of a focusing Kasner-like big bang, and hence past $C^0$-inextendible. In \textup{(b)}, in \textup{(d)}, and in \textup{(c)} for $n=3$, every direction collapses; so it does in \textup{(a)} when the data are sufficiently close to those of a generalised Kasner solution with positive exponents. Moreover every second countable, time-oriented Lorentzian manifold with a continuous metric that contains $(M,g)$ as an open subset with the same time orientation, and in which every inextendible timelike path meets one of the slices $\{t\}\times N$ of $M$, is past $C^0$-inextendible; this holds in particular when one of these slices is a Cauchy hypersurface.
\end{theorem}

In (a) and (c) the foliation has constant mean curvature, the limiting exponents satisfy $\sum_ip_i=1$ and $\sum_ip_i^2=1-\Psi^2$ (Proposition~\ref{prop:member}), and so $\nf=\Psi^2$ by Lemma~\ref{lem:sign}: the theorem applies exactly where the scalar field does not become negligible at the singularity. In (c) with $n=3$ the conditions of the cited theorems force all limiting exponents to be positive, and then $\Psi\neq0$ automatically. In higher dimensions some exponents may be negative, and the theorem still applies as long as $\Psi\neq0$. For $\Psi=0$, which includes the vacuum solutions covered by \cite{FRS} in high dimensions, the limiting model is Ricci flat and our method gives nothing. The scalar field and the stiff fluid are the matter models for which the stability results hold in three space dimensions.

The second statement of the theorem applies to the maximal globally hyperbolic development of the initial data whenever one of the slices is a Cauchy hypersurface of it. In (b) and (c) the sources state that every slice is a Cauchy hypersurface of the maximal globally hyperbolic development \cite[Theorem~15.1]{RSb}, \cite[Theorem~12]{OPR}, \cite[Theorem~11]{FR}, so there the maximal development itself is past $C^0$-inextendible. In (d) the theorem of the source does not state it, and we make only the conditional statement. In (a) the solution is constructed on the slab $(0,1]\times\T^n$ from data on its last slice; Lemma~\ref{lem:slices} shows that every spacetime that contains this slab, and in which the last slice is a Cauchy hypersurface, has the required property. Section~\ref{sec:einstein} gives the precise form of each case, the frames, and the verification of Definition~\ref{def:class} from the estimates stated in the sources; the proofs in the sources were not checked. The theorem does not cover vacuum Kasner-like singularities, for which $\sum_ip_i=\sum_ip_i^2=1$ and so $\nf=0$, nor oscillatory singularities.

\subsection{The idea of the proof}\label{sec:idea}

For two points $A\ll P$ of a spacetime of dimension $d=n+1$ let $T(A,P)$ be the supremum of the lengths of the timelike curves from $A$ to $P$ and $V(A,P)$ the volume of the set of points between them. In Minkowski space $V=c_nT^{d}$. As in \cite{P1,P2}, following an idea of Le \cite{Le1}, the proof plays two facts against each other.

\emph{What an extension forces.} Suppose that a timelike curve $\tilde\gamma$ leaves $M$ through a boundary point of a continuous extension. Near that point the extended metric is close to a flat one. Take $A$ and $Q$ on $\tilde\gamma$, close to the boundary point. Then for every $P$ between $A$ and $Q$, or equal to $Q$, whose time separation from $A$ is at least a fixed fraction of that of $Q$, the ratio $V(A,P)/(c_nT(A,P)^d)$ is close to $1$ (Proposition~\ref{prop:flat}). No causality condition on the extension is needed for this: every timelike curve from $A$ to $Q$ can be deformed to $\tilde\gamma$ through timelike curves, and this confines all of them to a small chart of the extension.

\emph{What the singularity forces.} Choose $A$ at time $s$ and $Q$ at time $(1+\lambda)s$ with a small fixed $\lambda$. Measured in units of $s$, the curvature in the region between them is, up to an error that tends to zero with $s$, the curvature of an exact Kasner-type metric with exponents $p_i(x_A)$ at times between $1$ and $1+\lambda$ (Proposition~\ref{prop:curv}). A diamond of duration $T$ in a curved spacetime has, to second order,
\[
\frac{V}{c_nT^d}\approx1+\frac{d}{24(d+1)}\Bigl(\Ric(W,W)-\frac{\Scal}{d+2}\,T^2\Bigr),
\]
where $W$ is the vector from one tip to the other \cite{GS,KS}. For the Kasner-type curvature of a focusing big bang, $\Ric(W,W)$ is positive and of the order of the square $H^2$ of the time extent of $W$ whenever $W$ is close enough to a null direction (Lemma~\ref{lem:sign}); the scalar term has no sign but is of order $T^2$, which is much smaller than $H^2$ when the tips are nearly null separated. So a diamond whose tips are nearly null separated has a volume excess of order $H^2$. Now choose $P$ inside the diamond of $A$ and $Q$, at a fixed fraction of the time separation of $Q$ and moving, relative to $A$, at a fixed speed close to that of light. The first fact says that the ratio for $(A,P)$ tends to $1$; the second that it exceeds $1$ by a fixed multiple of $\lambda^2$.

To carry this out we need the expansion of the volume with an error that is uniform in the boost of $P$ relative to the foliation, including the limit in which $P$ becomes null separated from $A$, and we need it without any information on the direction from which $\tilde\gamma$ approaches the boundary. Three points make this possible.
\begin{itemize}[leftmargin=2em,label=$\bullet$]
\item \emph{A uniform exponential chart.} At the scale $s$ the geometry has bounded curvature, but the slices may have collapsed in some direction, since the injectivity radius is not controlled by curvature. We show that the exponential map at $A$ is injective on a ball of fixed radius in units of $s$ by moving a short loop, together with its base point, to a fixed later time along the maps $(t,x)\mapsto(ct,x)$, $c\ge1$; this does not lengthen the loop by more than a factor $3$ in the rescaled units, because the slices expand more slowly than $t$ (Proposition~\ref{prop:inj}). This is one of the places where the upper bound $p<1$ on the exponents and the compactness of $N$ are used.
\item \emph{Curvature acts on two-vectors.} In a normal coordinate system based on a frame that is boosted by a Lorentz factor $H/D$, where $D$ is the proper time between the tips, the curvature components grow like $(H/D)^2$ and not like $(H/D)^4$, and the coordinates have size $D$. So the metric differs from the flat one by $O(H^2)$, uniformly in the boost (Proposition~\ref{prop:rest}). This estimate was used in \cite{P2} as an upper bound; here we need the next term of the expansion with an error $O(H^2(H+\rho))$, $\rho\to0$.
\item \emph{A one-sided estimate.} Only a lower bound for the volume is needed, and an explicit subset of the diamond, bounded by two families of straight segments in the chart, suffices (Proposition~\ref{prop:lower}). No control of cut points or of the exact shape of the diamond is required.
\end{itemize}

\subsection{Earlier work}\label{sec:earlier}

The study of continuous extensions started with Sbierski's proof that the Schwarzschild spacetime is $C^0$-inextendible \cite{S18}. For cosmological models, Galloway and Ling \cite{GL} showed among other things that two-dimensional FLRW models with a particle horizon are $C^0$-extendible through the big bang and that the Milne-like models are $C^0$-extendible; Galloway, Ling and Sbierski \cite{GLS} proved that future timelike geodesic completeness excludes a future boundary; Sbierski \cite{S20,S23} and Ling \cite{Li} obtained inextendibility results for locally Lipschitz extensions and for models without particle horizons. The results closest to Theorem~\ref{thm:main} that we know are the following.
\begin{itemize}[leftmargin=2em,label=$\bullet$]
\item Le \cite{Le1,Le2} introduced the comparison of the volume of small diamonds with a power of the distance between their tips as an extendibility test; for merely continuous extensions his criterion requires the extension to be strongly causal and locally null-non-accumulating.
\item Gunara \cite[Proposition~5.1]{G} removed the causality conditions for metrics of the form $\eta^{2q}b(\eta,x)\,(-\dd\eta^2+k_{\rm flat})$ on compact flat quotients with $q$ near $1/2$. The papers \cite{P1} (FLRW models, all $0<p<1$, $n\ge2$) and \cite{P2} (conformally regular power-law big bangs without symmetry) removed them in general for their classes. In all of these the exponents are equal. The extension half of the present proof (Section~\ref{sec:chart}) is the one of \cite{P1,P2}; the strategy of placing a second, nearly null separated upper tip inside a given diamond is from \cite{P1}; and the boost estimate for the curvature is from \cite{P2}.
\item The preprint \cite{BKL}, declared there to be primarily AI-generated, constructs vacuum spacetimes with prescribed oscillatory singularities and proves that none of its past inextendible causal curves has an accumulation point in an extension with a continuous metric \cite[Theorem~10.3]{BKL}. That argument is the closest in method to ours: it rescales to the scale of the time coordinate, compares time separations between interior points of rescaled diamonds, replaces initial pieces of curves by radial geodesics, and treats nearly null separated points by transverse Jacobi fields. It uses smooth convergence of the rescaled metrics along subsequences to exact vacuum Kasner metrics with distinct exponents, and its contradiction comes from the tidal curvature of that limit. The spacetimes of Definition~\ref{def:class} need not have rescaled limits (the exponents vary with the point, the metric is only $C^3$ and only finitely many derivatives are controlled), their exponents may coincide, and they are not vacuum; we use volumes instead of time separations alone, and we need the estimates with explicit uniformity in the boost. We have not examined whether the argument of \cite{BKL} could be adapted to the present class.
\item For Kasner-type singularities with a negative exponent, inextendibility results for continuous extensions were obtained by Miethke \cite{Mi} for the Kasner spacetimes themselves, and are stated without symmetry in the preprint \cite{KL}, which declares that it has no human author, for a class of spacetimes in which one exponent is negative, so that one direction expands towards the singularity; of that preprint we have read only the abstract and the definition of the class. Theorem~\ref{thm:main} overlaps in scope with these statements where a negative exponent is present; the hypotheses differ (here: compact slices or their coverings, any dimension, and positive null Ricci curvature of the model instead of an expanding direction), and we have not compared them in detail. The cases of Theorem~\ref{thm:main} in which no exponent is negative, in particular the case in which every direction collapses, are outside the hypotheses of those results.
\item For the solutions of Theorem~\ref{thm:einstein} the cited works \cite{RSa,RSb,FRS,OPR,FR,F} prove curvature blow-up and hence $C^2$-inextendibility; see also \cite{BOZ,Ur} for related localised and lower-dimensional results. We know of no earlier statement about their continuous extensions.
\item A pull request merged into a public GitHub repository of Lean formalisations on 26 December 2026 \cite{TM} records, according to its description, which we have not checked, a statement for contracting collars and extensions whose metric is continuous \emph{and has locally integrable weak first derivatives}; its description states that the case of merely continuous extensions remains open.
\end{itemize}

The ingredients of the proof are classical. Expansions of the volume of small causal diamonds, with the coefficient used in Proposition~\ref{prop:lower}, are in Gibbons and Solodukhin \cite{GS} and Khetrapal and Surya \cite{KS}. Control of the exponential map by Jacobi fields under curvature bounds relative to an observer, including injectivity estimates by lifting loops, goes back to Chen and LeFloch \cite{CL}. That curvature has boost weight at most two is standard (see for instance \cite[Section~2]{OPP}). Homotopies of timelike curves in place of a causality condition appear in \cite{GL,S18,S23,G,P1,P2,BKL}. What is new here, to our knowledge, is Theorem~\ref{thm:main} itself and its consequences for the solutions of Theorem~\ref{thm:einstein}; and in the proof, the argument for the injectivity of the exponential map at the scale of the singularity by moving loops to a fixed later time, the second-order expansion of the metric in a boosted normal chart with an error that is uniform in the boost, and the choice of the inner tip that turns the positivity of the Ricci curvature of the Kasner model in null directions into a contradiction. The search of the literature (arXiv, Hexagon, Zenodo and GitHub, up to 31 December 2026 UTC) was done by AI systems and cannot be exhaustive.

\subsection{How this paper was produced}\label{sec:method}

This paper is primarily AI-generated. A proof of the main theorem for exponents in $(0,1)$ and a power rate of convergence, together with a first verification of its hypotheses for the cited solutions of the Einstein equations, was found and first written by a multi-agent run of the AI system GPT-6.3 Astra (at its ``Ultra'' setting), which also ran two rounds of its own AI referees. The AI system Claude (Fable 5.2) then read that proof line by line and re-derived each step; replaced the power rate by an arbitrary modulus $\vp$; observed, after an AI referee had remarked that the constant in the last step was not optimal, that positivity of the exponents enters only through the sign of the Ricci curvature of the model in null directions, and generalised the theorem to the focusing condition of Definition~\ref{def:focus}; added Lemma~\ref{lem:sign}, Corollaries~\ref{cor:cover} and~\ref{cor:kasner}, the examples and counterexamples of Section~\ref{sec:limits}, Proposition~\ref{prop:collar} and Lemma~\ref{lem:slices}; wrote and ran the numerical checks in the ancillary folder; and wrote the text. Separate instances of Claude acted as referees of the first proof and of the final text (one for Sections~\ref{sec:flat} to~\ref{sec:limits} and the statements of this introduction, one for Section~\ref{sec:einstein}), compared the statements quoted from \cite{FRS,RSa,RSb,OPR,FR,F} with the arXiv versions named in Section~\ref{sec:einstein}, and wrote the first version of Section~\ref{sec:einstein}. The referees found no error in the proofs of the theorems; the slips they found were corrected, and the corrected passages were not refereed again. That section takes the existence theorems and the estimates of the sources as they are stated; their proofs were not checked. The author chose the problem and directed the work. No human expert has read the proofs. When the first version of this paper was posted, nothing in it had been formalised in a proof assistant; Theorem~\ref{thm:main} has been formalised since (Section~\ref{sec:lean}). This second version differs from the first by that section, by the sentences that refer to it and by the Lean files; the statements and the proofs are unchanged. The programs of the numerical checks and their outputs are in the ancillary folder \texttt{anc/}, with the Lean files; the programs test formulas (Proposition~\ref{prop:lower}, Lemma~\ref{lem:sign}, the examples of Section~\ref{sec:limits}) and are not part of any proof.

\subsection{Formal verification}\label{sec:lean}

After the first version of this paper was posted, Theorem~\ref{thm:main} was formalised in the proof assistant Lean~4 (version 4.36.0) with the library Mathlib (revision \texttt{v4.36.0}). The formalisation was carried out by the AI system GPT-6.3 Astra (``Ultra'' setting, run through the Codex command-line tool) in one unattended run of about four hours on 31 December 2026, which treated \cite{P2} and this paper together. The files are in \texttt{anc/lean/}. The part that belongs to this paper is the library \texttt{Kasner}: about $9900$ lines of Lean in $140$ files. It is built on the library \texttt{BigBang} of the formal verification of \cite{P1} and on parts of the library \texttt{Lumpy}, which belongs to \cite{P2}; both are included.

\paragraph{How the check was set up.} The definitions and the statements to be proved were written first and frozen by checksum before the proofs were written: \texttt{Kasner/Defs.lean} and \texttt{Kasner/Statement.lean}, $298$ lines together. They use the formal definitions of an extension and of a past boundary point from \texttt{BigBang/Defs.lean}, which are those of \cite{P1} and were not changed. The two files were written by the same system, following a brief by Claude that prescribed their content, and were reviewed by a separate agent of that system which saw only the statement files and the first section of the brief. A gate program (\texttt{tools/verify.py}) deletes all build products, recompiles each check file with everything it imports, rejects \texttt{sorry} and a list of other escape words, verifies that the library is at the pinned revision with no file changed, and verifies that each checked theorem depends on no axioms other than the three standard ones (\texttt{propext}, \texttt{Classical.choice}, \texttt{Quot.sound}). After the run had ended, Claude ran this gate in full, in the folder of the run and again on a copy of the files as they are in \texttt{anc/lean/}; all seven stages passed, of which the last four concern this paper. Claude also compared the frozen files line by line with Definitions~\ref{def:class} and~\ref{def:focus} and with Theorem~\ref{thm:main}, re-derived the three formulas displayed below, and checked that the files of the library were identical to those of a copy that the run had not touched, apart from thirty library modules that the run compiled from unchanged sources.

\paragraph{What is machine-checked.} Each item is a Lean theorem whose statement is the frozen proposition named.
\begin{itemize}[leftmargin=2em,label=$\bullet$]
\item \emph{Theorem~\ref{thm:main}, first sentence} (\texttt{Target\_kasner\_main}): for every $n\ge1$ and all data that form a focusing Kasner-like big bang, the spacetime $\bigl((0,t_1)\times N,\ -\alpha^2\dd t^2+h_t\bigr)$ is not past $C^0$-extendible. In the formal text $N$ is a compact, connected, Hausdorff smooth manifold modelled on $\R^n$, and $\alpha$ and the components of $h_t$ are of class $C^3$ in every chart of the maximal atlas. The open sets $U_a$ are domains of charts; this is no restriction, because a cover as in (iii) can be refined to one by chart domains, and finitely many of them suffice since $N$ is compact. The frame fields are given by their components in the chart, of class $C^2$ and orthonormal for $h_t$. The Levi-Civita connection does not appear: the frozen text imposes
\[
k_{IJ}=\frac1{2\alpha}\,(\partial_th_t)(e_I,e_J),\qquad\partial_te_I=-\alpha\sum_Jk_{IJ}\,e_J,\qquad\gamma_{IJK}=\tfrac12\bigl(c_{IJK}-c_{JKI}+c_{KIJ}\bigr),
\]
where $[e_I,e_J]=c_{IJK}e_K$ and $\partial_t$ acts on components in the chart, those of $e_I$ and $e_J$ being held fixed in the first formula. For an orthonormal frame tangent to the slices these are equivalent to the definitions of $k_{IJ}$ and $\gamma_{IJK}$ and to the Fermi--Walker condition in (iii), by Lemma~\ref{lem:conn} and Lemma~\ref{ein:lem-frame}(1),(2); this equivalence is not machine-checked. The inequalities \eqref{eq:lapse} to \eqref{eq:gamma} are as stated, with $e_I$ acting as a derivative along the frame field. The eigenvalues of $\kappa(x)$ are those of the spectral theorem of the library, and $\nf$ is as in Definition~\ref{def:focus}. An extension and a past boundary point are as in Definitions~\ref{def:ext} and~\ref{def:past}, in the formal version described in \cite[Section~1.5]{P1}; that the curve is future directed inside the model is expressed by the positivity of the derivative of $t$ along it. The second sentence of Theorem~\ref{thm:main} follows from the first and the next item; this last step is not a separate formal theorem.
\item \emph{Lemma~\ref{lem:sign}, parts \textup{(b)} and \textup{(c)}} (\texttt{Target\_nf\_formula}, \texttt{Target\_nf\_sign}): for real numbers $p_1,\dots,p_n$, the identity $\sum_{j\neq i}p_j(1+p_i-p_j)=S_1-S_2-(1-S_1)p_i$ for every $i$; the inequality $\nf\le S_1-S_2-(1-S_1)\sum_i\omega_i^2p_i$ for every unit vector $\omega$, with equality for some coordinate vector; and part~(c) in full. The formulas for the Ricci and scalar curvature in part~(a) are not formalised, so part~(b) is checked as a statement about the right-hand side of the first formula of~(a) for a diagonal matrix.
\item \emph{Corollary~\ref{cor:kasner} on $\R^n$ with $t_1=\infty$} (\texttt{Target\_kasner\_variable}, \texttt{Target\_kasner\_exact}): for smooth functions $p_1,\dots,p_n:\R^n\to(-\infty,1)$ that are $2\pi$-periodic in each variable and satisfy $\nf(\diag(p_1(x),\dots,p_n(x)))>0$ for every $x$, the spacetime $(0,\infty)\times\R^n$ with $g=-\dd t^2+\sum_it^{2p_i(x)}(\dd x^i)^2$ is not past $C^0$-extendible; constant exponents are a special case. These two statements have their own formal proofs, which verify the hypotheses of the local argument directly on $\R^n$.
\item \emph{Three calibrations} (\texttt{Calib\_kasner\_member}, \texttt{Calib\_kasner\_one}, \texttt{Calib\_kasner\_p0}). With the same formal definitions, the metric $-\dd t^2+\sum_it^{2p_i}(\dd x^i)^2$ on $(0,\infty)\times\T^n$ with constant exponents $p_i<1$ and $\nf>0$ is a focusing Kasner-like big bang; so the formal class is not empty, and by the first item these spacetimes are not past $C^0$-extendible. And for $0<p<1$ the spacetimes $\bigl((0,\infty)\times\R,\ -\dd t^2+t^{2p}\dd x^2\bigr)$ and $\bigl((0,\infty)\times\R^2,\ -\dd t^2+t^{2p}\dd x^2+\dd y^2\bigr)$ \emph{are} past $C^0$-extendible. These are the examples of Proposition~\ref{prop:ext} with the circles replaced by lines. So the formal notion of extendibility is not vacuous, and in the formal statement for the exact metrics on $\R^n$ the condition $\nf>0$ cannot be dropped.
\end{itemize}

\paragraph{What is not.} The formal proof of Theorem~\ref{thm:main} is not a transcription of the proof printed here. According to the report of the run (\texttt{anc/lean/REPORT.md}), it follows Sections~\ref{sec:basic} to~\ref{sec:rest} in outline, each step being proved in the form that the formal argument needs: the connection of the frame and the limit of the rescaled curvature (Sections~\ref{sec:basic} and~\ref{sec:curv}); a uniform exponential chart with the lifting of curves (Sections~\ref{sec:exp} and~\ref{sec:chart}), for which the run built the theory of the geodesic equation with differentiable dependence on the initial data, the Jacobi equation and the Gauss lemma; and the part of the expansion in a boosted chart that it needs (Section~\ref{sec:rest}). It replaces the lower bound for the volume of a small diamond (Section~\ref{sec:lower}) and the comparison of volumes in Section~\ref{sec:proof} by a test with four points that uses time separations only: three points on a timelike axis and one point off it. In a continuous extension the rescaled second-order corrections to the squared separations would have to be, up to an error that tends to zero, an affine function of the position on the axis, so that their second difference tends to zero. The curvature of the model makes them quadratic, with a coefficient that is a positive multiple of a transverse tidal component, and that component is positive by the focusing condition. Hence the formal check confirms the statement of Theorem~\ref{thm:main}. It does not certify the arguments of Sections~\ref{sec:flat} to~\ref{sec:proof} as written, in particular not Proposition~\ref{prop:lower}; these remain checked by AI referees only. Not formalised at all: Corollary~\ref{cor:cover}; Corollary~\ref{cor:kasner} on the torus with exponents that vary, and for finite $t_1$; Theorem~\ref{thm:einstein} and all of Section~\ref{sec:einstein}; parts (a) and (d) of Lemma~\ref{lem:sign}; the examples and propositions of Section~\ref{sec:limits} other than the calibrations above; and Remark~\ref{rem:c1}. In particular, that the solutions of the Einstein equations of Theorem~\ref{thm:einstein} belong to the class, which is what connects Theorem~\ref{thm:main} with the works on stable Big Bang formation, is not machine-checked. That the frozen definitions say what Definitions~\ref{def:class} and~\ref{def:focus} say was judged by AI systems only: by the system that wrote them, by its separate reviewer, and by Claude. The comparison is recorded in \texttt{anc/lean/AUDIT.md}. No human has read the formal statements or the formal proofs.

\subsection{Conventions}\label{sec:conv}

Let $(M,g)$ be a time-oriented spacetime of dimension $d=n+1$. A \emph{timelike path} in $M$ is a piecewise $C^1$ curve all of whose one-sided tangent vectors are timelike and future directed. For $P,R\in M$ we write $P\ll R$ if there is a timelike path in $M$ from $P$ to $R$, and put $I(P,R)=\{B\in M:\ P\ll B\ll R\}$. This set is open: in a chart around $B$, the last piece of a path into $B$ and the first piece of a path out of $B$ can be redirected to any point $B'$ close to $B$ (after replacing the ends of the two paths by short coordinate segments, which are timelike by continuity), and they remain timelike because the condition on the tangent is open. For $P\ll R$, $T(P,R)$ is the supremum of the $g$-lengths of the timelike paths in $M$ from $P$ to $R$, and $V(P,R)$ is the volume of $I(P,R)$ with respect to the volume measure of $g$. Throughout,
\[
d=n+1,\qquad\nu=\frac{n+1}{2},\qquad c_n=\frac{\omega_n}{(n+1)2^n},
\]
where $\omega_n$ is the volume of the unit ball in $\R^n$; $c_n$ is the volume of the diamond between two points of Minkowski space at unit time separation. Points of $\R^{1+n}=\R\times\R^n$ are written $(x_0,\vec x)$; $E_0=(1,0,\dots,0)$; $\eta=\diag(-1,1,\dots,1)$ is the Minkowski form; $|\cdot|$ is the Euclidean norm of vectors, and also of arrays of components of tensors; $\|\cdot\|$ is the operator norm of matrices and bilinear forms. $B_r$ is the open ball of radius $r$ about $0$, in $\R^n$ or in $\R^{1+n}$ as the context shows. The curvature tensor of a metric $g$ is
\[
R(X,Y)Z=\nabla_X\nabla_YZ-\nabla_Y\nabla_XZ-\nabla_{[X,Y]}Z,\qquad\Riem(X,Y,Z,W)=g\bigl(R(X,Y)Z,W\bigr),
\]
its Ricci tensor is $\Ric(Y,Z)=\tr\bigl(X\mapsto R(X,Y)Z\bigr)$, and $\Scal$ is the trace of $\Ric$. An \emph{algebraic curvature tensor} on $\R^{1+n}$ is a $4$-linear form $\cR$ with $\cR(X,Y,Z,W)=-\cR(Y,X,Z,W)=-\cR(X,Y,W,Z)=\cR(Z,W,X,Y)$; its Ricci form and scalar are $\Ric_\cR(Y,Z)=\sum_{a,b}\eta^{ab}\cR(\epsilon_a,Y,Z,\epsilon_b)$ and $\Scal_\cR=\sum_{a,b}\eta^{ab}\Ric_\cR(\epsilon_a,\epsilon_b)$, with $(\epsilon_a)$ the standard basis. Indices $I,J,K,L$ and $i,j,l,m$ run from $1$ to $n$, indices $a,b,c,e$ from $0$ to $n$ (the letter $a$ also labels the patches $U_a$; no confusion will arise), and repeated spatial indices are summed.
\section{Cones, flat diamonds and boosts}\label{sec:flat}

The first two lemmas are \cite[Lemmas~2.1 and~2.2]{P2}; we repeat the short proofs.

\begin{lemma}\label{lem:cone}
Let $k$ be a symmetric bilinear form on $\R^{1+n}$ with $\|k-\eta\|\le e\le1/8$, and put $L=L_e=\sqrt{(1+e)/(1-e)}\le6/5$. For $U=(a,\vec b)\in\R\times\R^n$,
\begin{equation}\label{eq:cone}
(1-e)\bigl(a^2-L^2|\vec b|^2\bigr)\ \le\ -k(U,U)\ \le\ (1+e)\bigl(a^2-|\vec b|^2/L^2\bigr).
\end{equation}
Consequently:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $k$ is a Lorentzian form; every $k$-timelike vector has $a\neq0$ and $|\vec b|<L|a|$; every vector with $|\vec b|<|a|/L$ is $k$-timelike; and the $k$-timelike vectors with $a>0$ form one of the two components of the set of $k$-timelike vectors.
\item The matrix of $k$ in the standard basis satisfies $(1-e)^\nu\le\sqrt{|\det k|}\le(1+e)^\nu$.
\end{enumerate}
\end{lemma}

\begin{proof}
Since $|k(U,U)-\eta(U,U)|\le e(a^2+|\vec b|^2)$ and $-\eta(U,U)=a^2-|\vec b|^2$, we get $-k(U,U)\le(1+e)a^2-(1-e)|\vec b|^2$ and $-k(U,U)\ge(1-e)a^2-(1+e)|\vec b|^2$, which is \eqref{eq:cone}. The form $k$ is negative on $(1,0)$ and positive definite on $\{a=0\}$, so it has signature $(1,n)$. The other statements of (a) follow from \eqref{eq:cone}; the set of timelike vectors of a Lorentzian form has two components, and the sign of $a$, which does not vanish on it, separates them. For (b), the eigenvalues of the symmetric matrix of $k$ differ from those of $\eta$ by at most $e$, so one of them lies in $[-1-e,-1+e]$ and $n$ of them lie in $[1-e,1+e]$, and $n+1=2\nu$.
\end{proof}

For $L>0$ and $p,q\in\R^{1+n}$ let
\[
\cD_L(p,q)=\bigl\{x\in\R^{1+n}:\ |\vec x-\vec p|<L(x_0-p_0),\ \ |\vec q-\vec x|<L(q_0-x_0)\bigr\}
\]
be the flat diamond with tips $p,q$ whose cones have slope $L$.

\begin{lemma}\label{lem:diamond}
Let $q-p=(l,z)$ with $l>0$. If $|z|<Ll$, the Lebesgue measure of $\cD_L(p,q)$ is $c_nL^n\bigl(l^2-|z|^2/L^2\bigr)^\nu$. If $|z|\ge Ll$, the set $\cD_L(p,q)$ is empty.
\end{lemma}

\begin{proof}
The map $(x_0,\vec x)\mapsto(x_0,\vec x/L)$ sends $\cD_L(p,q)$ to a diamond with cones of slope $1$ and tips at separation $(l,z/L)$, and divides the measure by $L^n$. So let $L=1$. If $|z|\ge l$ the two cones do not meet. If $|z|<l$, a Lorentz boost, which has determinant $1$ and preserves the cones, takes the separation to $(\sqrt{l^2-|z|^2},0)$, and a dilation reduces to the separation $(1,0)$. The measure of $\cD_1(0,(1,0))$ is $2\int_0^{1/2}\omega_nt^n\,\dd t=\omega_n/((n+1)2^n)=c_n$.
\end{proof}

For $v\in\R^n$ with $|v|<1$ let $\gamma_v=(1-|v|^2)^{-1/2}$ and let $\Lambda_v$ be the boost with velocity $v$: $\Lambda_0$ is the identity, and for $v\neq0$, with $\omega=v/|v|$,
\[
\Lambda_v(x_0,\vec x)=\Bigl(\gamma_v\bigl(x_0+v\cdot\vec x\bigr),\ \ \vec x+\bigl[(\gamma_v-1)\,\omega\cdot\vec x+\gamma_v|v|\,x_0\bigr]\omega\Bigr).
\]
It preserves $\eta$, and $\Lambda_vE_0=\gamma_v(1,v)$. Its matrix is symmetric, with the eigenvalues $\gamma_v(1+|v|)$ and $\gamma_v(1-|v|)$ on the plane spanned by $E_0$ and $(0,\omega)$ and the eigenvalue $1$ on the orthogonal complement of that plane; so $\|\Lambda_v\|=\gamma_v(1+|v|)\le2\gamma_v$. For $0\le w<1$,
\begin{equation}\label{eq:addition}
\Lambda_v(1,w\omega)=\gamma_v\bigl(1+w|v|\bigr)\Bigl(1,\ \frac{w+|v|}{1+w|v|}\,\omega\Bigr),
\end{equation}
where for $v=0$ the unit vector $\omega$ is arbitrary.

\begin{lemma}\label{lem:boost}
Let $\rho$ be a $4$-linear form on $\R^{1+n}$ that is antisymmetric in its first two and in its last two arguments, and let $|\rho|$ be the Euclidean norm of the array of its components in the standard basis. Then for $|v|<1$ the form $\Lambda_v^*\rho(u_1,u_2,u_3,u_4)=\rho(\Lambda_vu_1,\Lambda_vu_2,\Lambda_vu_3,\Lambda_vu_4)$ satisfies
\[
|\Lambda_v^*\rho|\le4\gamma_v^2\,|\rho| .
\]
\end{lemma}

\begin{proof}
The norm $|\rho|$ is the same in every basis that is orthonormal for the Euclidean inner product. Choose such a basis $(b_c)$ of eigenvectors of $\Lambda_v$, with eigenvalues $\mu_c$. Then $\Lambda_v^*\rho(b_c,b_{c'},b_e,b_{e'})=\mu_c\mu_{c'}\mu_e\mu_{e'}\,\rho(b_c,b_{c'},b_e,b_{e'})$, and this vanishes unless $c\neq c'$ and $e\neq e'$. For $c\neq c'$ the product $\mu_c\mu_{c'}$ is one of $\gamma_v(1+|v|)\cdot\gamma_v(1-|v|)=1$, $\gamma_v(1+|v|)$, $\gamma_v(1-|v|)$ and $1$, hence at most $2\gamma_v$.
\end{proof}

In words: a boost can stretch a vector by the factor $\gamma_v(1+|v|)$, but it stretches a two-vector by at most the same factor and not by its square, because the product of the large and the small eigenvalue is $1$.

\section{First consequences of the definition}\label{sec:basic}

In this section and in Sections~\ref{sec:curv} to~\ref{sec:lower}, $(M,g)$ is the spacetime of a Kasner-like big bang, with $n\ge1$; the focusing condition is not used before Section~\ref{sec:proof}. Replacing $\vp(t)$ by $\sup_{0<t'\le t}\vp(t')$ and decreasing $t_0$, we may and do assume that $\vp$ is non-decreasing and $\vp\le1/2$. Then $1/2\le\alpha\le3/2$ on $(0,t_0]\times N$. We put $a_I=e_I(\log\alpha)$.

\begin{lemma}\label{lem:conn}
On $(0,t_1)\times U_a$,
\begin{equation}\label{eq:conn}
\nabla_{e_0}e_0=a_Ie_I,\qquad\nabla_{e_0}e_I=a_Ie_0,\qquad\nabla_{e_I}e_0=k_{IJ}e_J,\qquad\nabla_{e_I}e_J=k_{IJ}e_0+\gamma_{IJL}e_L,
\end{equation}
$k_{IJ}=k_{JI}$ and $\gamma_{IJL}=-\gamma_{ILJ}$. If $X,Y$ are tangent vectors of $N$ at $x$, then $\partial_t\bigl(h_t(X,Y)\bigr)=2\alpha\,k(X,Y)$, where $k(X,Y)=g(\nabla_Xe_0,Y)$ is the second fundamental form of the slice, so that $k(e_I,e_J)=k_{IJ}$.
\end{lemma}

\begin{proof}
Since $e_I$ is tangent to the slices, $[\partial_t,e_I]$ is tangent to the slices and $[e_0,e_I]=\alpha^{-1}[\partial_t,e_I]+a_Ie_0$. Hence $g([e_0,e_I],e_0)=-a_I$. As $g(e_0,e_0)=-1$, we have $g(\nabla_Xe_0,e_0)=0$ for all $X$, so $g(\nabla_{e_0}e_I,e_0)=g(\nabla_{e_I}e_0+[e_0,e_I],e_0)=-a_I$. With the Fermi--Walker condition this gives $\nabla_{e_0}e_I=a_Ie_0$, and then $g(\nabla_{e_0}e_0,e_I)=-g(e_0,\nabla_{e_0}e_I)=a_I$. The third formula is the definition of $k_{IJ}$ together with $g(\nabla_{e_I}e_0,e_0)=0$, and the fourth follows from $g(\nabla_{e_I}e_J,e_0)=-g(e_J,\nabla_{e_I}e_0)=-k_{IJ}$. The symmetry of $k$ follows from $k_{IJ}-k_{JI}=-g(e_0,[e_I,e_J])=0$, and the antisymmetry of $\gamma$ from $g(e_J,e_L)=\delta_{JL}$. Finally extend $X,Y$ to vector fields on $N$, regarded as vector fields on $M$ that commute with $\partial_t$. Then $\partial_tg(X,Y)=g(\nabla_X\partial_t,Y)+g(X,\nabla_Y\partial_t)$, and $g(\nabla_X(\alpha e_0),Y)=\alpha\,g(\nabla_Xe_0,Y)$ because $g(e_0,Y)=0$.
\end{proof}

\begin{lemma}\label{lem:glue}
On $U_a\cap U_b$ the frames of the two patches are related by $e^{(a)}_I=O_{IJ}\,e^{(b)}_J$ with an orthogonal matrix $O$ that depends continuously on $x$ and does not depend on $t$, and $\kappa^{(a)}=O\kappa^{(b)}O^{\mathsf T}$. Consequently the eigenvalues $p_1(x)\le\dots\le p_n(x)$ of $\kappa(x)$ and the number $\nf(\kappa(x))$ are well defined continuous functions on $N$, and there are numbers
\[
M_*<1\le M_\kappa\qquad\text{with}\qquad -M_\kappa\le p_i(x)\le M_*\ \text{ for all }x\in N\text{ and all }i.
\]
\end{lemma}

\begin{proof}
The matrix $O_{IJ}=g(e^{(a)}_I,e^{(b)}_J)$ is orthogonal. By \eqref{eq:conn}, $\nabla_{e_0}e^{(a)}_I$ and $\nabla_{e_0}e^{(b)}_J$ are multiples of $e_0$, so $e_0(O_{IJ})=0$. Since $k$ is a tensor, $k^{(a)}_{IJ}=O_{IK}O_{JL}k^{(b)}_{KL}$; multiply by $t$ and let $t\to0$. The ordered eigenvalues of a symmetric matrix are continuous functions of the matrix and do not change under conjugation, $\nf$ is a continuous function of the eigenvalues, $N$ is compact, and (v) holds.
\end{proof}

Since the eigenvalues of $\kappa(x)$ lie in $[-M_\kappa,M_\kappa]$, $|\kappa_{IJ}(x)|\le M_\kappa$ for all $I,J$, and so $|t\,k_{IJ}|\le M_\kappa+\tfrac12\le\tfrac32M_\kappa$ on $(0,t_0]\times U_a$. We fix a number $q$ with
\[
\max(M_*,0)<q<1 .
\]

\begin{lemma}\label{lem:expand}
There is $t_2\in(0,t_0]$ such that for all $0<t\le v\le t_2$, as quadratic forms on the tangent spaces of $N$,
\begin{equation}\label{eq:expand}
h_v\ \le\ (v/t)^{2q}\,h_t .
\end{equation}
\end{lemma}

\begin{proof}
The entries of the matrix $\alpha\,t\,k-\kappa$ are bounded by $|\alpha-1|\,|t\,k_{IJ}|+|t\,k_{IJ}-\kappa_{IJ}|\le3M_\kappa\vp(t)$, so its operator norm is at most $3nM_\kappa\vp(t)$. Choose $t_2$ with $3nM_\kappa\vp(t_2)\le q-M_*$. Then for $t\le t_2$ the eigenvalues of $(\alpha\,t\,k_{IJ})$ are at most $q$. Let $X$ be a tangent vector of $N$ at $x$. By Lemma~\ref{lem:conn}, written in the frame of a patch that contains $x$, $t\,\partial_t\bigl(h_t(X,X)\bigr)=2\alpha\,t\,k(X,X)\le2q\,h_t(X,X)$. Integrate $\partial_t\log h_t(X,X)$ from $t$ to $v$.
\end{proof}

Let $h_{\rm ref}=h_{t_2}$, a Riemannian metric of class $C^3$ on $N$, and let $d_{\rm ref}$ be its distance function.

\begin{lemma}\label{lem:speed}
Along a timelike path in $M$ the coordinate $t$ increases strictly. If $(t,x)$ and $(t',x')$ lie on a timelike path, the first one earlier on the path, and $t'\le t_2$, then
\[
d_{\rm ref}(x,x')\le C_{\rm ref}\bigl(t'^{\,1-q}-t^{1-q}\bigr),\qquad C_{\rm ref}=\frac{3\,t_2^{\,q}}{2(1-q)} .
\]
\end{lemma}

\begin{proof}
Write the path as $\tau\mapsto(t(\tau),x(\tau))$. Its tangents are timelike and future directed, so $\dot t>0$ and $h_t(\dot x,\dot x)<\alpha^2\dot t^2$. By \eqref{eq:expand}, $h_{\rm ref}\le(t_2/t)^{2q}h_t$ for $t\le t_2$, so $h_{\rm ref}(\dot x,\dot x)^{1/2}<\tfrac32\,t_2^{\,q}\,t^{-q}\,\dot t$. Integrate.
\end{proof}

Only the first statement of Lemma~\ref{lem:speed} is used below. The second shows that along a past-inextendible timelike path the point $x$ converges as $t\to0$.

\subsection*{Rescaling}

For $s>0$ let
\[
g_s=s^{-2}g,\qquad u=t/s,\qquad g_s^+=s^{-2}\bigl(\alpha^2\dd t^2+h_t\bigr).
\]
The Riemannian metric $g_s^+$ is the \emph{observer metric} at scale $s$; we write $|X|_{\obs}$ for the norm of a tangent vector with respect to it, and call the length of a curve with respect to it its \emph{observer length} (at scale $s$). The metrics $g$ and $g_s$ have the same Levi-Civita connection and the same geodesics, and lengths and volumes for $g$ are $s$ and $s^d$ times those for $g_s$. On a patch, the frame
\[
f_c=s\,e_c\qquad(c=0,1,\dots,n)
\]
is orthonormal for $g_s$ (with $f_0$ timelike) and for $g_s^+$. So $|X|_{\obs}$ is the Euclidean norm of the components of $X$ in the frame $f$, and it does not depend on the patch.

We now fix the patches. Choose compact sets $K_a\subset U_a$ whose interiors cover $N$, a number $\varrho>0$ such that every ball of $d_{\rm ref}$-radius $\varrho$ lies in one of the sets $K_a$ (a Lebesgue number of the cover by the interiors), and a non-decreasing function $\omega_\kappa:(0,\infty)\to[0,\infty)$ with $\omega_\kappa(\delta)\to0$ as $\delta\to0$ such that $|\kappa(x)-\kappa(x')|\le\omega_\kappa(d_{\rm ref}(x,x'))$ whenever $x,x'$ lie in the same $K_a$ (the matrices taken in the frame of the patch $a$); since $|\kappa|\le nM_\kappa$ we may take $\omega_\kappa\le2nM_\kappa$. For every $x\in N$ fix an index $a(x)$ with $\{x':d_{\rm ref}(x,x')<\varrho\}\subset K_{a(x)}$. Put
\[
\delta(s)=(2t_2)^q\,s^{1-q},\qquad\rho(s)=\vp(2s)+\omega_\kappa(\delta(s)),
\]
and let $s_1\in(0,t_2/2)$ be so small that $\delta(s_1)<\varrho$. Then $\rho$ is non-decreasing and $\rho(s)\to0$ as $s\to0$. For $s\le s_1$ and $x_A\in N$ we call $A=(s,x_A)$ a \emph{base point}, we use the frames $e$ and $f$ of the patch $a(x_A)$, and we put
\[
\mathcal Z(A)=\bigl\{(t,x)\in M:\ |t/s-1|\le\tfrac12,\ \ d_{\rm ref}(x,x_A)\le\tfrac14\delta(s)\bigr\},\qquad J=J_A=\kappa(x_A).
\]
This is a compact subset of $(0,t_2)\times K_{a(x_A)}$. \emph{Constants} $C,C',C_1,\dots$ depend only on $n$ and $M_\kappa$ unless said otherwise; in particular they do not depend on $s$ or on the base point.

\begin{lemma}\label{lem:slab}
Let $A=(s,x_A)$ be a base point. A piecewise $C^1$ path that starts at $A$ and has observer length $\ell\le1/4$ at scale $s$ lies in $\mathcal Z(A)$; more precisely $|u-1|\le2\ell$ and $d_{\rm ref}(x,x_A)\le\delta(s)\,\ell$ along it. A timelike path from $A$ to a point with $t\le(1+\lambda)s$, where $0<\lambda\le1/12$, has observer length at most $3\lambda$.
\end{lemma}

\begin{proof}
Let $c:[0,1]\to M$ be the path and let $\tau_*$ be the supremum of the $\tau$ with $c([0,\tau])\subset\mathcal Z(A)$. At a point of $\mathcal Z(A)$ a tangent vector $X=(\dot t,\dot x)$ satisfies $|\dot t|\le\alpha^{-1}s|X|_{\obs}\le2s|X|_{\obs}$ and $h_t(\dot x,\dot x)^{1/2}\le s|X|_{\obs}$, and $s/2\le t\le t_2$, so by \eqref{eq:expand} $h_{\rm ref}(\dot x,\dot x)^{1/2}\le(2t_2/s)^q\,s\,|X|_{\obs}=\delta(s)|X|_{\obs}$. Integrating gives $|u-1|\le2\ell'$ and $d_{\rm ref}(x,x_A)\le\delta(s)\ell'$ at $c(\tau)$ for $\tau\le\tau_*$, where $\ell'$ is the observer length of $c|_{[0,\tau]}$. If $\tau_*<1$, we may assume that $c$ is not constant on $[\tau_*,1]$; then $\ell'<\ell\le1/4$ at $\tau_*$, so $c(\tau_*)$ is an interior point of $\mathcal Z(A)$, against the choice of $\tau_*$. So $\tau_*=1$. For a timelike path, parametrised by $t\in[s,(1+\lambda)s]$, $|X|_{\obs}^2=s^{-2}(\alpha^2+h_t(\dot x,\dot x))<2s^{-2}\alpha^2\le\tfrac92s^{-2}$ as long as $t\le t_0$, so its observer length is at most $\tfrac3{\sqrt2}\lambda\le3\lambda$.
\end{proof}

\section{Curvature at the scale of the singularity}\label{sec:curv}

For a symmetric $n\times n$ matrix $J$ let $\cP(J)$ be the algebraic curvature tensor on $\R^{1+n}$ with
\begin{equation}\label{eq:model}
\cP(J)_{i00j}=(J-J^2)_{ij},\qquad\cP(J)_{ij0l}=0,\qquad\cP(J)_{ijlm}=J_{jl}J_{im}-J_{il}J_{jm},
\end{equation}
where $\cP_{abce}=\cP(\epsilon_a,\epsilon_b,\epsilon_c,\epsilon_e)$. The three families are compatible with the symmetries of an algebraic curvature tensor and determine all its components (those with three or four indices $0$ vanish). For $J=\diag(p_1,\dots,p_n)$, $u^{-2}\cP(J)$ is the array of the components of the curvature tensor of $-\dd u^2+\sum_iu^{2p_i}(\dd y^i)^2$ in the frame $\partial_u,u^{-p_i}\partial_{y^i}$; this follows from the formulas in the next proof.

\begin{proposition}\label{prop:curv}
There is a constant $C_0$ such that for every base point $A=(s,x_A)$, at every point of $\mathcal Z(A)$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item the connection coefficients $\Gamma^c_{ab}$ of the frame $f$, defined by $\nabla_{f_a}f_b=\Gamma^c_{ab}f_c$, satisfy $|\Gamma^c_{ab}|\le4M_\kappa$;
\item the components $R^{(s)}_{abce}=\Riem_s(f_a,f_b,f_c,f_e)$ of the curvature tensor of $g_s$ satisfy
\[
\bigl|R^{(s)}-u^{-2}\,\cP(J_A)\bigr|\le C_0\,\rho(s).
\]
\end{enumerate}
\end{proposition}

\begin{proof}
(a) By \eqref{eq:conn} the coefficients are $s\,a_I$, $s\,k_{IJ}$, $s\,\gamma_{IJL}$ or zero. On $\mathcal Z(A)$ we have $s\le2t$, so by (iv) they are bounded by $4\vp\le2$, $3M_\kappa$ and $2\vp\le1$.

(b) The metric $g$ is $C^3$ and the frame is $C^2$, so $a_I$ and $k_{IJ}$ are $C^2$ and $\gamma_{IJL}$ is $C^1$, and the curvature may be computed from \eqref{eq:conn}. Using $[e_i,e_0]=k_{il}e_l-a_ie_0$ and $[e_i,e_j]=(\gamma_{ijl}-\gamma_{jil})e_l$ one finds, for the components in the frame $e$ of the curvature tensor of $g$,
\begin{align*}
R_{i00j}&=e_ia_j-\gamma_{ijl}a_l+a_ia_j-e_0k_{ij}-k_{il}k_{lj},\\
R_{ij0l}&=\bigl[e_ik_{jl}+\gamma_{iml}k_{jm}-\gamma_{ijm}k_{ml}\bigr]-\bigl[i\leftrightarrow j\bigr],\\
R_{ijlm}&=\bigl[e_i\gamma_{jlm}+\gamma_{jlp}\gamma_{ipm}-\gamma_{ijp}\gamma_{plm}+k_{jl}k_{im}\bigr]-\bigl[i\leftrightarrow j\bigr].
\end{align*}
For instance $\nabla_{e_i}\nabla_{e_0}e_0=\nabla_{e_i}(a_le_l)$ has the $e_j$-component $e_ia_j+a_l\gamma_{ilj}$, $\nabla_{e_0}\nabla_{e_i}e_0=\nabla_{e_0}(k_{il}e_l)$ has the $e_j$-component $e_0k_{ij}$, and $\nabla_{[e_i,e_0]}e_0=k_{il}k_{lm}e_m-a_ia_le_l$; this gives the first line, and the other two are obtained in the same way. All other components follow from these by the symmetries of the curvature tensor. The curvature tensor of $g_s=s^{-2}g$, with all indices down, is $s^{-2}$ times that of $g$, so $R^{(s)}_{abce}=s^2R_{abce}=u^{-2}\,t^2R_{abce}$.

Now estimate $t^2R_{abce}$ on $\mathcal Z(A)$, where $t\le2s$ and hence $\vp(t)\le\vp(2s)$. By \eqref{eq:lapse}, $|t\,a_I|\le2\vp$ and $|t^2e_Ia_J|=|t^2e_Ie_J\alpha/\alpha-(te_I\alpha)(te_J\alpha)/\alpha^2|\le6\vp$. Since $e_0=\alpha^{-1}\partial_t$,
\[
t^2e_0k_{ij}=\alpha^{-1}\bigl(t\,\partial_t(t\,k_{ij})-t\,k_{ij}\bigr),
\]
so by \eqref{eq:lapse} and \eqref{eq:k}, $-t^2e_0k_{ij}-(tk_{il})(tk_{lj})$ differs from $\kappa_{ij}-\kappa_{il}\kappa_{lj}$ by at most $C\vp$; the time derivative of $\alpha$ does not enter. With \eqref{eq:gamma}, $|t^2R_{i00j}-(\kappa-\kappa^2)_{ij}|\le C\vp$. In the second line every term contains a factor $t\,e_i(t\,k_{jl})$ or $t\gamma$, so $|t^2R_{ij0l}|\le C\vp$. In the third line, $|t^2R_{ijlm}-(\kappa_{jl}\kappa_{im}-\kappa_{il}\kappa_{jm})|\le C\vp$. Here $\kappa$ is evaluated at the point $x$, and $|\kappa(x)-J_A|\le\omega_\kappa(\delta(s))$ on $\mathcal Z(A)$. Since $|\kappa|\le nM_\kappa$ and $u^{-2}\le4$, the claim follows.
\end{proof}

\section{A uniform exponential chart}\label{sec:exp}

Let $A=(s,x_A)$ be a base point. For $V\in\R^{1+n}$ we put
\[
\Phi_A(V)=\exp_A\Bigl(\sum_cV^cf_c(A)\Bigr),\qquad G_V(z)=\Phi_A(zV),
\]
where $\exp$ is the exponential map of $g$ (equivalently of $g_s$), whenever this is defined. The Christoffel symbols of $g$ are of class $C^2$, so the geodesic flow is of class $C^2$, and $\Phi_A(V)$ is a $C^2$ function of $V$ and, through $f_c(A)=s\,e_c(s,x_A)$, a $C^1$ function of $(s,V)$ for fixed $x_A$.

\begin{lemma}\label{lem:geo}
There are constants $r_1\in(0,1/16]$ and $C$ such that for every base point $A$ and every $V$ with $|V|\le r_1$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $G_V$ is defined on $[0,1]$ and lies in $\mathcal Z(A)$; the components $\xi(z)$ of $\dot G_V(z)$ in the frame $f$ satisfy $|\xi(z)|\le2|V|$; and $|u(G_V(z))-1|\le4|V|z$.
\item Let $\bar E_c(z)$ be the parallel transport of $f_c(A)$ along $G_V$, and write $\bar E_c(z)=\Pi^b{}_c(z)f_b$. Then $\|\Pi(z)-I\|\le C|V|$.
\end{enumerate}
\end{lemma}

\begin{proof}
In the frame $f$ the geodesic equation is $\dot\xi^e=-\Gamma^e_{ab}\xi^a\xi^b$. By Proposition~\ref{prop:curv}(a), $|\dot\xi|\le C_\Gamma|\xi|^2$ with $C_\Gamma=4M_\kappa(n+1)^{3/2}$, as long as the geodesic is in $\mathcal Z(A)$. Let $r_1=\min(1/16,1/(4C_\Gamma))$. Then $|\xi(z)|\le|V|/(1-C_\Gamma|V|z)<2|V|$ for $z\le1$, the observer length of $G_V|_{[0,z]}$ is at most $2|V|z\le1/8$, and by Lemma~\ref{lem:slab} the geodesic stays in a compact subset of the interior of $\mathcal Z(A)$. A geodesic with bounded velocity in a compact set can be continued, so $G_V$ is defined on $[0,1]$ with these bounds. Since $\dd t(f_0)=s/\alpha$ and $\dd t(f_I)=0$, $\dd u/\dd z=\xi^0/\alpha$, which gives the last statement of (a). For (b), $\dot\Pi^b{}_c=-\Gamma^b_{ae}\xi^a\Pi^e{}_c$ with a coefficient matrix of norm at most $2C_\Gamma|V|\le1/2$, and $\Pi(0)=I$.
\end{proof}

\begin{lemma}\label{lem:jacobi}
Let $A$ be a base point, $|V|\le r_1$ and $U\in\R^{1+n}$. Then $\dd\Phi_A|_V(U)=\sum_cj^c(1)\bar E_c(1)$, where $j:[0,1]\to\R^{1+n}$ is the solution of
\begin{equation}\label{eq:jacobi}
j(0)=0,\qquad j'(0)=U,\qquad (j^e)''=-\eta^{ee}\sum_{a,b,c}\Riem_s\bigl(\bar E_b,\bar E_a,\bar E_c,\bar E_e\bigr)\big|_{G_V(z)}\,V^aV^c\,j^b .
\end{equation}
There are constants $C_J$ and $r_2\in(0,r_1]$ such that
\[
\sup_z|j(z)|\le2|U|,\qquad|j(1)-U|\le C_J|V|^2|U|,
\]
and such that for $|V|<r_2$ the components of $\dd\Phi_A|_V(U)$ in the frame $f$ differ from $U$ by at most $C_J|V||U|\le\tfrac12|U|$. In particular $\Phi_A$ is a local $C^1$ diffeomorphism on $B_{r_2}$, and
\begin{equation}\label{eq:bilip}
\tfrac12|U|\le\bigl|\dd\Phi_A|_V(U)\bigr|_{\obs}\le2|U|\qquad(|V|<r_2).
\end{equation}
\end{lemma}

\begin{proof}
The field $\mathcal J(z)=\partial_\epsilon\Phi_A(z(V+\epsilon U))|_{\epsilon=0}$ along $G_V$ satisfies $\mathcal J(0)=0$, $\nabla_z\mathcal J(0)=\sum U^cf_c(A)$, $\mathcal J(1)=\dd\Phi_A|_V(U)$ and the Jacobi equation $\nabla_z\nabla_z\mathcal J=-R(\mathcal J,\dot G_V)\dot G_V$; the derivation of this equation from the geodesic equation needs only $C^1$ Christoffel symbols, see the proof of \cite[Proposition~6.2]{P2}. The frame $\bar E$ is parallel and orthonormal for $g_s$, and $\dot G_V=\sum V^c\bar E_c$ because both sides are parallel. Taking the $g_s$-inner product of the Jacobi equation with $\bar E_e$ gives \eqref{eq:jacobi} for the components of $\mathcal J=\sum j^c\bar E_c$. By Proposition~\ref{prop:curv}(b) the components of $\Riem_s$ in the frame $f$ are bounded by a constant on $\mathcal Z(A)$ (note that $|\cP(J)|\le C$ and $\rho\le C$), and by Lemma~\ref{lem:geo}(b) so are those in the frame $\bar E$. So $|j''|\le C'|V|^2|j|$. From $j(z)=zU+\int_0^z(z-z')j''(z')\,\dd z'$ we get $\sup|j|\le|U|+\tfrac12C'|V|^2\sup|j|$, hence $\sup|j|\le2|U|$ if $C'r_1^2\le1$ (decrease $r_1$ if necessary), and then $|j(1)-U|\le C'|V|^2|U|$. The components of $\dd\Phi_A|_V(U)$ in the frame $f$ are $P(1)j(1)$, and $\|P(1)-I\|\le C|V|$. The rest follows, with the inverse function theorem.
\end{proof}

\begin{lemma}[Lifting]\label{lem:lift}
Let $A$ be a base point and let $c:[0,1]\to M$ be a piecewise $C^1$ path with $c(0)=A$ and observer length $\ell<r_2/2$. Then there is a unique continuous $\hat c:[0,1]\to B_{r_2}$ with $\hat c(0)=0$ and $\Phi_A\circ\hat c=c$. It is piecewise $C^1$ and $|\hat c(\tau)|\le2\,\ell\bigl(c|_{[0,\tau]}\bigr)$.
\end{lemma}

\begin{proof}
Two lifts agree on a subset of $[0,1]$ that contains $0$, is closed, and is open because $\Phi_A$ is locally injective; so lifts are unique, also on subintervals $[0,\tau]$. A lift on $[0,\tau]$ is piecewise $C^1$ with $|\hat c'|\le2|c'|_{\obs}$ by \eqref{eq:bilip}, which gives the bound on $|\hat c|$. Let $\tau_*$ be the supremum of the $\tau$ for which a lift on $[0,\tau]$ exists. The lifts fit together to a lift on $[0,\tau_*)$, which is Lipschitz with values in the closed ball of radius $2\ell<r_2$, so it has a limit $V_*$ at $\tau_*$, with $|V_*|\le2\ell$ and $\Phi_A(V_*)=c(\tau_*)$. A local inverse of $\Phi_A$ near $V_*$ continues the lift beyond $\tau_*$ unless $\tau_*=1$, and shows that the lift exists on $[0,1]$.
\end{proof}

The next proposition excludes that $\Phi_A$ wraps around a short closed curve. Curvature bounds do not exclude this by themselves: in the rescaled metric the slice through $A$ may be very small in some directions. The proof transports the question to a fixed later time.

\begin{proposition}\label{prop:inj}
There are numbers $s_*\in(0,s_1)$ and $r_0\in(0,r_2]$, depending on the given big bang, such that for every base point $A=(s,x_A)$ with $s\le s_*$:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\Phi_A$ is injective on $B_{r_0}$, hence a $C^1$ diffeomorphism of $B_{r_0}$ onto an open neighbourhood $\cN(A)$ of $A$. We write $\log_A:\cN(A)\to B_{r_0}$ for its inverse.
\item Every piecewise $C^1$ path from $A$ of observer length $\ell<r_0/2$ lies in $\cN(A)$, and $|\log_AP|\le2\ell$ for its end point $P$.
\end{enumerate}
\end{proposition}

\begin{proof}
Let $s_*=s_1/2$.

\emph{Step 1: the slice $t=s_*$.} We claim that there is $r_*\in(0,r_2]$ such that $\Phi_{A_*}$ is injective on $B_{r_*}$ for every $A_*=(s_*,x)$, $x\in N$. Consider the map $\mathcal E(x,X)=(x,\exp_{(s_*,x)}X)$, defined for $x\in N$ and tangent vectors $X$ of $M$ at $(s_*,x)$ of small norm, with values in $N\times M$. It is of class $C^1$, and at the points $(x,0)$ its differential is invertible. By the inverse function theorem every $x\in N$ has a neighbourhood $O_x$ and a number $\delta_x>0$ such that $\mathcal E$ is injective on the set of $(x',X)$ with $x'\in O_x$ and $|X|_{\obs}<\delta_x$ (observer norm at scale $s_*$). Cover the compact manifold $N$ by finitely many $O_x$ and let $r_*$ be the smallest of the corresponding $\delta_x$ and $r_2$. Since $|\sum V^cf_c|_{\obs}=|V|$, the claim follows.

\emph{Step 2: loops are lifted to loops.} Put $\ell_0=r_*/16$. Let $A=(s,x_A)$ with $s\le s_*$ and let $c(\tau)=(t(\tau),x(\tau))$, $0\le\tau\le1$, be a piecewise $C^1$ loop at $A$ of observer length less than $\ell_0$ at scale $s$. We show that its lift $\hat c$ of Lemma~\ref{lem:lift} satisfies $\hat c(1)=0$. For $\sigma\in[s,s_*]$ let
\[
A_\sigma=(\sigma,x_A),\qquad c_\sigma(\tau)=\bigl(\sigma\,t(\tau)/s,\ x(\tau)\bigr).
\]
This is a loop at the base point $A_\sigma$, which has the same patch $a(x_A)$ as $A$. Along $c$ we have $t\le3s/2$ by Lemma~\ref{lem:slab}, so the times $\sigma t/s$ along $c_\sigma$ are at most $3s_*/2<t_2$. By \eqref{eq:expand}, and because $\alpha\le3/2\le3\alpha'$ for any two values $\alpha,\alpha'$ of the lapse at times below $t_0$,
\[
|\dot c_\sigma|^2_{\obs,\sigma}=\sigma^{-2}\Bigl(\alpha^2\frac{\sigma^2}{s^2}\dot t^2+h_{\sigma t/s}(\dot x,\dot x)\Bigr)\le s^{-2}\Bigl(9\,\alpha^2\dot t^2+\Bigl(\frac\sigma s\Bigr)^{2q-2}h_t(\dot x,\dot x)\Bigr)\le9\,|\dot c|^2_{\obs,s},
\]
where on the left $\alpha$ is evaluated at $c_\sigma(\tau)$, on the right at $c(\tau)$, and we used $q<1$ and $\sigma\ge s$. So the observer length of $c_\sigma$ at scale $\sigma$ is less than $3\ell_0<r_2/2$, and $c_\sigma$ has a lift $\hat c_\sigma$ through $\Phi_{A_\sigma}$ with $|\hat c_\sigma|\le6\ell_0<r_*$. Let $w(\sigma)=\hat c_\sigma(1)$. Then $\Phi_{A_\sigma}(w(\sigma))=A_\sigma=\Phi_{A_\sigma}(0)$.

The map $\Psi(\sigma,V)=(\sigma,\Phi_{A_\sigma}(V))$ is of class $C^1$ on $(0,s_1)\times B_{r_2}$, and its differential is invertible because that of $\Phi_{A_\sigma}$ is. So $\Psi$ is a local homeomorphism, and $\tau\mapsto(\sigma,\hat c_\sigma(\tau))$ is the lift through $\Psi$ of the path $\tau\mapsto(\sigma,c_\sigma(\tau))$, which depends continuously on $\sigma$. Lifts through a local homeomorphism depend continuously on the path: given $\sigma_0$, cover the compact set $\{(\sigma_0,\hat c_{\sigma_0}(\tau))\}$ by open sets $O_1,\dots,O_k$ on each of which $\Psi$ is a homeomorphism onto an open set, with $(\sigma_0,\hat c_{\sigma_0}(\tau))\in O_i$ for $\tau\in[\tau_{i-1},\tau_i]$, $0=\tau_0<\dots<\tau_k=1$. For $\sigma$ close to $\sigma_0$ the points $(\sigma,c_\sigma(\tau))$, $\tau\in[\tau_{i-1},\tau_i]$, lie in $\Psi(O_i)$, and applying $(\Psi|_{O_i})^{-1}$ piece by piece defines a lift of $c_\sigma$ starting at $(\sigma,0)$ that is uniformly close to the lift of $c_{\sigma_0}$ (the pieces fit at $\tau_i$ because the end point of one piece, being close to $(\sigma_0,\hat c_{\sigma_0}(\tau_i))$, lies in $O_{i+1}$, where $\Psi$ is injective). By uniqueness it is $(\sigma,\hat c_\sigma)$. Hence $w$ is continuous on $[s,s_*]$.

The set of $\sigma\in[s,s_*]$ with $w(\sigma)=0$ is closed. It is open: if $w(\sigma_0)=0$, then for $\sigma$ near $\sigma_0$ the points $(\sigma,w(\sigma))$ and $(\sigma,0)$ lie in a neighbourhood of $(\sigma_0,0)$ on which $\Psi$ is injective, and they have the same image. It contains $s_*$, by Step~1 and $|w(s_*)|<r_*$. Hence $w(s)=0$, that is, $\hat c(1)=0$.

\emph{Step 3.} Let $r_0=\ell_0/4$ and let $V_1,V_2\in B_{r_0}$ with $\Phi_A(V_1)=\Phi_A(V_2)$. The geodesic $G_{V_1}$ followed by $G_{V_2}$ in the reverse direction is a loop at $A$ of observer length less than $2|V_1|+2|V_2|<\ell_0$, by Lemma~\ref{lem:geo}. Its lift follows the segment from $0$ to $V_1$ and then some curve from $V_1$ to the end point, which is $0$ by Step~2. Read backwards, this second part is a lift of $G_{V_2}$ that starts at $0$; by uniqueness it is the segment from $0$ to $V_2$. So $V_1=V_2$. This proves (a), and (b) follows from Lemma~\ref{lem:lift}, since $2\ell<r_0$.
\end{proof}

\begin{lemma}[Gauss lemma]\label{lem:gauss}
Let $A$ be a base point with $s\le s_*$, $V\in B_{r_0}$ and $U\in\R^{1+n}$. Then
\[
g_s\bigl(\dot G_V(1),\dot G_V(1)\bigr)=\eta(V,V),\qquad g_s\bigl(\dd\Phi_A|_V(U),\dot G_V(1)\bigr)=\eta(U,V).
\]
Consequently, if $c$ is a $C^1$ curve in $\cN(A)$ and $W(\tau)=\log_Ac(\tau)$, then $\frac{\dd}{\dd\tau}\eta(W,W)=2\,g_s\bigl(\dot G_{W(\tau)}(1),c'(\tau)\bigr)$.
\end{lemma}

\begin{proof}
The first identity holds because $g_s(\dot G_V,\dot G_V)$ is constant. For the second, with $\mathcal J$ as in the proof of Lemma~\ref{lem:jacobi}, the function $\phi=g_s(\mathcal J,\dot G_V)$ has $\phi''=-\Riem_s(\mathcal J,\dot G_V,\dot G_V,\dot G_V)=0$, $\phi(0)=0$ and $\phi'(0)=\eta(U,V)$. The last statement is the chain rule.
\end{proof}

From now on we fix
\[
\lambda_0=r_0/8 .
\]

\begin{lemma}\label{lem:log}
Let $A=(s,x_A)$ be a base point with $s\le s_*$, let $0<\lambda\le\lambda_0$, and let $P\in M$ with $A\ll P$ and $t(P)\le(1+\lambda)s$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item Every timelike path from $A$ to $P$ lies in $\cN(A)$, and $W=\log_AP$ satisfies $|W|\le6\lambda$, $\eta(W,W)<0$ and $W^0>0$.
\item $T(A,P)=s\,D$ with $D=\sqrt{-\eta(W,W)}$, and $z\mapsto\Phi_A(zW)$ is a timelike path from $A$ to $P$ of this length.
\item $t(P)/s-1\le4|W|$.
\end{enumerate}
Conversely, if $W\in B_{r_0}$ with $\eta(W,W)<0$ and $W^0>0$, then $z\mapsto\Phi_A(zW)$ is a timelike path, so $A\ll\Phi_A(W)$.
\end{lemma}

\begin{proof}
A timelike path $c:[0,1]\to M$ from $A$ to $P$ has observer length at most $3\lambda<r_0/2$ by Lemma~\ref{lem:slab}, so by Proposition~\ref{prop:inj}(b) it lies in $\cN(A)$ and $W(\tau)=\log_Ac(\tau)$ has $|W|\le6\lambda$. The differential of $\log_A$ at $A$ sends $\sum V^cf_c$ to $V$, so $W(\tau)=\tau V_0+o(\tau)$, where $V_0$ are the components of $c'(0^+)$; as $V_0$ is timelike and future directed for $\eta$, so is $W(\tau)$ for small $\tau>0$. Let $\tau_*$ be the supremum of the $\tau'$ such that $W$ is timelike and future directed on $(0,\tau')$, and suppose that $W(\tau_*)$ is not. Then $\eta(W,W)<0$ on $(0,\tau_*)$ and $\eta(W,W)=0$ at $\tau_*$, so the left derivative of $\eta(W,W)$ at $\tau_*$ is non-negative. But $W(\tau_*)\neq0$, since $t$ increases along $c$ and $\Phi_A$ is injective; so $W(\tau_*)$ is null and future directed, the geodesic $G_{W(\tau_*)}$ has null future-directed tangents, and $g_s(\dot G_{W(\tau_*)}(1),c'(\tau_*^-))<0$, because $c'(\tau_*^-)$ is timelike and future directed. By Lemma~\ref{lem:gauss} the left derivative is negative, a contradiction. As the cone is open, $\tau_*=1$ and $W(\tau)$ is timelike and future directed for all $\tau\in(0,1]$. This proves (a). Now $D(\tau)=\sqrt{-\eta(W(\tau),W(\tau))}$ is positive on $(0,1]$, and by Lemma~\ref{lem:gauss}, $D'=-g_s(\dot G_W(1)/D,c')$ on each $C^1$ piece. The vector $\dot G_W(1)/D$ is a future-directed unit timelike vector for $g_s$, so by the reversed Cauchy--Schwarz inequality $D'\ge\sqrt{-g_s(c',c')}$. Integrating over $[\tau,1]$ and letting $\tau\to0$ shows that the $g_s$-length of $c$ is at most $D(1)$. The geodesic $G_W$ has $g_s$-length $D$ and timelike future-directed tangents (they are timelike of constant length, and future directed by continuity), which gives (b) and the converse statement. (c) is Lemma~\ref{lem:geo}(a).
\end{proof}

\begin{lemma}[Radial replacement]\label{lem:homotopy}
Let $A$, $\lambda$ and $P$ be as in Lemma~\ref{lem:log}, and let $c:[0,1]\to M$ be a timelike path from $A$ to $P$. For $\theta\in(0,1]$ let
\[
c_\theta(\tau)=\Phi_A\bigl(\tfrac\tau\theta\log_Ac(\theta)\bigr)\ \ (0\le\tau\le\theta),\qquad c_\theta(\tau)=c(\tau)\ \ (\theta\le\tau\le1),
\]
and let $c_0=c$. Then every $c_\theta$ is a timelike path in $M$ from $A$ to $P$, the map $(\theta,\tau)\mapsto c_\theta(\tau)$ is continuous on $[0,1]^2$, and $c_1$ is the geodesic $\tau\mapsto\Phi_A(\tau\log_AP)$.
\end{lemma}

\begin{proof}
By Lemma~\ref{lem:log}, applied to the point $c(\theta)$, the vector $\log_Ac(\theta)$ is timelike and future directed and the geodesic with this initial direction is a timelike path. For the continuity at $\theta=0$ note that $\log_Ac(\theta)\to0$ as $\theta\to0$, so that $c_\theta(\tau)$ and $c(\tau)$ are uniformly close to $A$ for $0\le\tau\le\theta$.
\end{proof}

Thus any two timelike paths from $A$ to $P$ can be deformed into each other through timelike paths from $A$ to $P$: both can be deformed into the same geodesic.
\section{What an extension forces}\label{sec:chart}

This section follows \cite[Sections~3 and~5]{P2}, which in turn follows \cite{P1}; the changes are that compactness of $N$ replaces the completeness assumption there, and that the deformation of timelike paths is Lemma~\ref{lem:homotopy}. Only the last step of the proof of Lemma~\ref{lem:limit} and Lemma~\ref{lem:W}(d) use properties of $M$ beyond the lemmas quoted.

For the rest of Sections~\ref{sec:chart} to~\ref{sec:proof} we fix a $C^0$-extension $\iota:M\to\Mt$, in the wider sense of Remark~\ref{rem:c1}, a point $\tilde p\in\partial^-\iota(M)$ and a curve $\tilde\gamma$ as in Definition~\ref{def:past}. The aim is a contradiction when the big bang is focusing.

The differential of $\iota$ is injective, because $\iota^*\gt=g$ is non-degenerate. As $M$ and $\Mt$ have the same dimension, $\iota$ is a local $C^1$ diffeomorphism. So $\iota(M)$ is open in $\Mt$ and $\iota$ is a $C^1$ diffeomorphism onto $\iota(M)$. \emph{We identify $M$ with $\iota(M)$.} Then $M$ is an open subset of $\Mt$, $\gt=g$ on $M$, the boundary point $\tilde p$ is not in $M$, and $\tilde\gamma|_{(0,1]}$ is a future-directed timelike curve in $M$.

\begin{lemma}\label{lem:limit}
The function $t(\tilde\gamma(\sigma))$ is increasing in $\sigma\in(0,1]$ and tends to $0$ as $\sigma\to0$.
\end{lemma}

\begin{proof}
It is increasing by Lemma~\ref{lem:speed}; let $t_*\ge0$ be its limit. If $t_*>0$, the points $\tilde\gamma(\sigma)$, $0<\sigma\le1$, lie in the compact subset $[t_*,t(\tilde\gamma(1))]\times N$ of $M$, so there are $\sigma_k\to0$ such that $\tilde\gamma(\sigma_k)$ converges to a point of $M$. But $\tilde\gamma(\sigma_k)\to\tilde p\notin M$, and limits in the Hausdorff space $\Mt$ are unique.
\end{proof}

\begin{lemma}\label{lem:chart}
Let $\kappa_0=\bigl(-\gt(\tilde\gamma'(0),\tilde\gamma'(0))\bigr)^{1/2}$ and $\beta(b)=\tilde\gamma(b/\kappa_0)$. There are numbers $b_0\in(0,\kappa_0]$ and $r_c>0$ and a $C^1$ diffeomorphism $\varphi$ from an open neighbourhood of $\tilde p$ in $\Mt$ onto $(-b_0,b_0)\times B_{r_c}$ such that $\varphi(\tilde p)=0$, $\varphi(\beta(b))=(b,0)$ for $0\le b<b_0$, and the components $\kt$ of $\gt$ with respect to $\varphi$ are continuous functions with $\kt(0)=\eta$.
\end{lemma}

\begin{proof}
This is \cite[Lemma~3.4]{P2}. Let $\psi$ be a smooth chart of $\Mt$ around $\tilde p$ with $\psi(\tilde p)=0$. In this chart let $u_0=(\psi\circ\beta)'(0)$, a unit timelike vector for $\gt_{\tilde p}$, and choose $u_1,\dots,u_n$ so that $(u_0,\dots,u_n)$ is an orthonormal basis for $\gt_{\tilde p}$. Put $\zeta(b)=\psi(\beta(b))$ for $b\ge0$ and $\zeta(b)=bu_0$ for $b<0$; this is a $C^1$ curve. The map $\Theta(b,z)=\zeta(b)+\sum_{i\ge1}z_iu_i$ is $C^1$ near $0$ and its differential at $0$ has the columns $u_0,\dots,u_n$. By the inverse function theorem it is a $C^1$ diffeomorphism between neighbourhoods of $0$, and $\varphi=\Theta^{-1}\circ\psi$ has the stated properties.
\end{proof}

From now on the domain of $\varphi$ is identified with $(-b_0,b_0)\times B_{r_c}$. Thus $\tilde p=0$, $\beta(b)=(b,0)$, and on the part of $M$ that lies in this chart the metric $g$ has the components $\kt$; lengths of curves are computed with $\kt$, and the $g$-volume of a measurable set $E$ is $\int_E\sqrt{|\det\kt|}\,\dd x$.

Choose $b_*\in(0,b_0)$ with $2b_*<r_c$ such that $\|\kt(x)-\eta\|\le1/8$ for all $x$ with $|x_0|\le b_*$ and $|\vec x|\le2b_*$. As $\beta(b_*)\in M$ and $M$ is open, there is $r\in(0,2b_*]$ such that the \emph{lid} $\mathcal L=\{b_*\}\times\overline B_r$ is contained in $M$. Put
\[
Z=(-b_*,b_*)\times B_r .
\]
A piecewise $C^1$ path in $Z$ is called \emph{upward} if its one-sided tangents are $\kt$-timelike and have positive $x_0$-component. For $x\in Z$ let $\Sigma_x$ be the vertical segment from $x$ to the point $(b_*,\vec x)$ of the lid, and let $\mathcal W$ be the set of $x\in Z$ with $\Sigma_x\subset M$.

\begin{lemma}\label{lem:W}
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $\mathcal W$ is open and contains $\beta(b)$ for $0<b<b_*$.
\item At every point of $\mathcal W\cup\mathcal L$ the vector $\partial_0$ is timelike and future directed in $M$. Hence at these points a $\kt$-timelike vector is future directed in $M$ if and only if its $x_0$-component is positive.
\item $t\le t_{\max}:=\max_{\mathcal L}t$ on $\mathcal W$.
\item Let $0<b<b_*$. Every upward path in $Z$ that starts at $\beta(b)$ lies in $\mathcal W$, and it is a timelike path in $M$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Each $\Sigma_x$ is compact and $M$ is open. The segment $\Sigma_{\beta(b)}=\beta([b,b_*])$ lies in $M$.

(b) By Lemma~\ref{lem:cone}, $\partial_0$ is $\kt$-timelike on $Z\cup\mathcal L$. Two timelike vectors at a point of $M$ are never orthogonal, so the sign of $g(\partial_0,\partial_t)$ is a locally constant function on the part of $M$ in $Z\cup\mathcal L$. At $\beta(b_*)$ the vector $\partial_0=\beta'(b_*)$ is future directed. Since $\mathcal L$ is connected and lies in $M$, $\partial_0$ is future directed on $\mathcal L$; since each $\Sigma_x$ with $x\in\mathcal W$ is connected, lies in $M$ and ends on $\mathcal L$, the same holds on $\mathcal W$. The second statement follows from Lemma~\ref{lem:cone}(a).

(c) For $x\in\mathcal W$ the segment $\Sigma_x$ is, by (b), a timelike path in $M$ from $x$ to a point of $\mathcal L$, and $t$ increases along it.

(d) Let $c:[0,1]\to Z$ be upward with $c(0)=A=\beta(b)$, and let $\tau_*$ be the supremum of the $\tau$ with $c([0,\tau])\subset\mathcal W$; $\tau_*>0$ by (a). For $\tau<\tau_*$ the path $c|_{[0,\tau]}$ followed by $\Sigma_{c(\tau)}$ is, by (b), a timelike path in $M$ that starts at $A$. By (c) it lies in the set $[t(A),t_{\max}]\times N$, which is compact and therefore closed in the Hausdorff space $\Mt$. Each point of $\Sigma_{c(\tau_*)}$ is a limit of points of the segments $\Sigma_{c(\tau)}$, $\tau\uparrow\tau_*$. So $\Sigma_{c(\tau_*)}$ lies in that compact subset of $M$, that is, $c(\tau_*)\in\mathcal W$. As $\mathcal W$ is open, $\tau_*=1$ and $c([0,1])\subset\mathcal W$. By (b), $c$ is a timelike path in $M$.
\end{proof}

By Lemma~\ref{lem:limit} there is $b_1\in(0,\min(b_*,r/2))$ such that $t(\beta(b))<s_*$ for $0<b<b_1$. A pair $(A,Q)$ is called \emph{admissible} if
\[
A=\beta(b_A),\quad Q=\beta(b_Q),\quad 0<b_A<b_Q<b_1,\quad t(Q)\le(1+\lambda_0)\,t(A).
\]
Then $A$ is a base point with $s=t(A)<s_*$, and Lemmas~\ref{lem:log} and~\ref{lem:homotopy} apply to $A$ and every $P\in I(A,Q)\cup\{Q\}$. For an admissible pair put
\[
\Delta=b_Q-b_A,\qquad K(A,Q)=[b_A,b_Q]\times\overline B_{2\Delta},
\]
a compact subset of $Z$.

\begin{lemma}[Confinement]\label{lem:conf}
Let $(A,Q)$ be admissible. Every timelike path in $M$ from $A$ to $Q$, and every timelike path in $M$ from $A$ to a point of $I(A,Q)$, is an upward path in $K(A,Q)$.
\end{lemma}

\begin{proof}
Let $c$ be a timelike path in $M$ from $A$ to $Q$, parametrised by $[0,1]$, and let $c^{\rm ax}(\tau)=\beta(b_A+\tau\Delta)$. By Lemma~\ref{lem:homotopy} there is a continuous family $(c^\theta)_{0\le\theta\le2}$ of timelike paths in $M$ from $A$ to $Q$ with $c^0=c^{\rm ax}$ and $c^2=c$: put $c^\theta=(c^{\rm ax})_\theta$ for $\theta\le1$ and $c^\theta=c_{2-\theta}$ for $\theta\ge1$. Let $\mathcal I$ be the set of $\theta$ with $c^\theta([0,1])\subset Z$. Then $0\in\mathcal I$, and $\mathcal I$ is open in $[0,2]$ because $Z$ is open and $[0,1]$ is compact.

Let $\theta\in\mathcal I$. As in the proof of Lemma~\ref{lem:W}(b), the sign of $g(\partial_0,\partial_t)$ is locally constant on $M\cap Z$, hence constant on the connected set $c^\theta([0,1])$, and at $A$ the vector $\partial_0=\beta'(b_A)$ is future directed. So the tangents of $c^\theta$, which are future directed in $M$, have positive $x_0$-component: $c^\theta$ is upward. By Lemma~\ref{lem:cone}(a), with $L\le6/5$, the coordinate $x_0$ increases along $c^\theta$ from $b_A$ to $b_Q$ and $|\vec x|\le2(x_0-b_A)$. Hence $c^\theta([0,1])\subset K(A,Q)$.

It follows that $\mathcal I$ is closed: a limit of paths in the compact set $K(A,Q)$ lies in $K(A,Q)\subset Z$. So $\mathcal I=[0,2]$, and $c=c^2$ is an upward path in $K(A,Q)$. A timelike path from $A$ to a point of $I(A,Q)$ is part of a timelike path from $A$ to $Q$.
\end{proof}

\begin{proposition}[The flat ratio]\label{prop:flat}
For every $c_*\in(0,1]$ and $\epsilon>0$ there is $b_\epsilon\in(0,b_1)$ such that for every admissible pair $(A,Q)$ with $b_Q<b_\epsilon$ and every $P\in I(A,Q)\cup\{Q\}$ with $T(A,P)\ge c_*\,T(A,Q)$,
\[
\Bigl|\frac{V(A,P)}{c_n\,T(A,P)^{d}}-1\Bigr|\le\epsilon .
\]
\end{proposition}

No relation between $\Delta$ and $b_Q$ is assumed: the two points may be much closer to each other than to the boundary point.

\begin{proof}
Let $e$ be the supremum of $\|\kt-\eta\|$ over $[0,b_Q]\times\overline B_{2b_Q}$, which contains $K(A,Q)$. Then $e\le1/8$, and $e\to0$ as $b_Q\to0$ because $\kt$ is continuous with $\kt(0)=\eta$. Let $L=L_e$. Let $P\in I(A,Q)\cup\{Q\}$ and write $P-A=(l,z)$ in the chart; by Lemma~\ref{lem:conf}, $0<l\le\Delta$ and $|z|\le2\Delta$. Put
\[
B_+=l^2-|z|^2/L^2,\qquad B_-=l^2-L^2|z|^2 .
\]

\emph{Upper bounds.} Let $c$ be a timelike path in $M$ from $A$ to $P$. By Lemma~\ref{lem:conf} it is an upward path in $K(A,Q)$, so we can parametrise it by $x_0\in[b_A,b_A+l]$, with velocity $\vec v=\dd\vec x/\dd x_0$, $|\vec v|<L$. By \eqref{eq:cone} and the concavity of $\vec u\mapsto\sqrt{1-|\vec u|^2/L^2}$ on the ball $|\vec u|<L$ (Jensen's inequality), its length is at most
\[
\sqrt{1+e}\int_{b_A}^{b_A+l}\sqrt{1-|\vec v|^2/L^2}\,\dd x_0\ \le\ \sqrt{1+e}\;l\,\sqrt{1-|z|^2/(lL)^2}=\sqrt{(1+e)B_+}\, .
\]
Every point of $I(A,P)$ lies on such a path, hence in the flat diamond $\cD_L(A,P)$. By Lemmas~\ref{lem:cone}(b) and~\ref{lem:diamond},
\begin{equation}\label{eq:upper}
T(A,P)\le\sqrt{(1+e)B_+}\,,\qquad V(A,P)\le(1+e)^\nu c_nL^nB_+^\nu .
\end{equation}

\emph{Lower bounds.} Suppose $B_->0$. Let $x\in\cD_{1/L}(A,P)$. The two straight segments from $A$ to $x$ and from $x$ to $P$ have velocities of norm less than $1/L$. They lie in $K(A,Q)$, because this set is convex and contains $A$, $P$ and $x$ (note that $b_A<x_0<b_A+l$ and $|\vec x|<x_0-b_A\le\Delta$), and so they are $\kt$-timelike by Lemma~\ref{lem:cone}(a). Thus they form an upward path in $Z$ from $A$, which is a timelike path in $M$ by Lemma~\ref{lem:W}(d). Hence $\cD_{1/L}(A,P)\subset I(A,P)$. In the same way the straight segment from $A$ to $P$ is a timelike path in $M$, of length at least $\sqrt{1-e}\,\sqrt{l^2-L^2|z|^2}$ by \eqref{eq:cone}. So
\begin{equation}\label{eq:lower}
T(A,P)\ge\sqrt{(1-e)B_-}\,,\qquad V(A,P)\ge(1-e)^\nu c_nL^{-n}B_-^\nu .
\end{equation}

\emph{Conclusion.} The segment of the axis from $A$ to $Q$ is a timelike path of length at least $\sqrt{1-e}\,\Delta$, so $T(A,Q)\ge\sqrt{7/8}\,\Delta$. We have $0\le B_+-B_-=|z|^2(L^2-L^{-2})\le4\Delta^2(L^2-L^{-2})$. If $T(A,P)\ge c_*T(A,Q)$, then $B_+\ge\tfrac79c_*^2\Delta^2$ by \eqref{eq:upper}, and so $B_-/B_+\ge1-\tfrac{36}{7}(L^2-L^{-2})/c_*^2$, which is positive and tends to $1$ as $b_Q\to0$, uniformly in $A$ and $P$. Then \eqref{eq:upper} and \eqref{eq:lower} give
\[
\frac{(1-e)^\nu}{(1+e)^\nu L^n}\Bigl(\frac{B_-}{B_+}\Bigr)^{\!\nu}\ \le\ \frac{V(A,P)}{c_n\,T(A,P)^{d}}\ \le\ \frac{(1+e)^\nu L^n}{(1-e)^\nu}\Bigl(\frac{B_+}{B_-}\Bigr)^{\!\nu},
\]
and both bounds tend to $1$.
\end{proof}

\section{The metric in a boosted normal chart}\label{sec:rest}

In this section and the next the extension plays no role. Let $A=(s,x_A)$ be a base point with $s\le s_*$, let $0<\lambda\le\lambda_0$, and let $P\in M$ with $A\ll P$ and $t(P)\le(1+\lambda)s$. By Lemma~\ref{lem:log}, $W=\log_AP$ is timelike and future directed for $\eta$. Write
\[
W=H\,(1,v),\qquad H=W^0>0,\quad|v|<1,\qquad D=\sqrt{-\eta(W,W)}=H/\gamma_v,\qquad\Lambda=\Lambda_v .
\]
Thus $W=D\,\Lambda E_0$, $T(A,P)=sD$, and $H\le|W|\le6\lambda$. The number $H$ is the extent of the diamond in the time $u$ of the foliation, $D$ is its proper duration, both in units of $s$, and $H/D=\gamma_v$ is the Lorentz factor of $P$ relative to the foliation. Let $\BB=B_5\subset\R^{1+n}$ and
\[
F(Y)=\Phi_A(D\Lambda Y),\qquad K=D^{-2}F^*g_s,\qquad\cR=D^2\,\Lambda^*\cP(J_A),\qquad E=H^2\bigl(H+\rho(s)\bigr).
\]
So $K$ is the metric $g$ in units of the proper duration of the diamond, in normal coordinates centred at $A$ in which $P$ is the point $E_0$, and $\cR$ is the Kasner model curvature in the same units and the same frame.

\begin{proposition}\label{prop:rest}
There are a constant $C_1\ge1$ and a number $H_0\in(0,r_0/10)$, depending only on $n$, $M_\kappa$ and $r_0$, such that in the situation just described, if $H\le H_0$, then:
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item $F$ is a $C^1$ diffeomorphism from $\BB$ onto an open subset of $\cN(A)$, $F(0)=A$ and $F(E_0)=P$.
\item $|\cR|\le C_1H^2$, and for all $Y\in\BB$ and $U,U'\in\R^{1+n}$,
\[
\Bigl|K_Y(U,U')-\eta(U,U')+\tfrac13\,\cR(U,Y,Y,U')\Bigr|\le C_1E\,|U||U'| ;
\]
in particular $\|K_Y-\eta\|\le C_1H^2\le1/8$.
\item For all $Y\in\BB$, $\bigl|\sqrt{|\det K_Y|}-1+\tfrac16\Ric_\cR(Y,Y)\bigr|\le C_1E$.
\item $K_{zY}(Y,Y)=\eta(Y,Y)$ for $Y\in\BB$ and $0\le z\le1$.
\item If a piecewise $C^1$ curve in $\BB$ has one-sided tangents that are $K$-timelike with positive $0$-component, its image under $F$ is a timelike path in $M$.
\end{enumerate}
\end{proposition}

The point is that the error in (b) and (c) is $O(H^2(H+\rho))$ whatever the Lorentz factor $H/D$ is. The frame in which $F$ is a normal coordinate system is boosted by $H/D$ relative to the foliation, in which the curvature is bounded; transforming a bound from the unboosted chart would give $(H/D)^2H^2$.

\begin{proof}
(a) The map $Y\mapsto D\Lambda Y$ is linear and injective, and $|D\Lambda Y|\le2\gamma_vD|Y|=2H|Y|<10H_0<r_0$ on $\BB$. Now use Proposition~\ref{prop:inj}(a).

(b) Fix $Y\in\BB$ and put $V=D\Lambda Y$, so $|V|\le10H\le r_1$. Let $\bar E_c$ be the parallel frame along $G_V$ of Lemma~\ref{lem:geo}, and $\hat E_c=\sum_b\Lambda^b{}_c\bar E_b$; this is again a parallel orthonormal frame for $g_s$, since $\Lambda$ preserves $\eta$. Then $\dot G_V=\sum V^b\bar E_b=D\sum Y^c\hat E_c$. For $U\in\R^{1+n}$ the field $\mathcal J(z)=\partial_\epsilon\Phi_A\bigl(zD\Lambda(Y+\epsilon U)\bigr)|_{\epsilon=0}$ satisfies $\mathcal J(1)=\dd F_Y(U)$, $\mathcal J(0)=0$, $\nabla_z\mathcal J(0)=D\sum U^c\hat E_c$ and the Jacobi equation. Writing $\mathcal J=D\sum j^c\hat E_c$ we get, as in Lemma~\ref{lem:jacobi},
\[
j(0)=0,\qquad j'(0)=U,\qquad j''=-\mathcal A(z)\,j,\qquad\mathcal A(z)^e{}_b=\eta^{ee}\sum_{a,c}\mathcal C(z)_{bace}\,Y^aY^c,
\]
where
\begin{gather*}
\mathcal C(z)_{bace}=D^2\,\Riem_s\bigl(\hat E_b,\hat E_a,\hat E_c,\hat E_e\bigr)\big|_{G_V(z)}=D^2\bigl(\Lambda^*\bar R(z)\bigr)_{bace},\\
\bar R(z)_{bace}=\Riem_s\bigl(\bar E_b,\bar E_a,\bar E_c,\bar E_e\bigr)\big|_{G_V(z)} .
\end{gather*}
The array $\bar R(z)$ is obtained from the components of $\Riem_s$ in the frame $f$ at $G_V(z)$ by the matrix $\Pi(z)$ of Lemma~\ref{lem:geo}, with $\|\Pi(z)-I\|\le C|V|\le CH$, and $|u-1|\le4|V|\le40H$ along $G_V$. By Proposition~\ref{prop:curv}(b) and $|\cP(J_A)|\le C$,
\[
\bigl|\bar R(z)-\cP(J_A)\bigr|\le C\bigl(H+\rho(s)\bigr).
\]
The difference $\bar R(z)-\cP(J_A)$ is antisymmetric in its first two and in its last two arguments. By Lemma~\ref{lem:boost} and $D\gamma_v=H$,
\[
\bigl|\mathcal C(z)-\cR\bigr|\le4D^2\gamma_v^2\,C\bigl(H+\rho(s)\bigr)=4C\,E,\qquad|\cR|\le4D^2\gamma_v^2\,|\cP(J_A)|\le CH^2 .
\]
Let $\mathcal A_0$ be defined like $\mathcal A$ with $\cR$ in place of $\mathcal C(z)$. Since $|Y|<5$, $\|\mathcal A(z)\|\le C'H^2$ and $\|\mathcal A(z)-\mathcal A_0\|\le C'E$. From
\[
j(z)=zU-\int_0^z(z-z')\,\mathcal A(z')\,j(z')\,\dd z'
\]
we get $\sup|j|\le|U|+\tfrac12C'H^2\sup|j|$, so $\sup|j|\le2|U|$ if $C'H_0^2\le1$, and then $|j(z)-zU|\le C'H^2|U|$. Inserting this into the integral, and using $\int_0^1(1-z')z'\,\dd z'=\tfrac16$ and $H^4\le E$,
\[
j(1)=U-\tfrac16\,\mathcal A_0U+\mathsf r,\qquad|\mathsf r|\le C''E\,|U| .
\]
Let $j,j'$ now denote the solutions for $U,U'$. The frame $\hat E_c(1)$ is orthonormal, so
\begin{align*}
K_Y(U,U')&=D^{-2}g_s\bigl(\mathcal J(1),\mathcal J'(1)\bigr)=\eta\bigl(j(1),j'(1)\bigr)\\
&=\eta(U,U')-\tfrac16\bigl[\eta(\mathcal A_0U,U')+\eta(U,\mathcal A_0U')\bigr]+O(E)\,|U|\,|U'| ,
\end{align*}
where the term with two factors $\mathcal A_0$ is $O(H^4)$. By the definition of $\mathcal A_0$, $\eta(\mathcal A_0U,U')=\cR(U,Y,Y,U')$, and by the symmetries of an algebraic curvature tensor $\cR(U',Y,Y,U)=\cR(Y,U,U',Y)=\cR(U,Y,Y,U')$. This gives the estimate in (b). The last statement of (b) follows from $|\cR|\le CH^2$ and $E\le CH^2$, after decreasing $H_0$.

(c) Let $\mathcal M=\eta^{-1}(K_Y-\eta)$, a matrix of norm at most $C_1H^2$. Then $|\det K_Y|=\det(I+\mathcal M)=1+\tr\mathcal M+O(H^4)$, and by (b) and the definition of $\Ric_\cR$, $\tr\mathcal M=-\tfrac13\sum\eta^{be}\cR(\epsilon_b,Y,Y,\epsilon_e)+O(E)=-\tfrac13\Ric_\cR(Y,Y)+O(E)$. Take the square root.

(d) $K_{zY}(Y,Y)=D^{-2}g_s(\dot G_V(z),\dot G_V(z))=D^{-2}\eta(V,V)=\eta(Y,Y)$, since $\dd F_{zY}(Y)=\dot G_V(z)$.

(e) By (b) and Lemma~\ref{lem:cone}(a), at each point of $\BB$ the $K$-timelike vectors with positive $0$-component form one component of the set of $K$-timelike vectors, and $\dd F$ maps $K$-timelike vectors to $g$-timelike ones. The vector $E_0$ is $K$-timelike on $\BB$, so the set of $Y\in\BB$ at which $\dd F_Y(E_0)$ is future directed is open and closed in $\BB$. It contains $0$, because $\dd F_0(E_0)=\sum_c(D\Lambda E_0)^cf_c(A)=\sum_cW^cf_c(A)$ is future directed. Hence a $K$-timelike vector $X$ at $Y$ with positive $0$-component, which lies in the same component of the $K_Y$-timelike vectors as $E_0$, is mapped by $\dd F_Y$ to a future-directed vector.
\end{proof}

\section{The volume of a small diamond from below}\label{sec:lower}

\begin{proposition}\label{prop:lower}
There are a constant $C_2$ and a number $H_0'\in(0,H_0]$, depending only on $n$, $M_\kappa$ and $r_0$, such that in the situation of Section~\ref{sec:rest}, if $H\le H_0'$, then
\begin{equation}\label{eq:lowerbound}
\frac{V(A,P)}{c_n\,T(A,P)^d}\ \ge\ 1+\frac{d}{24(d+1)}\Bigl(\Ric_\cR(E_0,E_0)-\frac{\Scal_\cR}{d+2}\Bigr)-C_2\,E .
\end{equation}
\end{proposition}

The leading term is the known expansion of the volume of a small causal diamond \cite[(73)]{GS}, \cite{KS}, written for the tensor $\cR$, which contains the factor $D^2$. What is proved here is a one-sided version with an error $C_2H^2(H+\rho(s))$ that does not depend on the Lorentz factor $H/D$; note that $\Ric_\cR(E_0,E_0)$ is of order $H^2$ and $\Scal_\cR$ of order $D^2$ (Section~\ref{sec:proof}).

\begin{proof}
For a unit vector $\omega\in\R^n$ let
\[
S(\omega)=\cR\bigl((0,\omega),E_0,E_0,(0,\omega)\bigr),\qquad\beta(\omega)=\tfrac16S(\omega)-C_3E,\qquad C_3=2C_1+1 .
\]
By Proposition~\ref{prop:rest}(b), $|S|\le C_1H^2$. Since $H^4\le HE$ and $E\le H^2(1+\rho)\le CH^2$, we can choose $H_0'$ so small that $|\beta|\le1/4$, $|S|\le1$ and
\begin{equation}\label{eq:small}
2\beta^2+C_1C_3H^2E\le E .
\end{equation}
Let
\[
\cS=\bigl\{(z,r\omega):\ 0<z<1,\ |\omega|=1,\ 0\le r<\min\bigl(z,\ (1-z)(1+\beta(\omega))\bigr)\bigr\}\subset\BB .
\]

\emph{Step 1: $F(\cS)\subset I(A,P)$.} Let $Y=(z,r\omega)\in\cS$. The segment $\tau\mapsto\tau Y$ has the tangent $Y$, with $Y^0>0$ and $K_{\tau Y}(Y,Y)=\eta(Y,Y)=r^2-z^2<0$ by Proposition~\ref{prop:rest}(d). The segment $\tau\mapsto Y_\tau=Y+\tau X$ from $Y$ to $E_0$ has the tangent $X=E_0-Y=(1-z,-r\omega)$, with $X^0>0$. Since $Y_\tau=E_0-(1-\tau)X$ and $X=(1-z)E_0-r(0,\omega)$, the antisymmetries of $\cR$ give $\cR(X,Y_\tau,Y_\tau,X)=\cR(X,E_0,E_0,X)=r^2S(\omega)$. By Proposition~\ref{prop:rest}(b) and $|X|^2=(1-z)^2+r^2\le3(1-z)^2$,
\[
-K_{Y_\tau}(X,X)\ \ge\ (1-z)^2-r^2\bigl(1-\tfrac13S\bigr)-3C_1E\,(1-z)^2 .
\]
Now $r^2\le(1-z)^2(1+\beta)^2$, and with $\beta=\tfrac16S-C_3E$,
\begin{align*}
(1+\beta)^2\bigl(1-\tfrac13S\bigr)&=1-2C_3E+\beta^2\bigl(1-\tfrac13S\bigr)-\tfrac19S^2+\tfrac23C_3ES\\
&\le1-2C_3E+2\beta^2+C_1C_3H^2E\ \le\ 1-(2C_3-1)E
\end{align*}
by \eqref{eq:small}. Hence $-K_{Y_\tau}(X,X)\ge(1-z)^2\,(2C_3-1-3C_1)\,E>0$. By Proposition~\ref{prop:rest}(e) the two segments are mapped to timelike paths from $A$ to $F(Y)$ and from $F(Y)$ to $F(E_0)=P$.

\emph{Step 2.} Since $F$ is injective, $F^*g_s=D^2K$ and $g=s^2g_s$, Step~1 gives $V(A,P)\ge s^dD^d\int_{\cS}\sqrt{|\det K_Y|}\,\dd Y$, and $T(A,P)=sD$. By Proposition~\ref{prop:rest}(c),
\begin{equation}\label{eq:step2}
\frac{V(A,P)}{c_n\,T(A,P)^d}\ \ge\ \frac1{c_n}\Bigl(|\cS|\,(1-C_1E)-\frac16\int_{\cS}\Ric_\cR(Y,Y)\,\dd Y\Bigr),
\end{equation}
where $|\cS|$ is the Lebesgue measure.

\emph{Step 3: the measure of $\cS$.} For $\beta>-1$ the two bounds on $r$ agree at $z=(1+\beta)/(2+\beta)$, and
\begin{align*}
\int_0^1\min\bigl(z,(1-z)(1+\beta)\bigr)^n\dd z&=\frac{(1+\beta)^{n+1}+(1+\beta)^n}{(n+1)(2+\beta)^{n+1}}=\frac1{(n+1)2^n}\Bigl(\frac{1+\beta}{1+\beta/2}\Bigr)^{\!n}\\
&\ge\frac{1+\tfrac n2\beta-C\beta^2}{(n+1)2^n}
\end{align*}
for $|\beta|\le1/4$. Integrating $r^{n-1}\dd r$ and then over the unit sphere, whose area is $n\omega_n$, and using $\beta^2\le E$,
\[
\frac{|\cS|}{c_n}\ \ge\ 1+\frac n2\,\mathrm{avg}_\omega\,\beta-CE=1+\frac n{12}\,\mathrm{avg}_\omega\,S-C'E=1+\frac1{12}\Ric_\cR(E_0,E_0)-C'E,
\]
because the average of $\omega_i\omega_j$ over the sphere is $\delta_{ij}/n$ and $\Ric_\cR(E_0,E_0)=\sum_i\cR(\epsilon_i,E_0,E_0,\epsilon_i)$. The same formula shows $|\cS|\le(10/9)^n\,c_n$, because $|\beta|\le1/4$. The flat diamond $\cD=\cD_1(0,E_0)$ is the set $\cS$ for $\beta=0$; since the bound on $r$ is monotone in $\beta$, the symmetric difference of $\cS$ and $\cD$ has measure at most $C\sup|\beta|\le CH^2$.

\emph{Step 4: the density.} On $\cS\cup\cD$ we have $|Y|\le2$ and $|\Ric_\cR(Y,Y)|\le CH^2$. So replacing $\cS$ by $\cD$ in the integral of \eqref{eq:step2} costs at most $CH^4\le CE$. The diamond $\cD$ is invariant under the reflections $y_i\mapsto-y_i$, so the mixed second moments vanish, and
\[
\frac1{c_n}\int_{\cD}\Ric_\cR(Y,Y)\,\dd Y=\Ric_\cR(E_0,E_0)\,\langle y_0^2\rangle+\sum_{i}\Ric_\cR(\epsilon_i,\epsilon_i)\,\langle y_i^2\rangle,
\]
with the moments
\[
\langle y_0^2\rangle=\frac14+\frac1{2(d+1)(d+2)},\qquad\langle y_i^2\rangle=\frac d{4(d+1)(d+2)}\quad(i\ge1).
\]
Indeed the slice of $\cD$ at height $y_0$ is a ball of radius $a=\min(y_0,1-y_0)$, so $a$ has the density $d\,2^d a^{d-1}$ on $(0,1/2)$; the mean of $y_0^2$ over the two heights with the same $a$ is $\tfrac14+(\tfrac12-a)^2$, and the mean of $y_i^2$ over a ball of radius $a$ in $\R^n$ is $a^2/(n+2)$; finally $d\,2^d\int_0^{1/2}a^{d-1}(\tfrac12-a)^2\dd a=\frac1{2(d+1)(d+2)}$ and $d\,2^d\int_0^{1/2}a^{d+1}\dd a=\frac d{4(d+2)}$.

\emph{Step 5.} With $\sum_i\Ric_\cR(\epsilon_i,\epsilon_i)=\Scal_\cR+\Ric_\cR(E_0,E_0)$, Steps~2 to~4 give \eqref{eq:lowerbound} with the coefficient
\[
\frac1{12}-\frac16\Bigl(\frac14+\frac1{2(d+1)(d+2)}+\frac d{4(d+1)(d+2)}\Bigr)=\frac1{24}-\frac1{24(d+1)}=\frac d{24(d+1)}
\]
of $\Ric_\cR(E_0,E_0)$ and the coefficient $-\frac16\cdot\frac d{4(d+1)(d+2)}$ of $\Scal_\cR$.
\end{proof}

The expansion \eqref{eq:lowerbound} and its independence of the boost can be tested in an explicit case. The script \texttt{anc/boost\_check.py} computes, for the flat FLRW metrics $-\dd t^2+t^{2p}|\dd x|^2$ with $n=3$ and $p\in\{0.2,0.5,0.9\}$, the exact volume and time separation of diamonds with lower tip at time $1$ and upper tip at time $1.08$ or $1.02$ on a geodesic whose speed relative to the foliation is $0$, $0.3$, $0.6$, $0.9$, $0.99$ or $0.999$, and compares the excess $V/(c_nT^d)-1$ with the second term of \eqref{eq:lowerbound}, the curvature being evaluated at the middle time. In all $36$ cases the quotient of the two lies between $1.000$ and $1.002$ (output in \texttt{anc/boost\_check\_output.txt}). For $p=0.9$ the excess is negative at the speeds $0$ and $0.3$ and positive from $0.6$ on: the sign that the proof uses is available for nearly null separated tips only, in agreement with Lemma~\ref{lem:sign}. This is a test of the formula in one family, not a part of the proof.

\section{Proof of Theorem~\ref{thm:main} and of Corollary~\ref{cor:cover}}\label{sec:proof}

\begin{lemma}\label{lem:sign}
Let $J$ be a symmetric $n\times n$ matrix with eigenvalues $p_1,\dots,p_n$, and put $S_1=\sum_ip_i$, $S_2=\sum_ip_i^2$.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item For $v\in\R^n$,
\[
\Ric_{\cP(J)}\bigl((1,v),(1,v)\bigr)=S_1-S_2-(1-S_1)\,v^{\mathsf T}Jv,\qquad\Scal_{\cP(J)}=S_1^2+S_2-2S_1 .
\]
\item The minimum of $\Ric_{\cP(J)}\bigl((1,\omega),(1,\omega)\bigr)$ over the unit vectors $\omega\in\R^n$ is
\[
\min_i\bigl(S_1-S_2-(1-S_1)p_i\bigr)=\min_i\sum_{j\neq i}p_j(1+p_i-p_j)=\nf(J).
\]
\item If $0\le p_i<1$ for all $i$, then $\nf(J)>0$ if and only if at least two of the $p_i$ are positive. If $S_1=1$, then $\nf(J)=1-S_2$, and $S_2<1$ implies $|p_i|<1$ for all $i$.
\item If $\|J\|\le M$ with $M\ge1$, then for $|v|\le1$
\begin{gather*}
\Ric_{\cP(J)}\bigl((1,v),(1,v)\bigr)\ \ge\ |v|^2\,\nf(J)-2nM^2\bigl(1-|v|^2\bigr),\\
\bigl|\Scal_{\cP(J)}\bigr|\le4n^2M^2,\qquad\nf(J)\le4nM^2 .
\end{gather*}
\end{enumerate}
\end{lemma}

\begin{proof}
(a) Let $B=J-J^2$. By \eqref{eq:model} and the symmetries, $\Ric_{\cP}(\epsilon_0,\epsilon_0)=\sum_i\cP_{i00i}=\tr B$, $\Ric_\cP(\epsilon_0,\epsilon_j)=\sum_i\cP_{i0ji}=0$, and
\[
\Ric_\cP(\epsilon_j,\epsilon_l)=-\cP_{0jl0}+\sum_i\cP_{ijli}=-B_{jl}+(\tr J)J_{jl}-(J^2)_{jl}=-(1-S_1)J_{jl} .
\]
With $\tr B=S_1-S_2$ this gives the first formula, and $\Scal_\cP=-\tr B-(1-S_1)S_1$ gives the second.

(b) For a unit vector $\omega$ the number $\omega^{\mathsf T}J\omega$ runs through the interval between the smallest and the largest eigenvalue, and the expression in (a) is affine in it; so the minimum is attained at an eigenvector. Finally $\sum_{j\neq i}p_j(1+p_i-p_j)=(S_1-p_i)(1+p_i)-(S_2-p_i^2)=S_1-S_2-(1-S_1)p_i$.

(c) If $0\le p_j<1$ for all $j$, every term $p_j(1+p_i-p_j)$ is non-negative, and it is positive exactly when $p_j>0$. So the sum over $j\neq i$ is positive for every $i$ if and only if two of the $p_j$ are positive. The second statement follows from (b) and $p_i^2\le S_2$.

(d) Write $v=r\omega$ with $|\omega|=1$, $0\le r\le1$. By (a) and (b),
\begin{align*}
\Ric_{\cP(J)}\bigl((1,v),(1,v)\bigr)&=(1-r^2)(S_1-S_2)+r^2\bigl(S_1-S_2-(1-S_1)\,\omega^{\mathsf T}J\omega\bigr)\\
&\ge-(1-r^2)\,|S_1-S_2|+r^2\,\nf(J),
\end{align*}
and $|S_1-S_2|\le nM+nM^2\le2nM^2$. Also $|\Scal_{\cP(J)}|\le n^2M^2+nM^2+2nM\le4n^2M^2$ and $\nf(J)\le|S_1-S_2|+(1+nM)M\le4nM^2$.
\end{proof}

For the exact metric $-\dd t^2+\sum_it^{2p_i}(\dd x^i)^2$ the tensor $t^{-2}\cP(\diag(p_i))$ is the curvature in the frame $\partial_t,t^{-p_i}\partial_i$ (Section~\ref{sec:curv}), so (a) and (b) give the description of $\nf$ in the introduction. For $n=1$ one has $\Ric_{\cP(J)}((1,v),(1,v))=p(1-p)(1-v^2)$, which for $0<p<1$ is positive for timelike directions and vanishes in the two null directions; the same happens in the direction of the non-zero exponent for $J=\diag(p,0)$. This is where the two extendible examples of Section~\ref{sec:limits} escape: the argument below needs a lower bound in nearly null directions that are not under our control.

The formulas of Lemma~\ref{lem:sign} for the Ricci curvature of the exact Kasner-type metric, and some of the computations in the examples of Section~\ref{sec:limits}, are tested numerically by the script \texttt{anc/check\_model.py} (output in \texttt{anc/check\_model\_output.txt}).

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Suppose that the big bang is focusing and that there are an extension, a point $\tilde p$ and a curve $\tilde\gamma$ as fixed in Section~\ref{sec:chart}. By Lemma~\ref{lem:glue} and compactness,
\[
c_0=\min_{x\in N}\nf(\kappa(x))>0 .
\]
Put
\[
w=\Bigl(1-\frac{c_0}{24\,n^2M_\kappa^2}\Bigr)^{1/2}\in(0,1),\qquad c_*=\tfrac14\sqrt{1-w^2}
\]
(note that $c_0\le4nM_\kappa^2$). By Lemma~\ref{lem:sign}(d), for every $x\in N$ and every $v$ with $w\le|v|\le1$,
\begin{equation}\label{eq:w}
\Ric_{\cP(\kappa(x))}\bigl((1,v),(1,v)\bigr)\ge c_0-(1-w^2)\,6nM_\kappa^2\ge\tfrac34c_0,\qquad(1-w^2)\,\bigl|\Scal_{\cP(\kappa(x))}\bigr|\le\tfrac14c_0 .
\end{equation}
Fix $\lambda>0$ with
\begin{equation}\label{eq:lambda}
\lambda\le\lambda_0,\qquad6\lambda\le H_0',\qquad6\lambda\,C_2\le\frac{d\,c_0}{192(d+1)} ,
\end{equation}
and put $\epsilon_0=\dfrac{d\,c_0\,\lambda^2}{96\cdot512\,(d+1)}$. All these numbers depend only on the given big bang.

By Lemma~\ref{lem:limit}, for every sufficiently small $s>0$ there are parameters $0<b_A<b_Q$ with $t(\beta(b_A))=s$ and $t(\beta(b_Q))=(1+\lambda)s$, and $b_Q\to0$ as $s\to0$. Let $A=\beta(b_A)$, $Q=\beta(b_Q)$. For small $s$ the pair $(A,Q)$ is admissible, $b_Q<b_\epsilon$ for the number $b_\epsilon$ of Proposition~\ref{prop:flat} that belongs to $c_*$ and $\epsilon=\epsilon_0/2$, and
\begin{equation}\label{eq:rho}
\rho(s)\,C_2\le\frac{d\,c_0}{192(d+1)} .
\end{equation}
Fix such an $s$, and write $A=(s,x_A)$. So $\lambda$ is chosen first, from constants of the big bang, and $s$ afterwards.

\emph{The inner tip.} Apply Section~\ref{sec:rest} to the pair $(A,Q)$: $\log_AQ=H_Q(1,v_Q)$, $D_Q=H_Q/\gamma_{v_Q}$, and $F_Q$ is the chart of Proposition~\ref{prop:rest}, which applies because $H_Q\le6\lambda\le H_0$. By Lemma~\ref{lem:log}(c), $\lambda=t(Q)/s-1\le4|\log_AQ|\le4\sqrt2\,H_Q$. Let $\omega=v_Q/|v_Q|$, or any unit vector if $v_Q=0$, and
\[
Y_P=\tfrac14(1,w\omega),\qquad P=F_Q(Y_P).
\]
The segment from $0$ to $Y_P$ has the tangent $Y_P$ with $\eta(Y_P,Y_P)<0$, and the segment from $Y_P$ to $E_0$ has the tangent $(\tfrac34,-\tfrac14w\omega)$, whose spatial part is shorter than $\tfrac56$ of its time part. By Proposition~\ref{prop:rest}(b), (d), (e) and Lemma~\ref{lem:cone}(a) both are mapped by $F_Q$ to timelike paths. Hence $A\ll P\ll Q$, and in particular $t(P)<(1+\lambda)s$. Since $|D_Q\Lambda_{v_Q}Y_P|<r_0$, the definition of $F_Q$ and \eqref{eq:addition} give
\[
\log_AP=D_Q\Lambda_{v_Q}Y_P=\tfrac14D_Q\,\gamma_{v_Q}\bigl(1+w|v_Q|\bigr)\,(1,v_P),\qquad v_P=\frac{w+|v_Q|}{1+w|v_Q|}\,\omega .
\]
So, in the notation of Section~\ref{sec:rest} for the pair $(A,P)$,
\[
H_P=\tfrac14\bigl(1+w|v_Q|\bigr)H_Q\ \ge\ \frac{\lambda}{16\sqrt2},\qquad|v_P|\ge w,\qquad D_P=\tfrac14\sqrt{1-w^2}\,D_Q ,
\]
the last because $\Lambda_{v_Q}$ preserves $\eta$. By Lemma~\ref{lem:log}(b), $T(A,P)=sD_P=c_*\,sD_Q=c_*\,T(A,Q)$.

\emph{The extension.} By Proposition~\ref{prop:flat},
\begin{equation}\label{eq:contra1}
\frac{V(A,P)}{c_n\,T(A,P)^d}\le1+\frac{\epsilon_0}2 .
\end{equation}

\emph{The singularity.} Apply Proposition~\ref{prop:lower} to the pair $(A,P)$; this is allowed because $H_P\le|\log_AP|\le6\lambda\le H_0'$. Here $\cR=D_P^2\Lambda_{v_P}^*\cP(J_A)$. Since $\Lambda_{v_P}$ preserves $\eta$, we have $\Ric_{\Lambda^*\cP}(X,X)=\Ric_\cP(\Lambda X,\Lambda X)$ and $\Scal_{\Lambda^*\cP}=\Scal_\cP$, and $\Lambda_{v_P}E_0=\gamma_{v_P}(1,v_P)$ with $D_P\gamma_{v_P}=H_P$. By \eqref{eq:w}, applied to $J_A=\kappa(x_A)$ and $v=v_P$,
\begin{gather*}
\Ric_\cR(E_0,E_0)=H_P^2\,\Ric_{\cP(J_A)}\bigl((1,v_P),(1,v_P)\bigr)\ge\tfrac34c_0H_P^2,\\
|\Scal_\cR|=\bigl(1-|v_P|^2\bigr)H_P^2\,\bigl|\Scal_{\cP(J_A)}\bigr|\le\tfrac14c_0H_P^2 .
\end{gather*}
With $E=H_P^2(H_P+\rho(s))$, $H_P\le6\lambda$, \eqref{eq:lambda} and \eqref{eq:rho},
\[
\frac{V(A,P)}{c_n\,T(A,P)^d}\ \ge\ 1+\Bigl(\frac{d\,c_0}{48(d+1)}-C_2\bigl(6\lambda+\rho(s)\bigr)\Bigr)H_P^2\ \ge\ 1+\frac{d\,c_0}{96(d+1)}\,H_P^2\ \ge\ 1+\epsilon_0 .
\]
This contradicts \eqref{eq:contra1}. The second statement of the theorem follows from Lemma~\ref{lem:sign}(c).
\end{proof}

\begin{proof}[Proof of Corollary~\ref{cor:cover}]
Let $M'=(0,t_1)\times N'$, $\Pi=\mathrm{id}\times\pi$ and $g'=\Pi^*g$. Lift the cover, the frames and the maps $\kappa$ to the sets $\pi^{-1}(U_a)$; then (ii) to (v) hold on $M'$ with the same function $\vp$ and the same numbers $M_*$, $M_\kappa$ and $c_0$, and $\Pi$ is a local isometry. The metric $h'_{\rm ref}=\pi^*h_{\rm ref}$ is complete, so its closed balls are compact (Hopf--Rinow), and $\pi$ does not increase distances. We go through the places where the compactness of $N$ was used.

\emph{Sections~\ref{sec:basic} and~\ref{sec:curv}.} Lemmas~\ref{lem:conn} to~\ref{lem:speed} are local or follow from the bounds. For $x'\in N'$ use the patch $\pi^{-1}(U_a)$ with $a=a(\pi(x'))$; it contains the ball of radius $\varrho$ about $x'$, and $|\kappa(\pi y')-\kappa(\pi x')|\le\omega_\kappa(d'_{\rm ref}(x',y'))$ on that ball. The sets $\mathcal Z(A')$, defined with $d'_{\rm ref}$, are compact. So Lemma~\ref{lem:slab}, Proposition~\ref{prop:curv} and Lemmas~\ref{lem:geo} to~\ref{lem:lift} hold with the same constants.

\emph{Proposition~\ref{prop:inj}.} Only Step~1 used compactness. Let $A'_*=(s_*,x')$ and $A_*=\Pi(A'_*)$. Since $\Pi$ is a local isometry that maps the lifted frame to the frame, $\Pi\circ\Phi_{A'_*}=\Phi_{A_*}$ on $B_{r_2}$. As $\Phi_{A_*}$ is injective on $B_{r_*}$, so is $\Phi_{A'_*}$. Steps~2 and~3 are unchanged, as are Lemmas~\ref{lem:gauss} to~\ref{lem:homotopy}.

\emph{Section~\ref{sec:chart}.} On a compact interval $[t_a,t_b]\subset(0,t_1)$ there is $C$ with $h_{\rm ref}\le C^2h_t$ and $\alpha\le C$ on $[t_a,t_b]\times N$, hence the same holds on $M'$ for the lifted objects. So if $(t,x)$ and $(t',x')$ lie on a timelike path in $M'$ and $t_a\le t\le t'\le t_b$, then $d'_{\rm ref}(x,x')\le C^2(t'-t)$. In Lemma~\ref{lem:limit}, if $t_*>0$, this shows that the spatial part of $\tilde\gamma(\sigma)$ is a Cauchy family as $\sigma\to0$, so $\tilde\gamma(\sigma)$ converges to a point of $M'$, which is impossible. In Lemma~\ref{lem:W}(d), the timelike paths that start at $A$ and on which $t\le t_{\max}$ lie in $[t(A),t_{\max}]\times\{x:d'_{\rm ref}(x,x_A)\le R\}$ for some $R$, by the bound just stated; this set is compact. Everything else is unchanged, and so are Sections~\ref{sec:rest} and~\ref{sec:lower} and the proof of Theorem~\ref{thm:main}.
\end{proof}
\section{Examples, and the limits of the theorem}\label{sec:limits}

\subsection*{Exact Kasner-type metrics with variable exponents}

\begin{proof}[Proof of Corollary~\ref{cor:kasner}]
Let $N=\T^n$ with the single patch $U_1=\T^n$, $\alpha=1$, $e_0=\partial_t$ and $e_i=t^{-p_i(x)}\partial_i$. This frame is smooth, orthonormal and tangent to the slices. Since $\alpha=1$, the curves of constant $x$ are geodesics, so $\nabla_{e_0}e_0=0$ and $g(\nabla_{e_0}e_i,e_0)=0$. By the last statement of Lemma~\ref{lem:conn}, which does not use the Fermi--Walker condition, $k(e_i,e_j)=\tfrac12(\partial_th_t)(e_i,e_j)=t^{-1}p_i\,\delta_{ij}$. As $[e_0,e_i]=-t^{-1}p_i\,e_i$, we get $\nabla_{e_0}e_i=\nabla_{e_i}e_0+[e_0,e_i]=0$. So (iii) holds, and
\[
t\,k_{ij}=p_i(x)\,\delta_{ij}=:\kappa_{ij}(x)
\]
exactly. Let $M_+=\max\bigl(0,\max_{i,x}p_i(x)\bigr)<1$, $t_0=\min(1,t_1/2)$ and $L(t)=1+|\log t|$. In \eqref{eq:k} the first and the third term vanish, and $t\,|e_l(t\,k_{ij})|=t^{1-p_l}|\partial_lp_i|\,\delta_{ij}\le Ct^{1-M_+}$. Next
\[
[e_i,e_j]=-(\log t)\,t^{-p_i}(\partial_ip_j)\,e_j+(\log t)\,t^{-p_j}(\partial_jp_i)\,e_i ,
\]
so the coefficients $c_{ijl}=g([e_i,e_j],e_l)$ satisfy $|c_{ijl}|\le CL\,t^{-M_+}$ and $|e_mc_{ijl}|\le CL^2t^{-2M_+}$. For an orthonormal frame the Koszul formula gives $\gamma_{ijl}=\tfrac12(c_{ijl}-c_{jli}+c_{lij})$. Hence \eqref{eq:gamma} holds with $\vp(t)=CL(t)^2t^{1-M_+}$, which tends to $0$, and \eqref{eq:lapse} holds trivially. The eigenvalues of $\kappa(x)$ are the numbers $p_i(x)<1$, and $\nf(\kappa(x))>0$ by assumption. So this is a focusing Kasner-like big bang, and Theorem~\ref{thm:main} applies. The statement for $\R^n$ is Corollary~\ref{cor:cover} for the covering $\R^n\to\T^n$.

In case (a) the big bang is focusing by Lemma~\ref{lem:sign}(c), since $n\ge2$. In case (b), Lemma~\ref{lem:sign}(c) gives $|p_i|<1$, so the $p_i$ are less than $1$, and $\nf=1-S_2>0$. For constant exponents the Ricci tensor of $g$ has, by Lemma~\ref{lem:sign}(a) and the remark after it, the components $t^{-2}(S_1-S_2)$ on $(\partial_t,\partial_t)$, $-t^{-2}(1-S_1)p_i$ on $(e_i,e_i)$, and zero otherwise; with $S_1=1$ this is $(1-S_2)t^{-2}\dd t^2=\dd\phi\otimes\dd\phi$. The volume density is $t^{S_1}=t$, so $\Box\phi=-t^{-1}\partial_t(t\,\partial_t\phi)=0$.
\end{proof}

When a negative exponent is present, the statement overlaps in scope with \cite{Mi,KL}; see Section~\ref{sec:earlier}.

\begin{example}[FLRW-type metrics over a compact base]\label{ex:flrw}
Let $(N,h_*)$ be a compact connected Riemannian $n$-manifold, $n\ge2$, let $0<p<1$, and $g=-\dd t^2+t^{2p}h_*$ on $(0,\infty)\times N$. Cover $N$ by finitely many open sets $U_a$ such that on a neighbourhood of the closure of each $U_a$ there is a smooth $h_*$-orthonormal frame $(\varepsilon_I)$, and put $e_I=t^{-p}\varepsilon_I$. As in the preceding proof, the frame is Fermi--Walker transported and $t\,k_{IJ}=p\,\delta_{IJ}$. The Levi-Civita connection of $t^{2p}h_*$ is that of $h_*$, so $\gamma_{IJL}=t^{-p}\gamma^*_{IJL}$ and $e_M\gamma_{IJL}=t^{-2p}\varepsilon_M\gamma^*_{IJL}$, where the $\gamma^*_{IJL}$ are the connection coefficients of $h_*$ in the frame $\varepsilon$, which are bounded on $U_a$ together with their derivatives. So (iv) holds with $\vp(t)=Ct^{1-p}$, $\kappa=p\,I$ and $\nf(\kappa)=(n-1)p>0$. Theorem~\ref{thm:main} applies. This case is contained in the warped products of \cite{P2}.
\end{example}

\begin{example}[Crossing exponents without continuous eigenvectors]\label{ex:cross}
On $\T^2=\R^2/(2\pi\mathbb Z)^2$ with coordinates $(x,y)$ let
\[
J=\frac38\begin{pmatrix}1&0\\0&1\end{pmatrix}+\frac1{32}\begin{pmatrix}\mu_1&\mu_2\\\mu_2&-\mu_1\end{pmatrix},\qquad\mu_1=1-\cos x,\quad\mu_2=1-\cos y .
\]
Its eigenvalues $\tfrac38\pm\tfrac1{32}\sqrt{\mu_1^2+\mu_2^2}$ lie in $(\tfrac14,\tfrac12)$ and coincide only at the point $(0,0)$. Along the circle $y=0$ the eigenvectors are $\partial_x$ and $\partial_y$; along the circle $x=0$ they are $\partial_x\pm\partial_y$. So no continuous field of eigenvectors exists near $(0,0)$. On $(0,\infty)\times\T^2$ let
\[
g=-\dd t^2+\sum_{a,b}\bigl(t^{2J}\bigr)_{ab}\,\dd x^a\dd x^b,\qquad e_I=\sum_a\bigl(t^{-J}\bigr)_{aI}\,\partial_a\quad(I=1,2),
\]
where $t^{A}=\exp((\log t)A)$ for a matrix $A$ and $(x^1,x^2)=(x,y)$. The frame is orthonormal, because $t^{-J}t^{2J}t^{-J}=I$. As $\partial_t(t^{2J})=2t^{-1}J\,t^{2J}$, we get $k_{IK}=\tfrac12(\partial_th_t)(e_I,e_K)=t^{-1}J_{IK}$, and $[\partial_t,e_I]=-t^{-1}\sum_LJ_{LI}\,e_L$, so that $g(\nabla_{e_0}e_I,e_K)=k_{IK}+g([e_0,e_I],e_K)=0$. Thus (iii) holds and $t\,k=J=\kappa$ exactly.

For $t\le1$ the operator norms satisfy $\|t^{-J}\|\le t^{-1/2}$ and $\|t^{J}\|\le t^{1/4}$. A derivative with respect to $x^a$ is given by
\[
\partial_a\exp(A)=\int_0^1\exp(zA)\,(\partial_aA)\,\exp((1-z)A)\,\dd z ,
\]
so with $L(t)=1+|\log t|$ the first and second coordinate derivatives of $t^{-J}$ are bounded by $CLt^{-1/2}$ and $CL^2t^{-1/2}$, and those of $t^{J}$ by $CLt^{1/4}$ and $CL^2t^{1/4}$. The coefficients in $[e_I,e_K]=\sum_Lc^L_{IK}e_L$ are sums of products of one entry of $t^{J}$, one of $t^{-J}$ and one of a first derivative of $t^{-J}$. Hence $|c^L_{IK}|\le CLt^{-3/4}$ and $|e_Mc^L_{IK}|\le CL^2t^{-5/4}$, and as in the proof of Corollary~\ref{cor:kasner}
\[
t\,|\gamma_{IKL}|\le CLt^{1/4},\qquad t^2|e_M\gamma_{IKL}|\le CL^2t^{3/4},\qquad t\,|e_M(t\,k_{IK})|=t\,|e_MJ_{IK}|\le Ct^{1/2}.
\]
So this is a Kasner-like big bang with $\vp(t)=CL(t)^2t^{1/4}$ in which every direction collapses, and by Theorem~\ref{thm:main} its spacetime is past $C^0$-inextendible.
\end{example}

\begin{example}[An oscillating lapse]\label{ex:lapse}
Let $p_1,\dots,p_n<1$ be constants with $\nf(\diag(p_i))>0$, and on $(0,1)\times\T^n$ let
\[
g=-\alpha(t)^2\dd t^2+\sum_ir(t)^{2p_i}(\dd x^i)^2,\qquad\alpha(t)=1+\tfrac12t^{1/2}\sin(1/t),\qquad r(t)=\int_0^t\alpha .
\]
In the time coordinate $r$ this is an exact Kasner-type metric, so the conclusion of Theorem~\ref{thm:main} is already contained in Corollary~\ref{cor:kasner}. The point is that the foliation by the level sets of $t$ satisfies Definition~\ref{def:class} although $t\,\partial_t\alpha$ is unbounded: no time derivative of the lapse is assumed. Indeed $|\alpha-1|\le\tfrac12t^{1/2}$; with $e_i=r^{-p_i}\partial_i$ the frame is Fermi--Walker transported, $\gamma=0$ and $k_{ij}=r^{-1}p_i\,\delta_{ij}$; and $|r-t|\le\tfrac13t^{3/2}$ gives $|t/r-1|\le\tfrac12t^{1/2}$, hence $|t\,k_{ii}-p_i|\le\tfrac12|p_i|\,t^{1/2}$ and
\[
\bigl|t\,\partial_t(t\,k_{ii})\bigr|=|p_i|\,\frac tr\,\Bigl|1-\frac{t\alpha}{r}\Bigr|\le3\,|p_i|\,t^{1/2}.
\]
\end{example}

\subsection*{Where the theorem fails}

\begin{proposition}\label{prop:ext}
Let $0<p<1$ and let $S^1$ be a circle of any length. The spacetimes
\[
\bigl((0,\infty)\times S^1,\ -\dd t^2+t^{2p}\dd x^2\bigr)\qquad\text{and}\qquad\bigl((0,\infty)\times S^1\times S^1,\ -\dd t^2+t^{2p}\dd x^2+\dd y^2\bigr)
\]
are spacetimes of Kasner-like big bangs with $\vp=0$, with Kasner exponents $p$ and $(p,0)$ and with $\nf=0$. Each of them has a $C^0$-extension with a non-empty past boundary.
\end{proposition}

\begin{proof}
The first statement is the remark after Definition~\ref{def:class}, and $\nf=0$ by Definition~\ref{def:focus}. Write $S^1=\R/\ell\mathbb Z$ and let
\[
\Sigma=\frac{t^{1+p}}{1+p},\qquad X=x-\frac{t^{1-p}-1}{1-p}\ \ (\mathrm{mod}\ \ell).
\]
Since $X-x$ depends on $t$ only, $\iota:(t,x,y)\mapsto(\Sigma,X,y)$ is a well defined smooth map from $M$ to $\Mt=\R\times S^1\times S^1$ (omit $y$ in the first case). It is a diffeomorphism onto $\{\Sigma>0\}$: its Jacobian determinant is $t^p$, and $t$ and then $x$ can be recovered from $(\Sigma,X)$. From $\dd\Sigma=t^p\dd t$ and $\dd x=\dd X+t^{-p}\dd t$,
\[
-\dd t^2+t^{2p}\dd x^2=2\,\dd\Sigma\,\dd X+c(\Sigma)\,\dd X^2,\qquad c(\Sigma)=t^{2p}=\bigl((1+p)\Sigma\bigr)^{2p/(1+p)}\quad(\Sigma>0).
\]
Put $c(\Sigma)=0$ for $\Sigma\le0$. Then $\gt=2\,\dd\Sigma\,\dd X+c(\Sigma)\,\dd X^2+\dd y^2$ is a continuous Lorentzian metric on $\Mt$ (the determinant of its $(\Sigma,X)$ block is $-1$), and $\iota$ is a smooth isometric embedding whose image has the boundary $\{\Sigma=0\}$. Choose $\varepsilon>0$ with $c(\varepsilon)<2$. The curve $\tau\mapsto(\Sigma,X,y)=(\varepsilon\tau,-\varepsilon\tau,0)$, $0\le\tau\le1$, has tangent of squared length $\varepsilon^2(-2+c(\varepsilon\tau))<0$ for all $\tau$, starts on the boundary, lies in the image for $\tau>0$, and is future directed there because $t$ increases along it. So the past boundary is not empty.
\end{proof}

For the line in place of the circle the first extension is the one of Galloway and Ling \cite[Section~3.2]{GL}, in the form used in \cite[Section~8]{P1}. In both examples exactly one direction collapses. By Lemma~\ref{lem:sign}, the Ricci curvature of the model then vanishes in the null directions $\partial_t\pm t^{-p}\partial_x$, and it is along these directions that the metric extends.

\emph{Removing a point.} Let $(M,g)$ be the spacetime of any Kasner-like big bang and $x_0\in N$. Then $M''=(0,t_1)\times(N\setminus\{x_0\})$ with the metric $g$ satisfies (ii) to (v) of Definition~\ref{def:class}, and if the big bang is focusing so is the restricted one. But the inclusion $M''\subset M$ is a $C^0$-extension, and a timelike curve in $M$ that starts on the line $(0,t_1)\times\{x_0\}$ and leaves it at once shows that the past boundary is not empty. So Theorem~\ref{thm:main} does not hold for arbitrary non-compact $N$. The proof uses compactness, or the covering property of Corollary~\ref{cor:cover}, in Lemmas~\ref{lem:glue} and~\ref{lem:limit}, in the choice of the patches, in Step~1 of the proof of Proposition~\ref{prop:inj} and in Lemma~\ref{lem:W}(d).

\subsection*{From a collar to a larger spacetime}

Theorem~\ref{thm:main} is about the spacetime $(0,t_1)\times N$ itself. The following proposition transfers it to any spacetime that contains such a collar of its singularity and is globally hyperbolic with one of the slices as a Cauchy hypersurface.

\begin{proposition}\label{prop:collar}
Let $(D,g_D)$ be a second countable, time-oriented Lorentzian manifold with a continuous metric, and let $(M,g)$ be the spacetime of a focusing Kasner-like big bang, $M=(0,t_1)\times N$. Suppose that $M$ is an open subset of $D$, that $g_D=g$ on $M$ with the same time orientation, and that for some $t_S\in(0,t_1)$ every inextendible timelike path of $D$ meets the slice $S=\{t_S\}\times N$; this holds if $S$ is a Cauchy hypersurface of $D$. Then $(D,g_D)$ is past $C^0$-inextendible.
\end{proposition}

Here a timelike path of $D$ is a piecewise $C^1$ curve, defined on an interval, whose one-sided tangents are timelike and future directed; it is inextendible if it has no end point in $D$ in either direction.

\begin{proof}
Suppose that $\iota:D\to\tilde D$ is a $C^0$-extension with a point $\tilde p\in\partial^-\iota(D)$ and a curve $\tilde\gamma$ as in Definition~\ref{def:past}. As at the beginning of Section~\ref{sec:chart} we identify $D$ with the open set $\iota(D)$. The curve $\tilde\gamma|_{(0,1]}$ is a timelike path of $D$. It has no past end point in $D$: such a point would be the limit of $\tilde\gamma(\sigma)$ as $\sigma\to0$, which is $\tilde p\notin D$. Let $T$ be a smooth future-directed timelike vector field on $D$ (it exists: near each point a vector field with constant components in a chart is timelike and future directed, and such fields can be added with a partition of unity, which exists because $D$ is second countable, since the future cones are convex). Continue $\tilde\gamma|_{(0,1]}$ beyond $\sigma=1$ by the maximal integral curve of $T$ through $\tilde\gamma(1)$, which has no future end point in $D$. The result is an inextendible timelike path $\Gamma:(0,\sigma_+)\to D$ with $\Gamma=\tilde\gamma$ on $(0,1]$. By assumption there is $\sigma_S$ with $\Gamma(\sigma_S)\in S\subset M$. Let $(\sigma_a,\sigma_b)$ be the largest open interval that contains $\sigma_S$ and is mapped by $\Gamma$ into the open set $M$.

\emph{Case 1: $\sigma_a=0$.} Then $\tilde\gamma(\sigma)\in M$ for all small $\sigma>0$. So $\tilde p$ is a boundary point of $M$ in $\tilde D$, the restriction of $\iota$ to $M$ is a $C^0$-extension of $(M,g)$, and a reparametrised initial piece of $\tilde\gamma$ shows that $\tilde p$ belongs to its past boundary. This contradicts Theorem~\ref{thm:main}.

\emph{Case 2: $\sigma_a>0$.} Then $q=\Gamma(\sigma_a)$ is a point of $D\setminus M$ and $\Gamma(\sigma)\in M$ for $\sigma_a<\sigma<\sigma_b$. So $q$ is a boundary point of $M$ in $D$, and the inclusion of $M$ in $D$ is a $C^0$-extension of $(M,g)$. For small $\varepsilon>0$ the curve $\tau\mapsto\Gamma(\sigma_a+\varepsilon\tau)$, $0\le\tau\le1$, is timelike for $g_D$ at every parameter including $0$, starts at $q$, lies in $M$ for $\tau>0$ and is future directed there. It is a piece of $\tilde\gamma$ or of an integral curve of $T$, hence smooth. This again contradicts Theorem~\ref{thm:main}.
\end{proof}

In the existence theorems the foliation is often given on a slab that is closed towards the future, and it is the last slice, the initial hypersurface, that is known to be a Cauchy hypersurface. The following lemma covers this situation.

\begin{lemma}\label{lem:slices}
Let $N$ be a compact manifold, $(D,g_D)$ a time-oriented Lorentzian manifold of dimension $\dim N+1$ with a continuous metric, $0<t_c<\infty$, and let $\Phi:(0,t_c]\times N\to D$ be an injective map of class $C^1$, up to $t=t_c$, with injective differential at every point, such that $\Phi^*g_D=-\alpha^2\dd t^2+h_t$ with a continuous function $\alpha>0$ and Riemannian metrics $h_t$ on $N$ depending continuously on $(t,x)$, and such that $\dd\Phi(\partial_t)$ is future directed. If every inextendible timelike path of $D$ meets $\Phi(\{t_c\}\times N)$, then every inextendible timelike path of $D$ meets $\Phi(\{t\}\times N)$ for every $t\in(0,t_c)$.
\end{lemma}

\begin{proof}
By the inverse function theorem $M_c=\Phi((0,t_c)\times N)$ is open in $D$; we identify it with $(0,t_c)\times N$. Let $c$ be an inextendible timelike path of $D$ and $c(\sigma_c)=\Phi(t_c,x_c)=:p$.

\emph{Step 1: $c(\sigma)\in M_c$ for $\sigma<\sigma_c$ close to $\sigma_c$.} In a chart of $D$ around $p$ and a chart of $N$ around $x_c$ put $\tilde\Phi(t,x)=\Phi(t,x)$ for $t\le t_c$ and $\tilde\Phi(t,x)=2\Phi(t_c,x)-\Phi(2t_c-t,x)$ for $t>t_c$. This map is of class $C^1$ near $(t_c,x_c)$ and its differential there is that of $\Phi$. So it is a $C^1$ diffeomorphism of a neighbourhood of $(t_c,x_c)$ onto a neighbourhood $O$ of $p$, and the points of $O$ whose first coordinate $\tau$ under the inverse map is smaller than $t_c$ belong to $M_c$. The left tangent vector $v$ of $c$ at $\sigma_c$ is timelike and future directed, and $g_D(v,\dd\Phi(\partial_t))=-\alpha^2\dd\tau(v)$; hence $\dd\tau(v)>0$, and $\tau(c(\sigma))<t_c$ for $\sigma<\sigma_c$ close to $\sigma_c$.

\emph{Step 2.} Let $(\sigma_a,\sigma_c)$ be the largest interval of this form that $c$ maps into $M_c$. On it $t\circ c$ is strictly increasing, because $c$ is timelike and future directed. Let $t_a\ge0$ be its limit as $\sigma\to\sigma_a$, and suppose that $t_a>0$. Fix $\sigma_b\in(\sigma_a,\sigma_c)$ and $t_b=t(c(\sigma_b))<t_c$. For $\sigma_a<\sigma\le\sigma_b$ the path lies in the compact set $[t_a,t_b]\times N$, on which $\alpha\le C$ and $h_t\ge C^{-2}h_N$ for a Riemannian metric $h_N$ on $N$ and a constant $C$. Writing $c=(t,x)$, the timelike condition $h_t(\dot x,\dot x)<\alpha^2\dot t^2$ gives $|\dot x|_{h_N}\le C^2\dot t$. So the curve $x$ has finite length, $x(\sigma)$ converges in $N$ as $\sigma\to\sigma_a$, and $c(\sigma)$ converges to a point $q\in M_c$. If $\sigma_a$ belongs to the domain of $c$, then $c(\sigma_a)=q$, and as $M_c$ is open, $c$ maps a neighbourhood of $\sigma_a$ into $M_c$; this contradicts the choice of $\sigma_a$. Otherwise $q$ is a past end point of $c$; this contradicts inextendibility. Hence $t_a=0$, and $t\circ c$ takes every value in $(0,t_c)$.
\end{proof}

\subsection*{What is not covered}

Theorem~\ref{thm:main} needs the limiting exponents to be less than $1$ and the model to have positive Ricci curvature in all null directions. It says nothing about singularities at which $t\,k$ has no limit, such as oscillatory ones; about vacuum singularities, for which the model is Ricci flat; about the future; or about boundary points of an extension that are not past end points of timelike curves. It is a statement about classes of mathematical spacetimes. Whether the singularity in the past of the observed universe belongs to such a class is a separate question, which this paper does not address.
\section{Solutions of the Einstein equations}\label{sec:einstein}

In this section we prove the first statement of Theorem~\ref{thm:einstein}: each of the spacetimes (a)--(d), with the foliation of the source, is the spacetime of a focusing Kasner-like big bang; that is, it satisfies (i)--(v) of Definition~\ref{def:class} and the condition of Definition~\ref{def:focus}.
Only this membership is verified.
The existence theorems and the estimates of the sources are taken as given, as they are stated in \cite{FRS} (arXiv:2012.05888v2), \cite{RSa} (arXiv:1407.6293v2), \cite{RSb} (arXiv:1407.6298v1), \cite{OPR} (arXiv:2309.11370v3), \cite{FR} (arXiv:2602.02373v2) and \cite{F} (arXiv:2409.17065v2); theorem and equation numbers of these works refer to these versions.
In every case $N$ is the torus, or a connected component of the closed manifold, on which the source works, the slices $\{t\}\times N$ are the leaves of its foliation, and $t$ is its time function.
In (a)--(c) this is the constant mean curvature (CMC) time, for which the slice at time $t$ has mean curvature $\tr k=1/t$ in the sign convention of Definition~\ref{def:class}; in (d) it is the Gaussian time, for which $\alpha=1$.
In all cases the spatial coordinates are constant along the normals of the slices, so that the metric has the form $-\alpha^2\dd t^2+h_t$.

\emph{Notation.}
The lapse $\alpha$ is called $n$ in \cite{FRS,RSa,RSb} and $N$ in \cite{OPR,FR}.
The second fundamental form of \cite{FRS,RSa,RSb} is the negative of ours, and that of \cite{OPR,FR,F} is ours; $k$ always denotes ours.
The number of derivatives, called $N$ in \cite{FRS,RSa,RSb} and in Theorem~\ref{thm:einstein}, is written $s$ here.
$C$ denotes constants that may depend on the solution but not on $(t,x)$; their value may change from line to line.
$\mathrm{Id}$ is the identity matrix.

\subsection{Frames and the evolution of the second fundamental form}\label{ein:sec-frames}

Let $g=-\alpha^2\dd t^2+h_t$ be as in (ii) of Definition~\ref{def:class}, on $\mathcal I\times U$, where $\mathcal I\subset(0,\infty)$ is an open interval and $U\subset N$ is open.
Let $(\partial_i)$ be a smooth frame of $U$, extended to $\mathcal I\times U$ independently of $t$; it may consist of coordinate vector fields or not.
Let $P$ be the Weingarten map of the slices: $h_t(PX,Y)=g(\nabla_Xe_0,Y)=(2\alpha)^{-1}(\partial_th_t)(X,Y)$ for $X,Y$ tangent to the slices.
It is self-adjoint for $h_t$.
Vector fields $e_1,\dots,e_n$ tangent to the slices are described by the matrix $E=(E^i{}_I)$ with $e_I=E^i{}_I\partial_i$, and we write $[e_I,e_J]=c_{IJK}e_K$.
For functions and matrices of functions on $U$ we put $\|f\|_{C^m}=\sum_{j\le m}\sum_{i_1,\dots,i_j}\sup_U|\partial_{i_1}\cdots\partial_{i_j}f|$; then $\|fg\|_{C^m}\le C(n,m)\|f\|_{C^m}\|g\|_{C^m}$.

\begin{lemma}\label{ein:lem-frame}
In this setting the following hold.
\begin{enumerate}[label=\textup{(\arabic*)},leftmargin=2.2em]
\item Let $(e_I)$ be a frame of class $C^1$. It is orthonormal and Fermi--Walker transported, as in \textup{(iii)} of Definition~\ref{def:class}, if and only if it is orthonormal at one time and
\begin{equation}\label{ein:transport}
\partial_tE=-\alpha\,PE,\qquad\text{that is,}\qquad[\partial_t,e_I]=-\alpha\,Pe_I .
\end{equation}
In that case $(k_{IJ})=E^{-1}PE$, the matrix of $P$ in the basis $(e_I)$.
\item If the $e_I$ are orthonormal and of class $C^1$, then $\gamma_{IJK}=\frac12(c_{IJK}-c_{JKI}+c_{KIJ})$.
\item If \textup{(iii)} holds, then
\begin{equation}\label{ein:dk}
\partial_tk_{IJ}=(\nabla^2\alpha)(e_I,e_J)+\alpha\bigl[\Ric_g(e_I,e_J)-\Ric_h(e_I,e_J)-(\tr k)\,k_{IJ}\bigr],
\end{equation}
where $\tr k=k_{KK}$, and $\nabla^2\alpha$ and $\Ric_h$ are the Hessian of $\alpha$ and the Ricci tensor with respect to $h_t$:
\begin{equation}\label{ein:hessric}
\begin{aligned}
(\nabla^2\alpha)(e_I,e_J)&=e_Ie_J\alpha-\gamma_{IJK}\,e_K\alpha,\\
\Ric_h(e_I,e_J)&=e_K\gamma_{IJK}-e_I\gamma_{KJK}-\gamma_{KIL}\gamma_{LJK}-\gamma_{KKL}\gamma_{IJL}.
\end{aligned}
\end{equation}
Consequently
\begin{equation}\label{ein:riccati}
\begin{aligned}
t\,\partial_t(t\,k_{IJ})={}&(1-\alpha\,t\tr k)\,t\,k_{IJ}\\
&+t^2\bigl[(\nabla^2\alpha)(e_I,e_J)-\alpha\Ric_h(e_I,e_J)+\alpha\Ric_g(e_I,e_J)\bigr].
\end{aligned}
\end{equation}
\item Let \textup{(iii)} hold, and suppose that at a point $(t,x)$ we have $|t\,k_{IJ}|\le C_0$ and that the left-hand sides of \eqref{eq:lapse} and \eqref{eq:gamma} are at most $\vartheta\le1$, for all indices. Then at that point
\begin{equation}\label{ein:dtk}
|t\,\partial_t(t\,k_{IJ})|\le C(n,C_0)\bigl(\vartheta+|1-t\tr k|+t^2\,|\Ric_g(e_I,e_J)|\bigr).
\end{equation}
\end{enumerate}
\end{lemma}

\begin{proof}
(1) The field $[\partial_t,e_I]=(\partial_tE^i{}_I)\partial_i$ is tangent to the slices, and $[e_0,e_I]=\alpha^{-1}[\partial_t,e_I]+\alpha^{-2}(e_I\alpha)\partial_t$. Hence
\[
g(\nabla_{e_0}e_I,e_J)=g([e_0,e_I],e_J)+g(\nabla_{e_I}e_0,e_J)=\alpha^{-1}h_t\bigl([\partial_t,e_I]+\alpha Pe_I,\,e_J\bigr).
\]
This vanishes for all $I,J$ if and only if \eqref{ein:transport} holds. Under \eqref{ein:transport},
\[
\partial_t\bigl(h_t(e_I,e_J)\bigr)=(\partial_th_t)(e_I,e_J)-\alpha h_t(Pe_I,e_J)-\alpha h_t(e_I,Pe_J)=0,
\]
since $\partial_th_t=2\alpha h_t(P\,\cdot,\cdot)$ and $P$ is self-adjoint. Finally $k_{IJ}=h_t(Pe_I,e_J)$, that is, $PE=E\,(k_{IJ})$.

(2) This is the Koszul formula $2g(\nabla_XY,Z)=g([X,Y],Z)-g([Y,Z],X)+g([Z,X],Y)$ for orthonormal fields.

(3) Since $e_0$ is the unit normal of the slices and the frame is Fermi--Walker transported,
\begin{gather*}
\nabla_{e_I}e_0=k_{IK}e_K,\qquad\nabla_{e_0}e_0=\alpha^{-1}(e_K\alpha)e_K,\\
\nabla_{e_0}e_I=\alpha^{-1}(e_I\alpha)e_0,\qquad\nabla_{e_I}e_J=\gamma_{IJK}e_K+k_{IJ}e_0 ,
\end{gather*}
so that $[e_0,e_I]=\alpha^{-1}(e_I\alpha)e_0-k_{IK}e_K$. Inserting this into $R(e_0,e_I)e_0=\nabla_{e_0}\nabla_{e_I}e_0-\nabla_{e_I}\nabla_{e_0}e_0-\nabla_{[e_0,e_I]}e_0$ and using $\gamma_{IKJ}=-\gamma_{IJK}$ gives
\[
g\bigl(R(e_0,e_I)e_0,e_J\bigr)=e_0(k_{IJ})+k_{IK}k_{KJ}-\alpha^{-1}(\nabla^2\alpha)(e_I,e_J).
\]
The Gauss equation gives $\sum_Kg(R(e_K,e_I)e_J,e_K)=\Ric_h(e_I,e_J)+(\tr k)\,k_{IJ}-k_{IK}k_{KJ}$. The sum of the two left-hand sides is $\Ric_g(e_I,e_J)$, and \eqref{ein:dk} follows. The formulas \eqref{ein:hessric} follow from $\nabla^h_{e_I}e_J=\gamma_{IJK}e_K$ and the antisymmetry of $\gamma_{IJK}$ in $J,K$. All terms are continuous, since $\alpha$ and $h_t$ are $C^3$ and the frame is $C^2$. Finally \eqref{ein:riccati} follows from $t\,\partial_t(t\,k_{IJ})=t\,k_{IJ}+t^2\partial_tk_{IJ}$.

(4) In \eqref{ein:riccati}, $|1-\alpha\,t\tr k|\le|1-t\tr k|+nC_0\vartheta$ and $\alpha\le2$, and by \eqref{ein:hessric} $t^2|(\nabla^2\alpha)(e_I,e_J)|\le\vartheta+n\vartheta^2$ and $t^2|\Ric_h(e_I,e_J)|\le2n\vartheta+2n^2\vartheta^2$.
\end{proof}

Equation \eqref{ein:dk} is the evolution equation for the second fundamental form in all the sources: \cite[(2.22a)]{FRS}; \cite[(3.7b)]{RSa} and \cite[(3.11b)]{RSb}, which are written for the mixed components of $-P$ in coordinates and are equivalent to \eqref{ein:dk} by (1); \cite[(130)]{OPR}; \cite[(14)]{FR}; and \cite[(8b)]{F}, where $\alpha=1$. In these, $\tr k=1/t$ is inserted in the CMC cases, and $\Ric_g$ is expressed by the matter fields.

\subsection{Regularity}\label{ein:sec-reg}

The solutions in (c) and (d) are smooth. Those in (a) and (b) are constructed in Sobolev spaces, and the following lemma gives the joint regularity in $(t,x)$ required in (ii) and (iii). On $\T^n$ we use the standard coordinates and their derivatives $\partial$; $H^r=H^r(\T^n)$ is the Sobolev space of integer order $r$, applied to components; and
\[
s_0=\lfloor n/2\rfloor+1 .
\]

\begin{lemma}\label{lem:reg}
Let $\mathcal I\subset(0,\infty)$ be an open interval. On $\mathcal I\times\T^n$ let $h$ be a family of Riemannian metrics on $\T^n$, $\alpha$ a positive function, $P=(2\alpha)^{-1}h^{-1}\partial_th$, and $X$ a finite tuple of functions that contains the components of $P$. Assume:
\begin{enumerate}[label=\textup{(R\arabic*)},leftmargin=3em]
\item $h$, $X$, $\alpha$, $\partial_th$ and $\partial_tX$ exist and are continuous on $\mathcal I\times\T^n$;
\item the norms of $h(t)$, $X(t)$ and $\alpha(t)$ in $H^{s_0+6}$ are bounded on every compact subset of $\mathcal I$;
\item on $\mathcal I\times\T^n$,
\begin{equation}\label{ein:D1}
\begin{gathered}
\partial_tX=F\bigl(t,h,X,\alpha,\partial h,\partial X,\partial\alpha,\partial^2h,\partial^2\alpha\bigr),\\
-\Delta_h\alpha+c(t,h,X)\,\alpha=t^{-2},
\end{gathered}
\end{equation}
where $F$ and $c$ are smooth functions of their arguments, defined for positive definite $h$, for $\alpha>0$ and for $X$ in an open set that contains the values of $X$, and $c>0$ at the values taken along the solution.
\end{enumerate}
Then $h$ and $\alpha$ are of class $C^3$ and $X$ is of class $C^2$ on $\mathcal I\times\T^n$. If moreover $E$ is a matrix-valued function on $\mathcal I\times\T^n$ with $\partial_tE=-\alpha PE$ and $E(t_*,\cdot)\in C^2(\T^n)$ for one $t_*\in\mathcal I$, then $E$ is of class $C^2$ on $\mathcal I\times\T^n$.
\end{lemma}

\begin{proof}
We use the following standard facts, for integers $r\ge s_0$, so that $r>n/2$: $H^{r+j}\subset C^j(\T^n)$; $\|uv\|_{H^{r'}}\le C\|u\|_{H^r}\|v\|_{H^{r'}}$ for $0\le r'\le r$, and $\|uv\|_{L^2}\le C\|u\|_{H^{r_1}}\|v\|_{H^{r_2}}$ for $r_1,r_2\ge0$ with $r_1+r_2>n/2$; composition with a smooth function is a smooth map from the open set of tuples in $H^r$ with values in its domain into $H^r$; a map from an interval to $H^{r+1}$ that is bounded and is continuous into $C^0(\T^n)$ is continuous into $H^r$, by interpolation; and a pointwise time derivative that is continuous into $H^r$ is the derivative of the $H^r$-valued map.

\emph{Step 1: an elliptic estimate.} Put $\mu=\sqrt{\det h}$, $B=\mu h^{-1}$ and $c_\mu=\mu\,c(t,h,X)$. The second equation of \eqref{ein:D1} is $\mathcal L\alpha=\mu t^{-2}$ with $\mathcal Lz=-\partial_i(B^{ij}\partial_jz)+c_\mu z$. Let $m\ge s_0+2$ and suppose that, at a fixed time, $B^{ij}\xi_i\xi_j\ge\lambda|\xi|^2$, $c_\mu\ge\lambda>0$ and $\|B\|_{H^m}+\|c_\mu\|_{H^{m-1}}\le\Lambda$. Then, with $C_1=C_1(n,m,\lambda,\Lambda)$,
\begin{equation}\label{ein:D2}
\|z\|_{H^m}\le C_1\,\|\mathcal Lz\|_{H^{m-2}}\qquad(z\in H^m).
\end{equation}
Indeed, for a multi-index $\beta$ with $|\beta|\le m-1$,
\[
\lambda\|\partial^\beta z\|_{H^1}^2\le\langle\partial^\beta\mathcal Lz,\partial^\beta z\rangle-\langle[\partial^\beta,B^{ij}]\partial_jz,\partial_i\partial^\beta z\rangle-\langle[\partial^\beta,c_\mu]z,\partial^\beta z\rangle .
\]
The first term is at most $\|\mathcal Lz\|_{H^{m-2}}\|z\|_{H^m}$, after one integration by parts if $\beta\ne0$. The commutators are sums of products $\partial^{\beta'}B\,\partial^{\beta''}\partial z$ and $\partial^{\beta'}c_\mu\,\partial^{\beta''}z$ with $\beta'+\beta''=\beta$, $\beta'\neq0$, and they are bounded in $L^2$ by $C\Lambda\|z\|_{H^{m-1}}$ by the product estimates. Summing over $\beta$ gives $\|z\|_{H^m}\le C(\|\mathcal Lz\|_{H^{m-2}}+\|z\|_{H^{m-1}})$. The last term is removed by interpolation between $H^m$ and $L^2$ and by the case $\beta=0$, which gives $\lambda\|z\|_{H^1}\le\|\mathcal Lz\|_{L^2}$.

\emph{Step 2: time derivatives of the lapse.} Let $m\ge s_0+2$ and $j\ge0$, and suppose that $h\in C^0(\mathcal I;H^m)\cap C^j(\mathcal I;H^{m-1})$, $X\in C^0(\mathcal I;H^{m-1})\cap C^j(\mathcal I;H^{m-2})$ and $\alpha(t)\in H^m$ for all $t$. Then $\alpha\in C^j(\mathcal I;H^m)$. Indeed, $B\in C^j(\mathcal I;H^{m-1})$ and $c_\mu\in C^j(\mathcal I;H^{m-2})$, so $t\mapsto\mathcal L(t)$ is of class $C^j$ into the bounded operators from $H^m$ to $H^{m-2}$; the function $f=\mu t^{-2}$ is $C^j$ into $H^{m-2}$; and \eqref{ein:D2} holds with $C_1$ bounded on compact subsets of $\mathcal I$. For $j=0$ apply \eqref{ein:D2} to
\[
\mathcal L(t)\bigl(\alpha(t)-\alpha(t')\bigr)=f(t)-f(t')-\bigl(\mathcal L(t)-\mathcal L(t')\bigr)\alpha(t').
\]
For $j\ge1$, $\mathcal L(t)$ applied to the difference quotients of $\alpha$ at $t$ converges in $H^{m-2}$ to $f'(t)-\mathcal L'(t)\alpha(t)$; so by \eqref{ein:D2} the difference quotients converge in $H^m$, to a solution $\dot\alpha$ of $\mathcal L\dot\alpha=f'-\mathcal L'\alpha$. This is an equation of the same form with a right-hand side of class $C^{j-1}$, and one concludes by induction on $j$.

\emph{Step 3: the orders.} We claim that for $j=0,1,2,3$
\begin{equation}\label{ein:orders}
h,\,\alpha\in C^j(\mathcal I;H^{s_0+5-j}),\qquad X\in C^j(\mathcal I;H^{s_0+4-j}),
\end{equation}
and $X\in C^0(\mathcal I;H^{s_0+5})$. The Sobolev orders in which the $j$-th time derivatives are continuous are thus
\begin{center}
\begin{tabular}{c|cccc}
$j$&$0$&$1$&$2$&$3$\\\hline
$h$, $\alpha$&$s_0+5$&$s_0+4$&$s_0+3$&$s_0+2$\\
$X$&$s_0+5$&$s_0+3$&$s_0+2$&$s_0+1$
\end{tabular}
\end{center}
For $j=0$ this follows from (R1) and (R2). Let \eqref{ein:orders} hold up to some $j\le2$. Since $\partial_th=2\alpha\,hP$, the product estimate gives $h\in C^{j+1}(\mathcal I;H^{s_0+4-j})$. The right-hand side of the first equation of \eqref{ein:D1} is of class $C^j$ into $H^{s_0+3-j}$, because $\partial^2h$, $\partial^2\alpha$ and $\partial X$ are, and $s_0+3-j>n/2$; so $X\in C^{j+1}(\mathcal I;H^{s_0+3-j})$. Now Step~2 with $m=s_0+4-j\ge s_0+2$, and with $j+1$ in place of $j$, gives $\alpha\in C^{j+1}(\mathcal I;H^{s_0+4-j})$. This is \eqref{ein:orders} for $j+1$.

By \eqref{ein:orders} and $H^{s_0+3-j}\subset C^{3-j}(\T^n)$, all derivatives $\partial^\beta\partial_t^j$ of $h$ and $\alpha$ with $j+|\beta|\le3$, and of $X$ with $j+|\beta|\le2$, exist and are continuous on $\mathcal I\times\T^n$, in any order of differentiation. For the last assertion, the coefficient $-\alpha P=-\frac12h^{-1}\partial_th$ of the linear equation for $E$ is of class $C^2$ on $\mathcal I\times\T^n$, and solutions of linear ordinary differential equations depend in a $C^2$ way on parameters when the coefficients and the initial values do.
\end{proof}

\emph{Application to} (a). In \cite[Theorem~6.1]{FRS} the unknowns are the lapse $\alpha$, the frame and coframe components $E^i{}_I$ and $\omega^I{}_i$, and $k^{\rm FRS}_{IJ}$, $\gamma_{IJK}$, $\psi$; the metric is $h_{ij}=\omega^A{}_i\omega^A{}_j$. By \cite[(6.3a), (6.3b)]{FRS} these functions (except $\psi$), $e_I\psi$ and $\partial_t\psi$ are bounded in $H^s$ on compact subsets of $(0,1]$. Let $X=(P,v,w)$ with $P^i{}_j=-E^i{}_Ik^{\rm FRS}_{IJ}\omega^J{}_j$, $v=\alpha^{-1}\partial_t\psi$ and $w_i=\partial_i\psi=\omega^I{}_ie_I\psi$. By the product estimates, (R2) holds when $s\ge s_0+6=\lfloor n/2\rfloor+7$. The Einstein--scalar field equations $\Ric_g=\dd\psi\otimes\dd\psi$, $\Box_g\psi=0$ \cite[(1.1a), (1.1b)]{FRS} and $\tr k=1/t$ give, by \eqref{ein:dk} (which, as an identity between tensors on the slices, holds for every metric $-\alpha^2\dd t^2+h_t$ of class $C^2$) and Lemma~\ref{ein:lem-frame}(1),
\begin{equation}\label{ein:scalar}
\begin{gathered}
\partial_tP=h^{-1}\nabla^2\alpha+\alpha\bigl(-h^{-1}\Ric_h-t^{-1}P+h^{-1}w\otimes w\bigr),\\
\partial_tv=\alpha\bigl(\operatorname{div}_h(h^{-1}w)-t^{-1}v\bigr)+h^{-1}(\dd\alpha,w),\qquad\partial_tw=\dd_x(\alpha v),\\
-\Delta_h\alpha+\bigl(\tr(P^2)+v^2\bigr)\alpha=t^{-2};
\end{gathered}
\end{equation}
these are \cite[(2.22a), (2.24)]{FRS}, and \cite[(2.25)]{FRS} combined with the constraint \cite[(2.26a)]{FRS}, written in coordinates. The system has the form \eqref{ein:D1}, with $c=\tr(P^2)+v^2\ge(\tr P)^2/n=1/(nt^2)$. The source states that $(g,\psi)$ is a classical solution on $(0,1]\times\T^n$; we take this to mean that $g$ and $\psi$ are of class $C^2$, which gives (R1). This reading of the source is an assumption of case (a). Then Lemma~\ref{lem:reg} applies on $\mathcal I=(0,1)$: $\alpha$ and $h$ are $C^3$. The matrix $E$ satisfies $\partial_tE=-\alpha PE$ by \cite[(2.23a)]{FRS}, and $E(t,\cdot)\in H^s\subset C^2(\T^n)$, so the frame is $C^2$.

\emph{Application to} (b). The solution of \cite[Theorem~15.1]{RSb} is the solution of the local existence theorem \cite[Theorem~14.1]{RSb}, continued to $(0,1]$. By \cite[(14.51), (14.52)]{RSb}, with $s\ge8$, the components of $h$ and of $k^{\rm RS}$ and the lapse are of class $C^7$, $C^6$ and $C^8$ on $(0,1]\times\T^3$. So here the regularity is part of the statement of the source. Lemma~\ref{lem:reg} gives it as well ($n=3$, $s_0=2$), with $X=(P,p,u)$, where $P=-k^{\rm RS}$ in mixed components, $p>0$ is the pressure and $u=(u^i)$ is the spatial part of the fluid velocity: (R1) and (R2) hold by \cite[(14.52), (14.53)]{RSb}; the equations are \cite[(3.11b), (3.12a), (3.12b), (3.13)]{RSb}; the Euler equations (3.12a), (3.12b) are linear in $(\partial_tp,\partial_tu)$ with a coefficient matrix of determinant $8p^3(1+|u|_h^2)$, and their other terms contain at most first spatial derivatives of $p$, $u$, $h$ and $\alpha$, once $\partial_th$ is replaced by $2\alpha\,hP$; and $c=\tr(P^2)+2p(1+|u|_h^2)$ by (3.13) and the constraint \cite[(3.10a)]{RSb}.

\subsection{Membership}\label{ein:sec-member}

\begin{proposition}\label{prop:member}
In each of the following cases, the manifold $N$, the number $t_1$, the metric $g=-\alpha^2\dd t^2+h_t$ on $(0,t_1)\times N$, the frames and the function $\vp$ described satisfy \textup{(i)--(iv)} of Definition~\ref{def:class}, with suitable $t_0$ and $C$. Condition \textup{(v)} and the focusing condition of Definition~\ref{def:focus} hold under the conditions stated in each case.
\begin{enumerate}[label=\textup{(\alph*)},leftmargin=2.2em]
\item \emph{\cite[Theorem~6.1]{FRS}.} Let $n\ge3$; let $\tilde q_1,\dots,\tilde q_n$ and $\tilde B$ be the constants of the background generalised Kasner solution, whose scalar field is $\tilde B\log t$; let $q$ and $\sigma$ be the parameters fixed in \cite[(3.6)]{FRS}, and $N_0\ge1$; and let $(g,\psi)$ on $(0,1]\times\T^n$ be a solution of the Einstein--scalar field equations given by that theorem, with $s\ge\lfloor n/2\rfloor+7$. We write $\epsilon$ for the norm \cite[(6.2)]{FRS} of the perturbation of the data. Take $N=\T^n$, $t_1=1$, the CMC time and the transported coordinates of the source, and on the single patch $U_1=\T^n$ the frame $(e_I)$ of the source. Then $k_{IJ}=-k^{\rm FRS}_{IJ}$, $\gamma_{IJK}$ is the $\gamma_{IJK}$ of the source, and \textup{(i)--(iv)} hold with
\[
\vp(t)=Ct^{\sigma},\qquad\kappa_{IJ}=-\kappa^{(\infty)}_{IJ}.
\]
The eigenvalues of $\kappa(x)$ are the final exponents $q^{(\infty)}_I(x)$ of \cite[(6.5)]{FRS}. At every point they satisfy $\sum_Iq^{(\infty)}_I=1$ and $\sum_I(q^{(\infty)}_I)^2=1-(B^{(\infty)})^2$, where $B^{(\infty)}$ is the limit of $t\,\partial_t\psi$ \cite[(6.4a), (6.7)]{FRS}. If $B^{(\infty)}$ vanishes nowhere on $\T^n$, then \textup{(v)} holds and the big bang is focusing, whatever the signs of the exponents. This is the case when $\tilde B\neq0$, that is, when the background scalar field is not constant, and $C\epsilon<|\tilde B|$, where $C$ is the constant of \cite[(6.4b)]{FRS}. Every direction collapses if and only if all $q^{(\infty)}_I$ are positive on $\T^n$; this is the case when all $\tilde q_I$ are positive and $C\epsilon<\min_I\tilde q_I$, where $C$ is the constant of \cite[(6.6)]{FRS}, and then $B^{(\infty)}$ vanishes nowhere. No statement is made for solutions for which $B^{(\infty)}$ has a zero, in particular for vacuum solutions.
\item \emph{\cite[Theorem~15.1]{RSb}.} Let $(g,p,u)$ on $(0,1]\times\T^3$ be a solution of the Einstein--stiff fluid equations given by that theorem, with $s\ge8$ and smallness parameter $\epsilon$. Take $N=\T^3$, $t_1=1$, the CMC time and the transported coordinates of the source, $P=-k^{\rm RS}$, and on the single patch $U_1=\T^3$ the frame $e_I=E^i{}_I\partial_i$, where $E$ is the solution of \eqref{ein:transport} on $(0,1)\times\T^3$ for which $E(\frac12,\cdot)$ is the Gram--Schmidt orthonormalisation of $(\partial_1,\partial_2,\partial_3)$ with respect to $h_{1/2}$. There is $\epsilon_0>0$ such that for $\epsilon\le\epsilon_0$, \textup{(i)--(iv)} hold with $\vp(t)=Ct^{1/2}$. The eigenvalues of $\kappa(x)$ are those of $-K_{\rm Bang}(x)$, the limit of $tP$ \cite[(15.8c)]{RSb}, and they lie in $[\frac13-C\epsilon,\frac13+C\epsilon]\subset(0,1)$. So \textup{(v)} holds, every direction collapses, and the big bang is focusing.
\item \emph{\cite[Theorem~12]{OPR} and \cite[Theorem~11]{FR}.} Let $n\ge3$, let $(M',g,\varphi)$ be the maximal globally hyperbolic development of smooth data on a closed manifold $\Sigma$ as in one of these theorems, let $\sigma=\min(\sigma_V/3,\sigma_p/5)$, and let $\Xi$ be the diffeomorphism of the source from $(0,t_1]\times\Sigma$ onto the past of the initial hypersurface, where $t_1$ (called $t_0$ there) is the inverse of the mean curvature of the data. Take for $N$ a connected component of $\Sigma$, and the metric $\Xi^*g$. We use the following from \cite[Proposition~70 and Section~7]{OPR} and \cite[Section~4]{FR}: $\Xi^*g=-\alpha^2\dd t^2+h_t$ with $\alpha$ and $h$ smooth; and there are a finite covering $\pi:\hat\Sigma\to\Sigma$ (the identity in \cite{OPR}, where $\Sigma$ is assumed to have a global frame) and, on $(0,t_1]\times\hat\Sigma$, a smooth frame $(e_I)$ that is tangent to the slices, orthonormal for the pulled back metric and satisfies \cite[(53)]{OPR}, and for which the hypotheses of \cite[Theorem~19]{FR} hold with $\varepsilon=\sigma$. Let $U_1,\dots,U_r$ be evenly covered connected open sets that cover $N$, and on $(0,t_1)\times U_a$ take the image of $(e_I)$ under $\mathrm{id}\times\pi$ along a local section of $\pi$. Then \textup{(i)--(iv)} hold with $\vp(t)=Ct^{\sigma/4}$. The eigenvalues of $\kappa(x)$ are the limiting exponents $\mathring p_1(x),\dots,\mathring p_n(x)$ of the theorems. They satisfy $\sum_I\mathring p_I=1$ and $\sum_I\mathring p_I^2=1-\mathring\Psi^2$, where $\mathring\Psi$ is the limit of $t\,e_0\varphi$ (called $\mathring\Phi_1$ in \cite{OPR}), and they are less than $1$; so \textup{(v)} always holds. The big bang is focusing if and only if $\mathring\Psi$ vanishes nowhere on $N$. For $n=3$ all $\mathring p_I$ are positive: every direction collapses, and the big bang is focusing. For $n\ge4$ exponents may be negative, and the condition is that $\mathring\Psi$ vanishes nowhere on $N$; it holds in particular when all $\mathring p_I$ are positive.
\item \emph{\cite[Theorem~1.10]{F}.} Let $n=3$, let $(\Sigma,\mathring{\mathcal H},\mathring{\mathcal K},\mathring\Phi,\mathring\Psi)$ be initial data on the singularity, with eigenvalues $p_1<p_2<p_3$ of $\mathring{\mathcal K}$, let $V$ be an admissible potential, $\varepsilon$ the number of \cite[Definition~1.9]{F}, and $g=-\dd t^2+h_t$, $\varphi$ on $(0,T)\times\Sigma$ a solution as in that theorem. Assume that $p_1>0$ on $\Sigma$. Take for $N$ a connected component of $\Sigma$, $t_1=T$, $\alpha=1$, a finite cover of $N$ by open sets $U_a$ such that on a neighbourhood $U_a'$ of the closure of $U_a$ there is a smooth $\mathring{\mathcal H}$-orthonormal frame $(u_1,u_2,u_3)$ with $\mathring{\mathcal K}u_i=p_iu_i$, and on $(0,T)\times U_a$ the frame $(Y_I)$ that is parallel along the curves $t\mapsto(t,x)$ and equals, at one time $t_*$, the Gram--Schmidt orthonormalisation of $(u_1,u_2,u_3)$ with respect to $h_{t_*}$. Then \textup{(i)--(iv)} hold with $\vp(t)=Ct^{\varepsilon/4}$. The eigenvalues of $\kappa(x)$ are $p_1(x),p_2(x),p_3(x)$, and they lie in $(0,1)$. So \textup{(v)} holds, every direction collapses, and the big bang is focusing.
\end{enumerate}
\end{proposition}

In (a), the proof of (iv) uses the background exponents only through the inequalities $|\tilde q_I|<q<1-2\sigma$ of \cite[(3.6)]{FRS}; their signs play no role. Positive exponents $\tilde q_I$ with sum $1$ satisfy the stability condition \cite[(6.1)]{FRS}. In (c) with $n\ge4$ the relations satisfied by the $\mathring p_I$ do not exclude a negative exponent: for $n=4$ the numbers $(-1,25,35,41)/100$ (for $n>4$, together with $n-4$ exponents equal to $0$) have sum $1$ and sum of squares $0.3532<1$, and satisfy $\mathring p_I+\mathring p_J-\mathring p_K<1$ for $I\ne J$; at a point with such exponents $\mathring\Psi^2=0.6468$, so the focusing condition holds there. In (d), the assumption $p_1>0$ enters the proof of (iv) at one place: the coefficient $b^1_{23}\,t^{2p_1}$ in the commutator of the rescaled eigenvectors $t^{-p_2}u_2$ and $t^{-p_3}u_3$ tends to zero because $p_1>0$. It also gives $D_+=\Sigma$ in the notation of \cite{F}, so that the estimates of the source can be quoted in one form.

\begin{proof}[Proof of \textup{(a)}]
$N=\T^n$ is compact and connected, and the metric and the frame have the regularity required in (ii) and (iii) by the application of Lemma~\ref{lem:reg} above. The frame is tangent to the slices, orthonormal, and satisfies $\nabla_{e_0}e_I=\alpha^{-1}(e_I\alpha)e_0$ by \cite[(2.8)--(2.10)]{FRS}; this gives the Fermi--Walker condition of (iii). By \cite[(2.15), (2.17), (2.18)]{FRS}, $k=-k^{\rm FRS}$, $\tr k=1/t$, and $\gamma$ is the same.

The background frame is $\tilde e_I=t^{-\tilde q_I}\partial_I$, and $t\,\tilde k_{IJ}=\tilde q_I\delta_{IJ}$ in our sign. By \cite[(3.6)]{FRS}, $|\tilde q_I|<q<1-2\sigma$, so that $t^{-\tilde q_I}\le t^{-q}$ for $0<t\le1$. The norms of the source are norms of component functions with coordinate derivatives \cite[(3.2)--(3.5)]{FRS}. So \cite[(6.3a), (6.4a)]{FRS} with $N_0\ge1$ give, for $0<t\le1$,
\begin{gather*}
|E|+|\partial E|\le Ct^{-q},\qquad|\gamma|+|\partial\gamma|+|e_I\psi|\le C\epsilon\,t^{-q},\\
|\alpha-1|\le C\epsilon\,t^{\sigma},\qquad|e_I\alpha|+|\partial(e_I\alpha)|\le C\epsilon\,t^{\sigma-q},\\
|t\,k_{IJ}|\le C,\qquad|\partial(t\,k_{IJ})|\le C\epsilon,\qquad|t\,k_{IJ}-\kappa_{IJ}|\le C\epsilon\,t^{\sigma},
\end{gather*}
and $\kappa$ is continuous and symmetric. Since $e_L=E^i{}_L\partial_i$,
\begin{gather*}
t\,|e_I\alpha|\le Ct^{1-q+\sigma},\qquad t^2|e_Ie_J\alpha|\le Ct^{2-2q+\sigma},\qquad t\,|e_L(t\,k_{IJ})|\le Ct^{1-q},\\
t\,|\gamma_{IJK}|\le Ct^{1-q},\qquad t^2|e_L\gamma_{IJK}|\le Ct^{2-2q}.
\end{gather*}
As $1-q>2\sigma$, this gives \eqref{eq:lapse}, \eqref{eq:gamma} and the bound for the first two terms of \eqref{eq:k}, with $\vp=Ct^\sigma$. For the third term we use \eqref{ein:dtk} for small $t$: $1-t\tr k=0$ and $\Ric_g(e_I,e_J)=(e_I\psi)(e_J\psi)$, so that $|t\,\partial_t(t\,k_{IJ})|\le C(t^\sigma+t^{2-2q})\le Ct^\sigma$. This proves (iv).

The eigenvalues of $\kappa(x)=-\kappa^{(\infty)}(x)$ are the $q^{(\infty)}_I(x)$ by their definition in the source, and the two relations are \cite[(6.7)]{FRS}. At a point where $B^{(\infty)}\neq0$ we have $\sum_Iq^{(\infty)}_I=1$ and $\sum_I(q^{(\infty)}_I)^2<1$, so by Lemma~\ref{lem:sign}(c) all $q^{(\infty)}_I$ are less than $1$ in absolute value and $\nf(\kappa(x))=B^{(\infty)}(x)^2>0$. By \cite[(6.4b)]{FRS}, $|B^{(\infty)}-\tilde B|\le C\epsilon$, and by \cite[(6.6)]{FRS}, $|q^{(\infty)}_I-\tilde q_I|\le C\epsilon$. If all $q^{(\infty)}_I$ are positive at a point, then $\sum_I(q^{(\infty)}_I)^2<(\sum_Iq^{(\infty)}_I)^2=1$ there, so $B^{(\infty)}\neq0$.
\end{proof}

\begin{proof}[Proof of \textup{(b)}]
By \cite[(15.4a)]{RSb} the metric is $-\alpha^2\dd t^2+h_{ij}\dd x^i\dd x^j$ on $(0,1]\times\T^3$, and it is $C^3$ by the application to (b) above. By \cite[(3.11a)]{RSb}, $\partial_th=-2\alpha\,hk^{\rm RS}$, so $P=-k^{\rm RS}$ is the Weingarten map of Section~\ref{ein:sec-frames}, and it is $C^2$. The matrix $E(\frac12,\cdot)$ is $C^2$, hence so is $E$, and by Lemma~\ref{ein:lem-frame}(1) the frame is orthonormal and Fermi--Walker transported. This gives (i)--(iii).

Let $\theta=c\sqrt\epsilon$ be the loss in the exponents of the source, and let $\|\cdot\|_{C^2}$ refer to the standard coordinates of $\T^3$, as do the norms of the source \cite[Definition~5.2]{RSb}. Since $s\ge8$, \cite[(15.8a), (15.8c), (15.8d), (15.8e), (15.9b), (15.9c)]{RSb} give for $0<t\le1$
\begin{equation}\label{ein:RS}
\begin{gathered}
\|\alpha-1\|_{C^2}\le C\epsilon\,t^{4/3-\theta},\qquad\|tP-\tfrac13\mathrm{Id}\|_{C^2}\le C\epsilon,\\
t^2p\le1,\qquad|u^i|\le C\epsilon\,t^{1/3-\theta}.
\end{gathered}
\end{equation}
Put $Z=t^{1/3}E$ and $Q=\alpha\,tP-\frac13\mathrm{Id}$. By \eqref{ein:transport}, $t\,\partial_tZ=-QZ$ and $t\,\partial_t(Z^{-1})=Z^{-1}Q$, and $\|Q\|_{C^2}\le C\epsilon$ by \eqref{ein:RS}. Gr\"onwall's inequality in the variable $-\ln t$ gives $\|Z\|_{C^2}+\|Z^{-1}\|_{C^2}\le Ct^{-\delta}$ for $t\le\frac12$, where $\delta$ is a fixed multiple of $\sup_t\|Q\|_{C^2}$. The constants in \eqref{ein:RS} and the constant $c$ in $\theta=c\sqrt\epsilon$ are those of \cite[Theorem~15.1]{RSb}; they depend on the regularity index $s$ and not on the solution. So we can choose $\epsilon_0$ so that $\delta\le\frac1{100}$ and $\theta\le\frac1{100}$. Thus
\[
\|E\|_{C^2}\le Ct^{-1/3-\delta},\qquad\|E^{-1}\|_{C^2}\le Ct^{1/3-\delta}\qquad(0<t\le\tfrac12).
\]
\emph{The lapse.} From $e_I=E^i{}_I\partial_i$ and \eqref{ein:RS}, $t\,|e_I\alpha|\le Ct^{2-\delta-\theta}$ and $t^2|e_Ie_J\alpha|\le Ct^{8/3-2\delta-\theta}$.

\emph{The connection coefficients.} In coordinates $c_{IJK}=(E^{-1})^K{}_j(E^i{}_I\partial_iE^j{}_J-E^i{}_J\partial_iE^j{}_I)$, so $\|c_{IJK}\|_{C^1}\le Ct^{-1/3-3\delta}$, and the same holds for $\gamma_{IJK}$ by Lemma~\ref{ein:lem-frame}(2). Hence $t\,|\gamma_{IJK}|\le Ct^{2/3-3\delta}$ and $t^2|e_L\gamma_{IJK}|\le Ct^{4/3-4\delta}$.

\emph{The second fundamental form.} By Lemma~\ref{ein:lem-frame}(1), $S:=(t\,k_{IJ})=Z^{-1}(tP)Z$, so $\|S-\frac13\mathrm{Id}\|_{C^1}\le C\epsilon\,t^{-2\delta}$ and $t\,|e_L(t\,k_{IJ})|\le C\epsilon\,t^{2/3-3\delta}$. The symmetric matrix $S$ has the eigenvalues of $tP$, which lie within $C\epsilon$ of $\frac13$ by \eqref{ein:RS}; in particular $|t\,k_{IJ}|\le1$. For the stiff fluid, $\Ric_g=2p\,\mathbf u^\flat\otimes\mathbf u^\flat$ with the four-velocity $\mathbf u$ \cite[(1.1a), (1.2)]{RSb}, and $g(\mathbf u,e_I)=h_{ij}u^iE^j{}_I=(E^{-1})^I{}_iu^i$ by \cite[(15.4b)]{RSb}; so $t^2|\Ric_g(e_I,e_J)|\le C\epsilon^2t^{4/3-2\delta-2\theta}$. As $\tr k=1/t$, \eqref{ein:dtk} and the bounds above give $|t\,\partial_t(t\,k_{IJ})|\le Ct^{2/3-3\delta}\le Ct^{1/2}$ for small $t$. Integrating in $t$, $S(t,\cdot)$ converges uniformly as $t\to0$ to a continuous symmetric matrix $\kappa$, and $|t\,k_{IJ}-\kappa_{IJ}|\le Ct^{1/2}$.

All terms of (iv) are thus bounded by $Ct^{1/2}$. The eigenvalues of $\kappa(x)$ are the limits of the eigenvalues of $S(t,x)$, which are those of $tP(t,x)$; and $tP\to-K_{\rm Bang}$ by \cite[(15.8c)]{RSb}. So they lie in $[\frac13-C\epsilon,\frac13+C\epsilon]\subset(0,1)$, after decreasing $\epsilon_0$. Then every direction collapses, and the big bang is focusing by Lemma~\ref{lem:sign}(c).
\end{proof}

\begin{proof}[Proof of \textup{(c)}]
The map $\mathrm{id}\times\pi$ is a local isometry for the pulled back metric and preserves $t$. It therefore carries $\alpha$, the frame, $k_{IJ}$, $\gamma_{IJK}$ and their derivatives along the frame and along $\partial_t$ on $(0,t_1)\times\hat\Sigma$ to the corresponding objects on $(0,t_1)\times U_a$, and it suffices to verify (iii) and (iv) on $\hat\Sigma$. The frame is smooth, and \cite[(53)]{OPR}, $\nabla_{e_0}e_I=e_I(\ln\alpha)e_0$, gives the Fermi--Walker condition. The second fundamental form of the sources is ours \cite[Appendix~A.3]{FR}, and $\tr k=1/t$.

We use the notation of Section~\ref{ein:sec-frames} with $U=\hat\Sigma$ and with the reference frame of the sources as $(\partial_i)$; then the $E^i{}_I$ are their $e^i_I$, the $c_{IJK}$ are their $\gamma_{IJK}$, and $\|\cdot\|_{C^m}$ are their norms \cite[Appendix~A.4]{FR}. By \cite[(27a)--(27c), (28a), (28b)]{FR} with $\varepsilon=\sigma$, for $0<t\le t_1$,
\begin{gather*}
\|E\|_{C^1}\le Ct^{-1+2\sigma},\qquad\|c_{IJK}\|_{C^1}+|e_I\varphi|\le Ct^{-1+\sigma},\\
\|t\,k_{IJ}\|_{C^1}\le C,\qquad\|e_I\alpha\|_{C^1}\le Ct^{-1+3\sigma},\qquad|\alpha-1|\le Ct^{\sigma/2},\\
|t\,k_{IJ}-\mathring{\mathsf K}_{IJ}|+|t\,e_0\varphi-\mathring\Psi|\le Ct^{\sigma/4},
\end{gather*}
with smooth functions $\mathring{\mathsf K}_{IJ}=\mathring{\mathsf K}_{JI}$ and $\mathring\Psi$ on $\hat\Sigma$. We take $\kappa=\mathring{\mathsf K}$, composed with the local section on $U_a$. Since $e_L=E^i{}_L\partial_i$ and by Lemma~\ref{ein:lem-frame}(2),
\begin{gather*}
t\,|e_I\alpha|\le Ct^{3\sigma},\qquad t^2|e_Ie_J\alpha|\le Ct^{5\sigma},\qquad t\,|e_L(t\,k_{IJ})|\le Ct^{2\sigma},\\
t\,|\gamma_{IJK}|\le Ct^{\sigma},\qquad t^2|e_L\gamma_{IJK}|\le Ct^{3\sigma}.
\end{gather*}
For the last term of \eqref{eq:k} we use \eqref{ein:dtk} with $\Ric_g(e_I,e_J)=(e_I\varphi)(e_J\varphi)+\frac2{n-1}V(\varphi)\delta_{IJ}$ \cite[(51)]{OPR}. Here $t^2|(e_I\varphi)(e_J\varphi)|\le Ct^{2\sigma}$, and $t^2|V(\varphi)|\le Ct^{2\sigma_V}\le Ct^{6\sigma}$ by \cite[(47)]{FR}, which follows from the bound $|\varphi|\le|\ln t|+C$ \cite[(37)]{FR} and the growth condition \cite[(7)]{FR} on $V$. So $|t\,\partial_t(t\,k_{IJ})|\le Ct^{\sigma/2}$ for small $t$, and (iv) holds with $\vp=Ct^{\sigma/4}$. A bound for $\partial_t(t\,k_{IJ})$ with the exponent $\sigma/4$ is also derived in the proof of \cite[Theorem~19]{FR}.

Since $\tr k=1/t$, the eigenvalues of $(t\,k_{IJ})(t,x)$ are those of the expansion-normalised Weingarten map of the slice, which converge to the $\mathring p_I$ by \cite[(16a)]{OPR}; in \cite[Section~4]{FR} the $\mathring p_I$ are defined as the eigenvalues of the matrix $(\mathring{\mathsf K}_{IJ})$. So the $\mathring p_I(x)$ are the eigenvalues of $\kappa(x)$. Letting $t\to0$ in $t\tr k=1$ gives $\sum_I\mathring p_I=\tr\kappa=1$. One of the hypotheses of \cite[Theorem~19]{FR} is \cite[(26)]{FR}, $|1-t^2k_{IJ}k_{IJ}-(t\,e_0\varphi)^2|\le Ct^{2\sigma}$; letting $t\to0$ in it gives $\sum_I\mathring p_I^2+\mathring\Psi^2=\kappa_{IJ}\kappa_{IJ}+\mathring\Psi^2=1$. The sources state these relations in \cite[(14)]{OPR}, where $\mathring\Phi_1$ is the limit of $t\,e_0\varphi$ \cite[Definition~7, (16b)]{OPR}, and in \cite[(33)]{FR}. They also state $\mathring p_I+\mathring p_J-\mathring p_K<1$ for $I\neq J$ \cite[(15)]{OPR}, \cite[Definition~6]{FR}. With $K=J$ this gives $\mathring p_I<1$, which is (v). (If the inequality is read for three distinct indices only, (v) still follows: $\sum_I\mathring p_I=1$ and $\sum_I\mathring p_I^2\le1$ give $\mathring p_I\le1$, with equality only for exponents $(1,0,\dots,0)$, which violate the inequality.) By Lemma~\ref{lem:sign}(c), $\nf(\kappa(x))=1-\sum_I\mathring p_I(x)^2=\mathring\Psi(x)^2$, so the big bang is focusing if and only if $\mathring\Psi$ has no zero. If $n=3$ and $\{I,J,K\}=\{1,2,3\}$, the inequality gives $1-2\mathring p_K<1$, that is, $\mathring p_K>0$. If all $\mathring p_I$ are positive at a point, then $\sum_I\mathring p_I^2<(\sum_I\mathring p_I)^2=1$ there, so $\mathring\Psi\ne0$.
\end{proof}

\begin{proof}[Proof of \textup{(d)}]
The solution is smooth \cite[Theorem~3.44]{F}, and the second fundamental form of the source is ours. The frame $(Y_I)$ is smooth, tangent to the slices and orthonormal, because $\partial_t$ is parallel along the curves $t\mapsto(t,x)$, which are geodesics; and $\nabla_{e_0}Y_I=0$ implies the condition of (iii). Since $\alpha=1$, \eqref{eq:lapse} holds with any $\vp\ge0$. Let $p_*=\max_\Sigma p_3$. As $p_1>0$ on $\Sigma$ and $p_1+p_2+p_3=1$ \cite[Definition~1.2]{F}, we have $0<p_i<1$; and by \cite[Definitions~1.8 and 1.9]{F}, $D_+=\Sigma$ and
\begin{equation}\label{ein:eps}
\varepsilon\le\min\bigl\{2\min_\Sigma p_1,\,1-p_*\bigr\}.
\end{equation}

The solution is a locally Gaussian development of the data in the sense of \cite[Definition~1.5]{F}, with the constant $\delta$ of that definition equal to $\varepsilon$. So \cite[Theorem~1.12 and Corollary~1.13]{F} apply, with $\sigma=\varepsilon/2$ and for $t<T'$ with some $T'\le\min\{T,1\}$. They are stated for a global eigenframe of $\mathring{\mathcal K}$, which exists on a finite covering of $\Sigma$ \cite[Remark~4.5]{F}; the pull-back of the solution to this covering is a locally Gaussian development of the pulled back data. Since an orthonormal eigenframe is unique up to signs, the estimates hold on $U_a'$ with the frame $(u_i)$. Let $(\omega^i)$ be the dual coframe, $K=P$ the Weingarten map, $\Pi=\diag(p_1,p_2,p_3)$, and use the notation of Section~\ref{ein:sec-frames} with $U=U_a$ and $(\partial_i)=(u_i)$. Then for every integer $\ell\ge0$ and $0<t<T'$
\begin{equation}\label{ein:F}
\begin{gathered}
\|h_t(t^{-p_i}u_i,t^{-p_k}u_k)-\delta_{ik}\|_{C^\ell}\le C_\ell t^{\sigma},\\
\|\omega^k(tKu_i)-p_i\delta_{ik}\|_{C^\ell}+|t\,\partial_t(\omega^k(tKu_i))|\le C_\ell t^{\sigma}\min\{1,t^{2(p_i-p_k)}\} .
\end{gathered}
\end{equation}
In the second line the right-hand side depends on the point $x$; the bound is to be read pointwise, at each $x\in U_a$ for every derivative of order at most $\ell$, and it is used in this form below. In the source these are the bounds for $\bar{\mathcal H}-\mathring{\mathcal H}$, for $tK-\mathring{\mathcal K}$ and for the components $tK(e_i,\omega^k)$ with $i\ne k$ in \cite[Theorem~1.12]{F}, and the bounds for $t\partial_t(tK(e_i,\omega^k))$ in \cite[Corollary~1.13]{F}; for $i\neq k$ the latter has the factor $t^{\sigma+2(p_i-p_1)}$ on $D_+$, which is at most $t^\sigma\min\{1,t^{2(p_i-p_k)}\}$ because $p_1\le p_i,p_k$. The norms of the source, defined by $\mathring{\mathcal H}$ and its Levi-Civita connection, bound the norms $\|\cdot\|_{C^\ell}$ of the components on $U_a$, since the closure of $U_a$ is a compact subset of $U_a'$.

Let $X_i=t^{-p_i}u_i$, $G_{ik}=h_t(X_i,X_k)$, and let $A$ be the matrix of $tK$ in the basis $(X_i)$: $A_{ki}=t^{p_k-p_i}\omega^k(tKu_i)$. A derivative of $t^{p_k-p_i}$ along $u_j$ costs a factor $1+|\ln t|$, and $t^{p_k-p_i}\min\{1,t^{2(p_i-p_k)}\}=t^{|p_i-p_k|}\le1$. So by \eqref{ein:F}, with $\beta=\sigma/2=\varepsilon/4$,
\[
\|G-\mathrm{Id}\|_{C^2}+\|A-\Pi\|_{C^2}+|t\,\partial_tA|\le C(1+|\ln t|)^2t^{\sigma}\le Ct^{\beta}.
\]
Since $[\partial_t,u_i]=0$ and $\nabla_{u_i}\partial_t=Ku_i$, we have $t\,\nabla_{\partial_t}X_i=(tK-p_i)X_i=X_k(A-\Pi)_{ki}$. Write $Y_J=X_iW_{iJ}$. Then $\nabla_{\partial_t}Y_J=0$ means $t\,\partial_tW=-(A-\Pi)W$, and then $t\,\partial_t(W^{-1})=W^{-1}(A-\Pi)$. Gr\"onwall's inequality in the variable $-\ln t$ gives $\|W\|_{C^2}+\|W^{-1}\|_{C^2}\le C$ for small $t$, hence $\|t\,\partial_tW\|_{C^2}\le Ct^\beta$, and $W(t,\cdot)\to W_0$ in $C^2(U_a)$ with $\|W-W_0\|_{C^2}+\|W^{-1}-W_0^{-1}\|_{C^2}\le Ct^\beta$. Since $W^{\mathsf T}GW=\mathrm{Id}$, the matrix $W_0$ is orthogonal. We put $\kappa=W_0^{-1}\Pi W_0$; it is continuous and symmetric with eigenvalues $p_1,p_2,p_3$.

\emph{The second fundamental form.} $S:=(t\,k_{IJ})=W^{-1}AW$, so $\|S-\kappa\|_{C^2}\le Ct^\beta$, and $t\,\partial_tS=W^{-1}\bigl(t\,\partial_tA+[A-\Pi,\Pi]\bigr)W$ gives $|t\,\partial_t(t\,k_{IJ})|\le Ct^\beta$. As $Y_L=t^{-p_i}W_{iL}u_i$, we have $|Y_Lf|\le Ct^{-p_*}\|f\|_{C^1}$ for functions $f$, and so $t\,|Y_L(t\,k_{IJ})|\le Ct^{1-p_*}\le Ct^\beta$ by \eqref{ein:eps}.

\emph{The connection coefficients.} Let $[u_i,u_j]=b^k_{ij}u_k$. Then $t\,[X_i,X_j]=a^k_{ij}X_k$ with
\[
a^k_{ij}=b^k_{ij}\,t^{1+p_k-p_i-p_j}+\ln t\,\bigl(\delta^k_i\,t^{1-p_j}u_j(p_i)-\delta^k_j\,t^{1-p_i}u_i(p_j)\bigr).
\]
For $i\ne j$ the exponent $1+p_k-p_i-p_j$ equals $1-p_j$ if $k=i$, $1-p_i$ if $k=j$, and $2p_k$ otherwise, as $p_1+p_2+p_3=1$. By \eqref{ein:eps} all exponents are at least $\varepsilon$, so $\|a^k_{ij}\|_{C^1}\le C(1+|\ln t|)^2t^{\varepsilon}\le Ct^\beta$. With $t\,[Y_I,Y_J]=\tilde a_{IJK}Y_K$ we get
\[
\tilde a_{IJK}=(W^{-1})_{Km}\bigl(W_{iI}W_{jJ}a^m_{ij}+W_{iI}\,t^{1-p_i}u_i(W_{mJ})-W_{jJ}\,t^{1-p_j}u_j(W_{mI})\bigr),
\]
hence $\|\tilde a_{IJK}\|_{C^1}\le C(t^\beta+(1+|\ln t|)t^{1-p_*})\le Ct^\beta$. By Lemma~\ref{ein:lem-frame}(2), $t\,\gamma_{IJK}=\frac12(\tilde a_{IJK}-\tilde a_{JKI}+\tilde a_{KIJ})$, so $t\,|\gamma_{IJK}|\le Ct^\beta$ and $t^2|Y_L\gamma_{IJK}|\le Ct^{1-p_*}\|t\,\gamma_{IJK}\|_{C^1}\le Ct^{\beta}$.

This proves (iv) with $\vp=Ct^{\varepsilon/4}$. The exponents lie in $(0,1)$, so (v) holds, every direction collapses, and the big bang is focusing by Lemma~\ref{lem:sign}(c).
\end{proof}

\begin{remark}\label{ein:rem-RSa}
The solutions of \cite[Theorem~8.1]{RSa} are solutions of the Einstein--scalar field equations on $(0,1]\times\T^3$ near the FLRW solution, which is the generalised Kasner solution with exponents $(\frac13,\frac13,\frac13)$. Solutions of this kind whose data are small in the norm \cite[(6.2)]{FRS} are covered by case (a). For \cite[Theorem~8.1]{RSa} itself we only indicate the argument and claim nothing: the estimates \cite[(8.4), (8.6a)--(8.6c)]{RSa} have the form of those used in the proof of (b), and we expect them to lead to (i)--(v), with exponents close to $\frac13$, by the same computation: Lemma~\ref{lem:reg} applies with $X=(P,v,w)$ as in (a), the frame is constructed as in (b), and the matter term in \eqref{ein:dtk} is bounded by $t^2|\dd\varphi|_h^2$, which the lapse equation \cite[(3.10)]{RSa} expresses as
\[
t^2|\dd\varphi|_h^2=t^2\Scal_h+1-\alpha^{-1}-\alpha^{-1}t^2\Delta_h\alpha ,
\]
and which is therefore bounded by a multiple of the left-hand sides of \eqref{eq:lapse} and \eqref{eq:gamma}, by \eqref{ein:hessric}. We have not written out the remaining steps, and this case is not part of Theorem~\ref{thm:einstein}.
\end{remark}

\begin{proof}[Proof of the first statement of Theorem~\textup{\ref{thm:einstein}}]
In each case of the theorem, Proposition~\ref{prop:member} gives (i)--(iv) of Definition~\ref{def:class}, and the hypotheses of the theorem are conditions under which it gives (v) and the focusing condition: in (a), that $B^{(\infty)}$ vanishes nowhere, which holds in particular when all limiting exponents are positive; in (b), that $\epsilon\le\epsilon_0$; in (c), that $n=3$, or that $\mathring\Psi$ vanishes nowhere, which holds in particular when all limiting exponents are positive; in (d), that $p_1>0$. So $(M,g)$ is the spacetime of a focusing Kasner-like big bang, and it is past $C^0$-inextendible by Theorem~\ref{thm:main}.
\end{proof}

The second statement of Theorem~\ref{thm:einstein} follows from the first and Proposition~\ref{prop:collar}.

\end{document}